\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.14in,top=1.03in,bottom=1.11in,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Public-Key Unclonable Encryption from Plain LWE for Unbounded Polynomial Batches},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Common recovery, indistinguishability and commuting-operator interfaces}}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\allowdisplaybreaks[1]
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\pk}{\mathsf{pk}}
\newcommand{\sk}{\mathsf{sk}}
\newcommand{\ct}{\mathsf{ct}}
\newcommand{\enc}{\mathsf{Enc}}
\newcommand{\dec}{\mathsf{Dec}}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\epr}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\secnum}[1]{Section~\ref{#1}}

\title{Public-Key Unclonable Encryption from Plain LWE\\
for Unbounded Polynomial Batches}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a stateless public-key unclonable encryption scheme in the plain model that supports every polynomial batch size with one classical key pair. We assume that decisional matrix learning with errors is hard for uniform quantum polynomial-time algorithms.

A sender encrypts one uniform $m$-bit message independently $q$ times under the same key. The $q+1$ receivers separate before learning the original secret key. Under any uniform quantum polynomial-time strategy their probability of unanimous recovery is at most $\mathbb{E}[2^{-m}]$ plus a negligible term. For $q$ chosen pairs of equal-length messages, unanimous identification of the common fair bit selecting the messages has probability at most $1/2$ plus a negligible term. Each ciphertext costs $2(m-\min(m,\lambda))+H(\lambda)$ bits and qubits, with $H$ polynomial in the security parameter alone.

A normalized walk reduces prediction over a large alphabet to local tests. An initial count comparison isolates the only test whose mean requires a computational argument. Correctness precludes security against unrestricted commuting-operator strategies. Under classical-advice hardness we prove security at three restricted interfaces without assuming Connes embedding.

Separate constructions use $O(n\log n)$ qubits for one challenge at LWE dimension $n$ and achieve rate one for bounded batches with a storage limit at one receiver. We identify a class of comparison reductions with sharp limiting rate $1/2$.
\end{abstract}

\section{Introduction}\label{part:intro}

Suppose a sender encrypts two records. Each record has two possible
versions, and the same decision determines which version of each
record is sent. A recipient who expects to learn the key tomorrow can
give one ciphertext to Bob and one to Charlie today. If the versions
of each record are distinct, both can read the decision tomorrow.
Can the recipient also give a third person enough information to read it?

With $q$ ciphertexts, the first meaningful question concerns $q+1$
receivers. They may share entanglement and keep arbitrary classical
records. They must separate before the key is released. We ask for
the probability that \emph{every} receiver gets the decision right.
For example, send a readable ciphertext to one uniformly chosen receiver
and have everyone else answer zero. With $p>1$ receivers this gives
each a success probability of $1/2+1/(2p)$, while the probability of
joint success is exactly $1/2$. Marginal advantages alone cannot settle
the question.

\subsection{One setup for recovery and indistinguishability}

Consider a second use of the same key. The sender encrypts one random
string several times, each time with fresh coins.
If the string has eight bits, a fixed guess succeeds with probability
$1/256$. Bounding the success of any one bit by $1/2$ leaves a large
gap. Multiplying eight binary bounds would require control of conditional
successes after earlier answers, even though a receiver can make one
joint measurement on its entire memory.

We use the security parameter $\lambda$ and count a classical bit or a
qubit as one unit of transmission. QPT means quantum polynomial time
with a worst-case polynomial bound. A strategy consists of a chooser,
a splitter and local receivers. It can retain quantum information at
each step. All strategies and hardness assumptions are uniform unless
explicitly qualified.

\begin{theorem}[Simultaneous unbounded-batch PKE-UE-STR and PKE-UE-IND]
\label{thm:joint}
Assume the uniform QPT decisional matrix LWE assumption
\eqref{eq:matrix}. There is a uniform stateless public-key scheme with
classical keys and quantum ciphertexts satisfying both of the following
guarantees. In each game setup takes $1^\lambda$ alone. After seeing
$\pk$ the chooser specifies $q\ge1$ and the indicated classical data.
The splitter receives the retained state and the $q$ fresh independent
encryptions under $\pk$. It produces a joint state for $p=q+1$
receivers. After separation they all receive the same original $\sk$
and answer without communication.
\begin{enumerate}
\item \emph{Common recovery (PKE-UE-STR).} The chooser specifies
$m\ge1$. Draw an independent uniform $m$-bit string $b$ and encrypt it in
every row. Each receiver guesses the entire string.
\item \emph{Chosen pairs (PKE-UE-IND).} The chooser specifies $q$ pairs
$(m_{i,0},m_{i,1})$, with equal lengths within each pair. Sample one
independent fair bit $b$ and encrypt $m_{i,b}$ in row $i$. Each
receiver guesses the bit.
\end{enumerate}
For each uniform QPT strategy there is a negligible
$\epsilon_{\mathcal A}$ such that the respective unanimous success
probabilities satisfy
\begin{equation}\label{eq:games}
 \begin{aligned}
  \Pr[\text{all recover }b]&\le \E[2^{-m}]+\epsilon_{\mathcal A}(\lambda),\\
  \Pr[\text{all identify }b]&\le \tfrac12+\epsilon_{\mathcal A}(\lambda).
 \end{aligned}
\end{equation}
Decryption is exact for all sufficiently large $\lambda$. Key lengths
and $H(\lambda)$ are polynomially bounded in $\lambda$ alone. The
length of an $m$-bit encryption is
$2(m-\min(m,\lambda))+H(\lambda)$.
\end{theorem}

The expectation in \eqref{eq:games} includes the choice of $m$.
Guessing $0^m$ at every site attains the baseline. A public fixed
target would have guessing probability one. The recovery experiment
uses one uniform plaintext common to all rows. It makes no assertion
about an arbitrary array of $2^m$ prescribed columns indexed by a
uniform hidden address. The error is \emph{additive}. For growing $m$
we do not prove an excess $o(2^{-m})$ or a multiplicative
$1+o(1)$ guarantee.

Setup requires no batch or length bound, trusted parameters, random
oracle, indistinguishability obfuscation or functional encryption.
Both the count and the messages can depend on the public key. Rows
may repeat and their lengths may differ. The batch is chosen together.
Copies of one sampled ciphertext, interleaved adaptive challenges and
adversary-prescribed tags lie outside these experiments.

\paragraph{Two ways to use the top layer.}
The construction places a prefix of length $\min(m,\lambda)$ in a
short encrypted token. Only the tail requires two classical slots.
After a change of the token tables, both games ask for the value of
one masked function at a common random point. We analyze the correct
answer projections on a polynomial list of such points. A normalized
walk controls their joint score even for an exponentially large
alphabet. The mean of the resulting local test is small on a freshly
sampled independent input. The proof uses this computational statement
once, at the first branch, even if $q=1$. Every subsequent test has a
pointwise operator mean bound.

For the decision game alone a binary affine mask allows a shorter
description of the tables and an explicit bound on every component.
We record this implementation separately because its costs refer to
different circuits.
\begin{theorem}[Affine construction for unbounded polynomial batches]\label{thm:multi}
Under \eqref{eq:matrix} a uniform stateless scheme with classical keys
satisfies PKE-UE-IND of Theorem~\ref{thm:joint} for every QPT strategy.
It releases the original $\sk$, has polynomial key lengths depending
only on $\lambda$ and decrypts exactly for all sufficiently large
$\lambda$. It uses $2m+H_{\rm aff}(\lambda)$ units per message, with
$H_{\rm aff}=\Theta(\lambda^8\log^3\lambda)$ and
$\Theta(\lambda^4\log^2\lambda)$ transmitted qubits.
\end{theorem}
In both schemes the rate tends to $1/2$ when the message length
dominates the fixed overhead. The more general top circuit in
Theorem~\ref{thm:joint} is charged in full in \eqref{eq:jointlayout}.

\paragraph{Why following one sub-batch suffices.}
A natural simulation prepares all public headers and later asks one
secret key to open them to $q$ targets that are independent and
uniform on $K$ bits conditional on the public transcript. With at most
$2^h$ possible releases, success is at most $\min(1,2^{h-qK})$. The support calculation in Section~\ref{part:delay}
explains why a larger set of public tags alone cannot solve this problem.

Our proof tracks a count of successful tests. At a node with $t$
ciphertexts, it asks whether at least $t+1$ of the \emph{original}
receivers pass tests for a supplied label. For example, splitting a
batch of five into groups of three and two requires thresholds four
and three. Two successes in the first group could come from forwarding
two intact ciphertexts. The threshold must follow the group size.
The tests for different groups on one receiver need not commute.
We construct successive pairs of exclusive outcomes and compare their
counts. Each comparison carries the preceding probability with
coefficient one. Its new term has a small mean over a fresh child
label and so admits another comparison.

The resulting bound is a sum over paths. In each summand we fix the
siblings and continue on just one child. Only at a singleton do we
open a header to a fresh quantum key. This is why one array per tag
\emph{digit} at each depth suffices for all prefixes. Coherent access
to the known local receiver circuits plays a role in this proof.

\subsection{Overhead, comparison reductions and storage}

For the explicit parameters of Theorem~\ref{thm:multi}, the quantum
part has order $\lambda^4\log^2\lambda$ and the overhead has order
$\lambda^8\log^3\lambda$. The next construction saves both kinds of
space when the sender needs only a single challenge. Here $n$ denotes
the native LWE dimension.
\begin{theorem}[Compact keys for one challenge]\label{thm:single}
Under the packed LWE assumption in \eqref{eq:lwe}, there is a perfectly
correct scheme satisfying the decision game of Theorem~\ref{thm:joint} for
$q=1$ against every QPT strategy. At dimension $n\ge4$ it has
\begin{align*}
 \abs{\pk}&=O(n^3\log^5 n),&
 \abs{\sk}&=O(n^3\log^3 n),\\
 \abs{\ct}&=2m+O(n^2\log^2 n),&
 \#\text{qubits}&=O(n\log n).
\end{align*}
The same keys support every polynomially bounded message length in $n$.
Alternatively, for each $\lambda\ge4$ one dyadic key list, independent
of any length exponent, has the displayed key bounds with $n$ replaced by $\lambda$.
For each fixed $\alpha>0$ and each QPT strategy whose choices satisfy
$\lambda^\alpha\le m\le\poly(\lambda)$ on every branch eventually,
the advantage is negligible. For $m\ge64$ the selected entry uses
$2m+O(m^{2/3}\log^2 m)$ units, giving rate $1/2-o(1)$.
\end{theorem}

The packed LWE family also suffices for all these
constructions, as explained in Section~\ref{part:lwe}.
The controlled Pauli encoding handles both alternatives of a token
at once. The public-key header then hides an entire group of
unselected entries even in the presence of all selected entries.

\paragraph{When is half the best possible rate?}
Suppose a proof interacts with the strategy only through the game
messages and final classical answers. Theorem~\ref{thm:affine}
shows that if success above $1/2+1/32$ forces a comparison gap
above an inverse-polynomial threshold $r$ for one call, then
\[
                  c+2h\ge 2m-O(\log\lambda)
\]
for $c$ ciphertext units and at most $2^h$ possible releases. The implication
from small gaps to security must hold for arbitrary physical strategies,
and each score must have polynomially bounded budget. The five efficient probes must have absolute gaps at
most $r/4$ and the average decoding error must be at most $1/128$.
Theorem~\ref{thm:fresh} extends this to polynomially many adaptive
fresh calls when advantage $\epsilon$ transfers with a loss of the
form $\epsilon^a/\poly(\lambda)$ for fixed $1\le a<2$, up to negligible
error, with the uniform substitution bounds stated there.
We derive two decodable ensembles from a signed score. Neither a common
pre-release state nor a hypothesis that the comparisons simulate
decryption is required. Theorem~\ref{thm:single} attains the limiting
rate in this class when the message dominates both release and overhead.
The coherent proofs of Theorems~\ref{thm:joint} and~\ref{thm:multi}
use a stronger interface.

\paragraph{When can one payload suffice?}
Theorem~\ref{thm:storage} fixes a polynomial bound $Q$ at setup.
It gives rate one for every $q\le Q$ if one efficiently identifiable
receiver has at most $n-\kappa-2\lambda$ qubits at the split, where
$n$ is the quantum ciphertext length and $\kappa$ is the seed length.
There is no separate classical storage bound within QPT.
Only this receiver's marginal must survive a statistical replacement.
For chosen pairs the computational rate above $1/2$ without a
storage limit remains open here. For common recovery with ordinary
IND-CPA, a single tail slot already gives limiting rate one
(Section~\ref{part:rates}).

\paragraph{What assumptions on the receivers are needed?}
Under a computational assumption, the distinction between an
inefficient splitter and inefficient measurements after separation
matters. Theorem~\ref{thm:boundary} gives an unconditional obstruction
in the unrestricted model. Section~\ref{part:interfaces} permits a
commuting device on polynomial local question sets or on quantum
ports of polynomial joint dimension. The entire secret release can
also index either device. These extensions use nonuniform QPT
hardness with polynomial classical advice, without assuming Connes
embedding.

\subsection{Relation to prior work}\label{part:prior}

\paragraph{The game and the public key.}
Broadbent and Lord~\cite{bl} introduced the indistinguishability
objective for uncloneable quantum encryption. Ananth and
Kaleoglu~\cite[Theorem~8]{ak} gave a public-key transformation for
recovery security using fake keys. Ananth et al.~\cite[Theorems~1.1
and~1.2]{akllz} obtained one-time indistinguishability and a public-key
consequence in the QROM. Majenz, Schaffner and
Tahmasbi~\cite[Theorems~5.1 and~6.2]{mst} studied uniform-message
recovery and simultaneous one-way-to-hiding.
Chevalier, Hermouet and Vu~\cite{chv} investigate plain-model
unclonability through coset states. Ananth and Behera~\cite{ab}
develop a modular approach using unclonable obfuscation, including
a route to public-key encryption. Here the computational input is
a single decisional matrix LWE family.

The common bit, list of pairs and unanimity event come from
\c{C}akan, Goyal, Kitagawa, Nishimaki and
Yamakawa~\cite[Definition~38]{cgky}. In the cited second arXiv
revision, the adversary initially receives $1^\lambda$, and the end
of Section~2.4 explicitly notes a public-key transformation assuming
PKE. Here the adversary sees the classical public key before choosing
both the count and the pairs. Their
Theorem~27 and Corollaries~18 and~19 treat search, with iO and one-way
functions for arbitrary polynomial counts and with LWE for a bound
fixed in advance. Their Theorem~28 gives multi-challenge
indistinguishability in the QROM. Their Definition~39 and
Theorems~29--31 address copies of one sampled ciphertext.
Our two experiments ask for fresh-batch decision and common uniform
recovery with a single plain-model setup. The latter keeps the same
target across all rows. Its baseline depends on the message length,
which may itself be chosen after publication of the key.

The quantum pigeonhole lemma of \cite[Theorem~10]{cgky} finds
two simultaneous distinguishers at a common transition under spectral
endpoint hypotheses. At an interior node in our proof the parent event
may already be rare. A child with $q_j$ ciphertexts needs $q_j+1$
passing receivers, and the next step needs a pointwise bound on the
mean of each new test. Lemma~\ref{lem:count} proves both properties
by stacking spectral subspaces and comparing mutually exclusive
outcomes at each site.

\paragraph{Prediction and one-time encryption.}
The inner-product predicate goes back to Goldreich and
Levin~\cite{gl}. Coladangelo, Liu and Xie~\cite[Theorem~3.4 and
Section~8]{clx} show for two parties with a common mask that
$p_{\rm search}\ge(2p_{\rm pred}-1)^4$ in the advantageous regime,
and give efficient procedures using controlled reflections.
Ananth~\cite[Theorems~3.1 and~4.4]{ananth} treats binary and
finite-field common challenges. Lemma~\ref{lem:mask} keeps
all $p$ receivers in one event for the affine predicate.
Lemma~\ref{lem:walk} works directly with correct-symbol projections
and the baseline $1/d$ for an alphabet of size $d$. The resulting local circuits check
a supplied string. They need never output a guess for the string.

The Ananth--Ragavan--Sahai paper~\cite[Theorem~4.1]{ars} combines
the concurrent Pauli constructions of Ananth and Sahai and of
Ragavan~\cite{rag}. We use their conditional overlap estimate and
disagreement argument \cite[Lemma~4.5 and Propositions~4.6
and~4.11]{ars}. Ragavan~\cite[Theorems~5.1 and~7.2]{rag} gives
more general observable and group formulations.
Behera, \c{C}akan and Goyal~\cite[Lemmas~3, 4 and~11]{bcg}
develop a fixed-time threshold instrument, a separated-spectrum
perturbation estimate and a bound for orthogonal traceless
reflections, respectively. Lemma~\ref{lem:binary} is the uniform-key
case of their Lemma~11 on qubit spaces. Bhattacharyya, Broadbent
and Culf~\cite[Theorems~2 and~5]{bbc} bound the full Clifford scheme
and single-bit games via observable overlap. Botteron, Designolle
and Fawzi~\cite[Propositions~5.2 and~5.9]{bdf} bound joint guessing
with bounded local dimensions and treat a separate distinguishing
criterion, respectively. Botteron~\cite{botthesis} relates nonlocal games and quantum
cryptography, including the one-bit guessing problem. The
anticommuting family studied in \cite{bot} differs from the
orthogonal family here.
Section~\ref{part:storage} uses the Clifford token of
\cite[Definition~11]{bbc}.

In the original preprint, Peng and Wu~\cite[Theorem~1 and
Section~3]{realsigns} use $5n-3$ key bits, real signs and a polynomial
cubing map to distinguish unordered pairs of endpoints. Column
reversal interchanges Toeplitz and Hankel hashes.
Section~\ref{part:block} instead uses fourth roots of unity and a
symmetric Hankel quadratic form. It separates \emph{ordered} pairs,
including the two orientations of an edge, with $L+3n-2$ key bits
for $L$ input bits. We give the covariance calculation explicitly.

\paragraph{Classical headers.}
Hiroka, Kitagawa, Nishimaki and Yamakawa~\cite[Theorem~8.1,
Corollary~8.4 and Appendix~E, Lemma~E.2]{hkny} use decomposable
quantum randomized encoding for expansion and receiver non-committing
encryption for the public-key conversion. Kitagawa et
al.~\cite[Theorem~7.2]{knty} establish secret-key receiver
non-committing encryption against probabilistic polynomial-time (PPT)
adversaries. Hiroka, Morimae, Nishimaki and
Yamakawa~\cite[Definition~2.17 and Theorem~2.18]{hmny} extend the
formulation and guarantee to both secret-key and public-key
encryption against QPT adversaries.
The two-branch method has roots in Canetti, Halevi and Katz~\cite{chk}.
Katz, Thiruvengadam and Zhou~\cite[Definition~4.3]{ktz} treat bounded
multi-message openings. Nielsen~\cite{nielsen} studies the limits
of non-committing encryption. Our layers perform a short classical
choice, and the only delayed quantum-key opening along a path occurs
after reaching a singleton.

\paragraph{An optional conditional comparison for one challenge.}
The proofs of Theorems~\ref{thm:joint}--\ref{thm:storage} are
self-contained under their stated assumptions and independent of
\cite{realsigns}. We quote the first two bounds below for comparison.
The real-sign bound and key length refer specifically to the original
deposit cited in \cite{realsigns}.

Compare three one-time encodings of $t=1+\kappa$ bits on the same
$r=t+2n+1$ qubits, with $\kappa$ from \eqref{eq:stream}. The final
column bounds joint success minus $1/2$ for a pair of messages.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Encoding & Inner key & Excess bound\\
\midrule
Full Clifford~\cite[Theorem~2]{bbc} & Uniform projective Clifford & $1/(2\sqrt d)$\\
Real signs~\cite[Theorem~1]{realsigns} & $5r-3$ fair bits & $(9/4)2^{-n/12}$\\
Controlled Pauli (Proposition~\ref{prop:pair}) & $h_0$ fair bits in \eqref{eq:compact} & $2^{-n-1}$\\
\bottomrule
\end{tabular}
\end{center}
Here $d=2^{r-t+1}$, so the first bound is $2^{-n-2}$.
The full Clifford key has $\Theta(r^2)$ bits of entropy by the
basis count in Section~\ref{part:storage}. This ideal distribution
uses the whole group modulo global phase. Section~\ref{part:storage}
accounts separately for the error of a fixed-length sampler.
The second bound is $(9/4)2^{-(r-t-1)/24}$ before substitution
and holds even for commuting measurements. Both earlier schemes
give perfect decryption.

Assuming the one-time security bound of
\cite[Theorem~1]{realsigns}, one obtains an alternative construction
by combining the second row with the public-key conversion of
\cite[Appendix~E]{hkny}, a bitwise two-branch header using
\eqref{eq:bitlength}, and Proposition~\ref{lem:slots}. For $\ell=5r-3$
inner key bits the public and secret lengths and the overhead beyond
$2m$ are respectively
\[
 \begin{aligned}
 2\ell p_1+ap_0 n &= O(n^3\log^4 n),\\
 \ell(1+s_1)+ap_0 n &= O(n^2\log^2 n),\\
 2\ell c_1+r &= O(n^2\log^2 n).
 \end{aligned}
\]
Each key includes the stream matrix. Indeed $\ell=\Theta(n\log n)$,
$p_1=O(n^2\log^3 n)$ and $s_1,c_1=O(n\log n)$.
This conditional construction matches the qubit and ciphertext orders
of Theorem~\ref{thm:single} with smaller key bounds. The extension to
arbitrary polynomially bounded lengths in this comparison uses our
two-slot argument. Theorem~\ref{thm:single} uses the third row, for
which we prove the controlled Pauli normal form for a whole pair,
the explicit error bound and the packed estimate retaining all
selected sums. The one-time estimates alone
give no excess-count argument for Theorem~\ref{thm:multi}.

Bartusek and Goldin~\cite[Definition~2.6, Theorem~3.8
and Corollary~3.9]{bg} boost a one-time $t\to t'$ bit guarantee
to reusable symmetric encryption under their hypotheses. Their
challenge uses a tensor power for one pair. Applying this result
with $(t,t')=(q,q+1)$ already requires such a bit guarantee at
that count. The labels in our proof can encode different
pairs at every position.

\paragraph{Adjacent security goals.}
Kitagawa and Nishimaki~\cite[Section~3.1 and Corollary~4.8]{kn}
obtain one-out-of-many security from LWE. Their payoff tests one
random receiver after a single challenge. \c{C}akan and
Goyal~\cite[Theorems~1 and~23]{cg} study unbounded collusions in
copy protection and a multi-challenge coset game. The leased object can be a decryption key~\cite{knp1}, a key
for pseudorandom function evaluation or signing~\cite[Sections~8
and~10]{knp2}, or a quantum inversion trapdoor~\cite{knsy}.
Here the objects split are ciphertexts and the classical key goes to
every receiver. Champion, Kitagawa, Nishimaki and Yamakawa~\cite{ckny} study
untelegraphable encryption, where the intermediate record is classical.
Broadbent, Culf and Rochette~\cite{bcr} give optimal constructions
and relate that restriction to the limit of many outputs. We allow entangled outputs
at the specific threshold $q+1$.

Nayak~\cite[Theorems~2.3 and~2.4(2)]{nayak} treats both individual
bits and whole-string guessing. Equation~\eqref{eq:sorted} is the
conditional classical form of the latter bound. Section~\ref{part:compare}
also treats unequal ensembles and signed scores. The storage
restriction follows the model of Damg{\aa}rd, Fehr, Salvail and
Schaffner~\cite{dfss}, with the memory condition imposed at the split.
Section~\ref{part:fresh} compares the exponent in our fresh-call
theorem with the quadratic challenge transfer of Kim, Jeon, Lee and
Kim~\cite{kim} for proofs of no intrusion.

\paragraph{Organization.}
Sections~\ref{part:slots}--\ref{part:lwe} specify the models, the
two-slot reduction and the LWE parameters. Sections~\ref{part:tests}--\ref{part:block}
develop the local tests, count comparison and singleton estimate.
Sections~\ref{part:tables}--\ref{part:quantifiers} give the two batch
constructions and their common reduction.
Sections~\ref{part:interfaces}--\ref{part:rates} treat commuting devices
and rate variants. Sections~\ref{part:pauli}--\ref{part:length} give
the compact single-challenge alternative.
Sections~\ref{part:compare}--\ref{part:delay} establish the comparison
bounds and distinguish delayed opening.
Section~\ref{part:storage} proves the storage result and
Section~\ref{part:checks} describes the finite checks.

\section{Security experiments and the two-slot reduction}\label{part:slots}

\subsection{Conventions and experiment}

Write $[t]=\{1,\ldots,t\}$, and $U_j$ for a uniform $j$-bit string.
All logarithms are base two except in analytic estimates involving
$\exp$. Addition of bit strings is XOR. Random choices are independent
unless a relation is specified. Keys are classical strings, with the
public parameters implicit. The public algorithm $\enc$ takes a
classical message and outputs typed classical and quantum registers.
Only these registers are sent. The algorithm $\dec$ takes $\sk$ and
the ciphertext and returns a string or a failure symbol. All work
registers and private coins are discarded. Perfect correctness means
that the honest output equals the input with probability one for each
message. Keys contain no discarded setup randomness.

In the chosen-pair experiment of Theorem~\ref{thm:joint} write
$m_{i,b}$ for the selected message.
Conditional on $\pk$, the choices and $b$, the splitter receives the product
$\bigotimes_{i=1}^q\enc(\pk,m_{i,b})$ together with the retained
register. The splitter's output registers $B_1,\ldots,B_{q+1}$
can be arbitrarily correlated. After separation receiver $i$ has
only $B_i$ and the common release, in addition to the public data.

For PKE-UE-STR replace the product by
$\enc(\pk,b)^{\otimes q}$, where $\enc(\pk,b)$ denotes the
\emph{averaged} encryption state. This product uses independent
coins in every factor. In both games the baseline is subtracted
from the unconditional unanimous score.

In the computational model strategies use
finite-dimensional spatial tensor products and may share entanglement.
The local algorithms can be chosen by the splitter and included in the
output registers. A negligible function is eventually smaller than
every inverse polynomial. All message lengths and the total running
time of a strategy are polynomially bounded. The single-challenge game
sets $q=1$. A pre-release distinguisher can copy its classical guess to
both receivers, so the decision guarantee implies ordinary quantum-secure
IND-CPA for classical messages. Public encryption queries need no
oracle. The main result assumes uniform QPT hardness. Its proof
also works with polynomial classical advice if the hardness hypothesis
is strengthened accordingly. No nonuniform hardness is inferred from
uniform hardness.

We use distinguishers whose binary acceptance test is the joint winning
event. Knowing the target, a single machine can run the split and
then each prescribed local circuit on its own register. Testing their
classical answers uses the joint state once. At a computational transition we compare unconditioned
acceptance probabilities, keeping the sign until telescoping is complete.
We may fix exterior data pointwise for an exact distributional identity
or an operator inequality. Such conditioning gives no per-key
computational guarantee. For ordered experiments the signed gap is
the first acceptance probability minus the second. In a decisional
test the structured input comes first. We write $\Delta_G$ in
Proposition~\ref{lem:slots} and $\Delta_{\rm step},\Delta_{\rm real},
\Delta_{\rm flip}$ in \eqref{eq:bound1} for absolute values of
averaged signed gaps. Complementing the answer reverses the sign.

\paragraph{Local notation.}
The following conventions distinguish parameters used in separate
constructions.
\begin{center}
\small
\begin{tabular}{@{}p{.20\linewidth}p{.75\linewidth}@{}}
\toprule
Scope & Meaning\\
\midrule
Section~\ref{part:basic} & $p_0,s_0,c_0$ are public, secret and ciphertext
bit lengths, used in \eqref{eq:jointlayout} and \eqref{eq:layout} and as $p_P,s_P,c_P$ in
Section~\ref{part:storage}. $N_0$ counts rows.\\
Packed parameters & $p_0=4n$ counts rows, $c_0=2w+2$ budgets sampler
bits per error, $g$ counts emitted bits and $B$ counts steps.
The bit lengths are $p_1,s_1,c_1$.\\
Batch proof & $B$ is the tag alphabet size, $p=q+1$ counts receivers,
$N_0$ in the affine mask proof is a harmonic operator and $P_*$ is the root
probability. In a layer $n$ counts inputs and $g=1+\kappa$ counts
label bits. In the block $n$ counts qubits and $t$ is a private suffix.
In the path argument $t$ counts ciphertexts and $h$ is a target exponent.\\
Compact token & $n$ is the packed LWE dimension, $t=1+\kappa$ the token
length and $s_0=2n+1$ the suffix length. $P_*$ is a basis matrix
and $B_0'$ a matrix block, distinct from the packing width $B_0$.\\
Sections~\ref{part:compare}--\ref{part:fresh} & $p$ is a public key,
$B$ a score budget, $K=2^h$ a release alphabet size bound and $q$ in
Section~\ref{part:fresh} a call bound. Elsewhere $K$ in the batch and
opening arguments counts key bits.\\
Section~\ref{part:storage} & $q$ again counts challenges, $n$ counts
transmitted qubits and $H$ is the Clifford tape length.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Correctness and unrestricted commuting strategies}\label{part:boundary}

In a commuting-operator correlation, denoted by $C_{qc}$, local
measurement effects belong to mutually commuting unital von Neumann
algebras on one Hilbert space. Joint probabilities are expectations
of products in a common state. This definition imposes no running-time
bound. For a quantum ciphertext as input we also specify the channel
from the ciphertext to the joint state. In the unrestricted model this
channel is arbitrary and can depend on the public key. The model
includes finite-dimensional strategies with unlimited computation.

\begin{samepage}
\begin{theorem}[Information-theoretic obstruction]
Consider\label{thm:boundary} public encryption with a classical public key, no shared
private information at the sender, and a single challenge drawn
uniformly from a public alphabet of size $D>1$. If the average
decryption error is $\epsilon_{\rm dec}$, the unrestricted
commuting-operator value satisfies
\begin{equation}\label{eq:obstruction}
   \omega_{qc}^{\mathrm{unrestricted}}\ \ge\ 1-\epsilon_{\rm dec}.
\end{equation}
This includes two distinct equiprobable alternatives in the decision
game.
\end{theorem}
\end{samepage}

\begin{proof}
At public key $u$ write $\rho_{u,b}$ for the encryption ensemble of
symbol $b$, including any classical registers in an orthogonal basis.
Given $u,b$ the ensemble is independent of the private key $s$
compatible with $u$. If $M_{s,b}$ are the honest decoding effects,
include a failure outcome and form the convex combination
\[
                 M^{\rm av}_{u,b}=\sum_s \Pr[s\mid u] M_{s,b}.
\]
A classical outcome admits two identical classical marginals by the
diagonal embedding. The two readout algebras commute. Consequently
the set of admissible unanimous scores contains
\[
 \E_{u,b}\Tr(M^{\rm av}_{u,b}\rho_{u,b})
   =\E_{u,s,b}\Tr(M_{s,b}\rho_{u,b})=1-\epsilon_{\rm dec}.
\]
The identity requires no efficient description of the averaged POVM.
\end{proof}

Thus even at $q=1$ negligible decryption error rules out the baseline
$1/D$ plus a negligible term under this quantifier. Computational
assumptions cannot change the inclusion of scores in
\eqref{eq:obstruction}. Infinite dimension plays no role in the lower
bound.

\paragraph{The intermediate model.}
Suppose instead that the splitter is QPT and the receivers may make
unrestricted measurements after release on polynomially many qubits.
Theorem~\ref{thm:boundary} does not settle this model. Conversely,
a polynomial number of qubits admits exponential dimension. Even a
classical transcript can specify exponentially many measurement
settings. An arbitrary measurement on such a space need not have
a polynomial circuit, whereas our computational comparisons require
efficient tests, including controlled calls and adjoints. This case
remains open here. Section~\ref{part:interfaces} specifies three
interfaces at which the comparison can be made without a spatial
approximation hypothesis.

\subsection{Two slots for a message of any length}

A direct hybrid with one encrypted seed $z$ and a payload
$m_b+G(z)$ has a problem. In the game with key release, a test that
knows $b$ can decode and check the result. Replacing that payload by
independent uniform bits makes this test succeed with probability at
most $2^{-m}$ for the XOR decoder. Our hybrid gives the generator test
one slot whose seed the test never has to disclose.

Let $G_M$ be a deterministic stream with seed length $\kappa$ and an
optional independent public matrix $M$. When it is absent we write $G_m(z)$ for the
first $m$ output bits and omit $M$ from both keys. Write $G_M(z)_{[m]}$ for
its first $m$ bits. Given $M$ these bits are computationally
indistinguishable from $U_m$ for a uniform hidden seed and any
polynomial output bound. Let $\mathcal T$ be a short public-key scheme
for $t=1+\kappa$ bits. We call its ciphertext a \emph{token}.
Generate its key pair $(p,d)$ independently of $M$. Publish $(p,M)$
and retain $(d,M)$, counting the matrix twice for standalone decryption.

For $x\in\bits^m$, choose $J\leftarrow U_1$ and $z\leftarrow U_\kappa$.
Send $(L,C_0,C_1)$, where
\begin{equation}\label{eq:send}
 L=\mathcal T.\enc(p,J\Vert z),\qquad
 C_J=x+G_M(z)_{[m]},\qquad C_{1-J}\leftarrow U_m .
\end{equation}
Decryption reads $(J,z)$ from $L$ and returns $C_J+G_M(z)_{[m]}$.
The slot lengths give $m$. Correctness transfers exactly.

\begin{proposition}[Length extension with a common decision]\label{lem:slots}
For any QPT strategy in the chosen-pair game there is a token strategy
with the same challenge count and receiver count such that
\[
 p_{\rm long}\le p_{\rm token}+Q\Delta_G ,
\]
where $\Delta_G$ is the gap of an averaged single-stream test at a
polynomial upper bound on the requested length. Here $Q$ is any polynomial upper bound on the
count for this particular strategy. It is used only to index the proof.
For one challenge use $Q=1$. The comparison includes the final release of the whole key.
\end{proposition}

\begin{proof}
In challenge $i$, with slot $J_i$ already chosen, change the uniform
filler to
$m_{i,1-b}+G_M(z'_i)_{[m_i]}$ for an independent seed $z'_i$, where
$m_i$ denotes the length of either alternative. Make this change one
ciphertext at a time. A generator test receives $M$ and a full-length
sample, generates the token keys, runs the message choice, samples $b$
and all the real tokens, and uses the appropriate prefix of its sample
for just the indicated filler. That seed occurs nowhere else. The test
can release the keys and check the win. The construction covers
lengths chosen after seeing $M$. Extend the list to $Q$ transitions
by doing nothing at indices beyond the chosen $q$. The signed
differences telescope on averaging the index.

In the resulting experiment both slots can be prepared before $b$ is
known. For each $i$ take a uniform permutation $\pi_i$ of $\{0,1\}$
and two independent seeds $z_{i,0},z_{i,1}$. Set
\begin{equation}\label{eq:slots}
 \begin{aligned}
 C_{i,\pi_i(j)}&=m_{i,j}+G_M(z_{i,j})_{[m_i]},\\
 u_{i,j}&=\pi_i(j)\Vert z_{i,j},\qquad j\in\{0,1\}.
 \end{aligned}
\end{equation}
Submit the $q$ pairs $(u_{i,0},u_{i,1})$ to the token challenger.
Pass its ciphertexts together with the prepared slots to the splitter.
At release, append $M$ locally to $d$. For either $b$, every $\pi_i(b)$
is fair and all seeds have exactly the changed law. The message-choice
state has been retained throughout. This proves equality with the token
strategy, including when two sampled seeds happen to coincide.
\end{proof}

For example, if $\pi_i$ swaps the slots, the possible tokens are
$1\Vert z_{i,0}$ and $0\Vert z_{i,1}$. The two masked messages occupy
slots 1 and 0 respectively. Fixing the first alternative always in
slot 0 would make the released index itself equal to $b$ in the
simulated choice. Random orientation gives the right joint law.
The reduction uses one short challenge per long challenge. It needs
the corresponding multi-challenge guarantee for the tokens.

\subsection{A reference register shared by two tests}\label{part:choi}

An effect is a positive contraction, and a positive operator-valued
measure (POVM) is a family of effects summing to the identity. The
operator norm is $\norm{\cdot}$. For a channel $\Phi$ with input
dimension $d$, let $J_\Phi$ be obtained by applying $\Phi$ to the second
half of $d^{-1/2}\sum_j\ket{j,j}$. Expansion in this basis gives
\begin{equation}\label{eq:choi}
 \Tr[E\Phi(\rho)]=\Tr[(d\rho^\T\otimes E)J_\Phi].
\end{equation}
The transpose is in the displayed basis. Auxiliary states fixed
independently of the input variables can be absorbed in $\Phi$.
In products of marginal tests the reference remains shared.
For commuting outputs one can equivalently use a unital completely
positive map from the joint output algebra to input matrices.
Composing its matrix amplification with the maximally entangled
vector state gives the same identity for a state on the reference
and output algebra. This formulation does not require a density
matrix on an infinite output space.

\begin{proposition}[One shared reference]\label{lem:overlap}
Let $U=(U_{ij})$ and $V=(V_{jl})$ be block matrices over the same
finite reference, with the two families of blocks in mutually
commuting receiver algebras. If
\[
 \sum_{ij}U_{ij}^*U_{ij}\preceq b I,\qquad
 \sum_{jl}V_{jl}V_{jl}^*\preceq b' I,
\]
then $\norm{UV}\le\sqrt{bb'}$.
\end{proposition}

\begin{proof}
For unit columns $\xi,\zeta$, cross-commutation and Cauchy--Schwarz
give the conditional overlap estimate of \cite[Lemma~4.5]{ars},
\begin{align*}
 |\ip{\xi}{UV\zeta}|
 &=\left|\sum_{i,j,l}\ip{V_{jl}^*\xi_i}{U_{ij}\zeta_l}\right|\\
 &\le \left(\sum_{i,j,l}\norm{V_{jl}^*\xi_i}^2\right)^{1/2}
       \left(\sum_{i,j,l}\norm{U_{ij}\zeta_l}^2\right)^{1/2}
 \le\sqrt{bb'} .
\end{align*}
\end{proof}

We will also use the following consequence of duality. Let $F_k$
be a random matrix such that
$\E|\sum_{ij}(F_k)_{ij}v_{ij}|^2\le\beta\sum_{ij}|v_{ij}|^2$
for all scalar arrays. If $U=\E_k F_k\otimes B_k$, then
\begin{equation}\label{eq:dual}
 \sum_{ij}\|U_{ij}\xi\|^2\le\beta\,\E_k\|B_k\xi\|^2 .
\end{equation}
Indeed the coefficient map into the key $L^2$ space has norm at
most $\sqrt\beta$. Conjugating its entries preserves the norm.
Apply the adjoint of that conjugate map to each component of the
vector-valued function $k\mapsto B_k\xi$ and sum. Taking adjoints
gives the analogous row bound. This argument also works for a
tensor product of independent key families, with the constants
multiplied, since the coefficient map then factors.

\section{Plain decisional LWE and the two parameter choices}\label{part:lwe}

The proof for fresh batches needs two classical primitives. One is
bit public-key encryption $P$ with post-quantum IND-CPA security.
The other is a prefix-consistent pseudorandom stream $G_m$ for every
polynomial length $m$. We give concrete parameters for the batch and
storage constructions, then specify a packed choice for which the
public stream matrix reduces the token length. Each implementation
uses a single ordinary matrix LWE assumption. One can use the packed assumption throughout.

\subsection{A stream with no public parameters}\label{part:basic}
Take $\lambda\ge2$ and put
\[
 w_0=10\ceil{\log_2(\lambda+1)},\qquad P_0=2^{w_0},\qquad
 N_0=2((\lambda+1)w_0+2\lambda).
\]
For a uniform $N_0\times\lambda$ matrix $A$ over $\Z_{P_0}$, a
uniform secret $v$, a uniform $N_0$-vector $u$ and independent
integer errors of weights $\exp(-\pi j^2/\lambda^2)$, the assumption is
\begin{equation}\label{eq:matrix}
          (A,Av+e\bmod P_0)\simeq_c(A,u).
\end{equation}
All these samples are independent. The symbol $\simeq_c$ denotes
indistinguishability by uniform QPT tests in Theorem~\ref{thm:joint}.
The nonuniform variant used in Sections~\ref{part:interfaces}
and~\ref{part:rates} allows a polynomial-length classical advice
string depending only on the dimension. We use the matrix form of
Regev's assumption~\cite{regev} directly.

\paragraph{Sampling.} In implementations truncate the errors to
$[-\lambda^2,\lambda^2]$. The tail is negligible by summing a series starting at
weight at most $e^{-\pi\lambda^2}$ with successive ratios at most $e^{-2\pi}$. Let
$b=\lceil\log_2(2\lambda^2+1)\rceil$ and $H_0=N_0 b+2\lambda$. There is a
deterministic sampler from $H_0$ uniform bits for the whole batch to negligible
statistical error. Approximate each single-coordinate weight to absolute error
$2^{-6\lambda-4b-10}$, clip negatives, normalize, round probabilities down to
multiples of $2^{-5\lambda-2b-5}$ and assign the residue to zero. The normalizing
mass before approximation is at least one. Summing the errors over at most $2^b$
values gives variation below $2^{-3\lambda}$. The needed precision costs polynomial
time, for example by computing $\pi$ via the arctangent series in
$16\arctan(1/5)-4\arctan(1/239)$ and the exponential by Taylor expansion after
reducing the argument by a power of two and then squaring. The argument has size
$O(\lambda^2)$ and polynomially many guard bits suffice.

Partition $[0,1)$ in lexicographic order by the dyadic product probabilities and
locate a uniform $H_0$-bit grid point. Each interval has probability error at most
$2^{-H_0}$ and there are at most $2^{N_0b}$ intervals. Subdivide one coordinate at
a time with exact polynomial-bit rationals, without enumerating the product
support. Thus approximation of the whole batch preserves the assumption.

\paragraph{Encryption and stretch.}
Use the subset-sum construction below with $(N_0,\lambda,P_0)$
in place of $(N,n,P)$. The public key, secret key and bit ciphertext
lengths are
\[
   p_0=N_0(\lambda+1)w_0,\qquad s_0=\lambda w_0,\qquad c_0=(\lambda+1)w_0 .
\]
The error is at most $N_0\lambda^2<P_0/4$ eventually,
and $N_0-(\lambda+1)w_0\ge4\lambda$. These are exactly the
correctness and extraction bounds needed below.

Take $\kappa=N_0\lambda w_0+\lambda w_0+H_0$ uniform bits for a matrix, a secret
and batch-sampling coins. Output the approximate LWE matrix and vector. Its binary
length exceeds $\kappa$ because $N_0(w_0-b)-\lambda w_0-2\lambda\ge1$, using $b\le
2\lceil\log_2(\lambda+1)\rceil+1$. The output is pseudorandom under the same LWE
assumption. Truncate it to $\kappa+1$ bits. Iterate on the first $\kappa$ bits of
each output and emit its last bit. Replacing successive calls starting with the
first by uniform strings gives $G_m$ for every polynomially bounded $m$
by $m$ single-sample comparisons, with the required prefix property.
With the matrix first in the serialization, its bits persist in the real
iteration. The input to the next comparison is uniform because the
preceding output in that hybrid was uniform.

\subsection{Parameters for the packed construction}\label{part:packpars}

All parameter symbols in the remainder of this section are local
to the packed choice. In particular $p_0$ now counts rows and
$c_0$ counts sampler bits per error. The bit lengths for this choice
will have subscript 1.

We specify all sampling and lengths because the number of random bits
used for a generator step enters the token size. Here $n\ge4$ is the LWE dimension. Put
\begin{equation}\label{eq:lwepars}
 \begin{gathered}
 w=\ceil{\log n},\qquad a=12w,\qquad P=2^a,\qquad c_0=2w+2,\\
 p_0=4n,\qquad B_0=an,\qquad N=(n+2B_0)a+2n.
 \end{gathered}
\end{equation}
Represent each residue by $a$ bits. For integers $j$ let
$\chi_n(j)$ be proportional to $\exp(-j^2/(2n^2))$.

\paragraph{Assumption.}
For $l=N$, a uniform $A\in\Z_P^{l\times n}$, independent uniform
$v\in\Z_P^n$, $e\leftarrow\chi_n^l$ and independent uniform
$u\in\Z_P^l$, assume QPT indistinguishability
\begin{equation}\label{eq:lwe}
             (A,Av+e\bmod P)\ \simeq_c\ (A,u).
\end{equation}
Projection onto the first $p_0$ rows gives the case $l=p_0$.
This is a decisional matrix LWE assumption in the sense of
Regev~\cite{regev}. We assume the displayed family directly. Independent
columns under one public matrix will be treated by replacing them
individually. No assumption about related secrets is used.

\subsection{Bounded errors on a fixed random tape}

\begin{proposition}\label{lem:sampling}
For $l\in\{p_0,N\}$ there is a deterministic polynomial-time map from
$lc_0+2n$ fair bits to $[-n^2,n^2]^l\cap\Z^l$ whose output law
$\widehat\chi^{[l]}$ has total variation distance from $\chi_n^l$ at most
\begin{equation}\label{eq:delta}
 \delta_l=l\bigl(4e^{-n^2/2}+4\cdot 8^{-16n^2}\bigr)+2^{-2n}.
\end{equation}
\end{proposition}

\begin{proof}
Truncate one coordinate at $\pm n^2$. On either tail successive
weights decrease by a factor at most $e^{-1}$, and the normalizing
sum is at least one. The omitted mass is at most $4e^{-n^2/2}$.
For each retained $j$, set $x=j^2/(2n^2)$ and replace $e^{-x}$ by
\[
 \left(\sum_{i=0}^{16n^2-1} x^i/i!\right)^{-1}.
\]
For $i\ge16n^2$, $x^i/i!\le (e n^2/(2i))^i\le 8^{-i}$. The positive
series has tail at most $2\cdot 8^{-16n^2}$. Since its partial sum
is at least one, the relative error of the reciprocal is at most this
same quantity. Normalizing costs at most $4\cdot8^{-16n^2}$ in
total variation. Replacing the coordinates in turn gives the first
term of \eqref{eq:delta}.

Partition $[0,1)$ lexicographically into half-open intervals of masses
equal to the rational product probabilities. Locate the point specified
by the uniform binary fraction on the tape. The discrepancy of one
interval is at most one grid step, and there are at most
$(2n^2+1)^l\le2^{lc_0}$ intervals. This gives the last term.
To locate the interval, select the next coordinate by its cumulative
probabilities and rescale the point within that subinterval. There are
polynomially many one-coordinate weights of polynomial bit length.
A common denominator can be taken to be the product of their
denominators, followed by normalization. After $l$ coordinates the
bit length grows at most linearly in $l$ times this bound plus the
tape length. No product table needs to be materialized.
\end{proof}

For the packed parameters we use this map. In particular, public
columns have bounded errors even on exceptional tapes. With our choice
of $N$,
\begin{equation}\label{eq:noise}
 N=n(288w^2+12w+2)\le302nw^2,\qquad
 N n^2\le302n^5<n^{12}/8\le P/8.
\end{equation}
Here $w\le n$ and $n\ge4$. The strict slack will accommodate rounding.

\subsection{The stream and its public matrix}

Sample $M\in\Z_P^{p_0\times n}$ uniformly. Define the seed and output
lengths of a step by
\begin{equation}\label{eq:stream}
 \kappa=na+p_0 c_0+2n=(20w+10)n,\qquad
 g=p_0a-\kappa=(28w-10)n>0.
\end{equation}
Use the first $na$ seed bits for $v$ and the rest for the $p_0$-error
tape. Serialize $Mv+e\bmod P$ in row order. Its first $\kappa$ bits
form the next seed and the remaining $g$ bits are emitted. Iterate
with the same $M$, concatenating emitted blocks and truncating to $m$.

For a positive upper bound $m_{\max}$ let $B=\ceil{m_{\max}/g}$.
A request for zero bits needs no step. Replace the
first $j$ step outputs by uniform strings, including their hidden next
seeds. At step $j+1$ the input is a fresh uniform seed independent of
$M$ and all preceding exposed bits. This is also true at the first
step by definition. A test for \eqref{eq:lwe} uses the given matrix
as $M$, invents the earlier emitted blocks uniformly, and computes
the whole suffix from the next seed contained in the given column.
The test can perform any public computation on $M$, including
generating other streams from seeds it knows. Consequently
\begin{equation}\label{eq:streamgap}
 \Delta_G\le B(\Delta_{\rm step}+\delta_{p_0}),
\end{equation}
where $\Delta_{\rm step}$ is the gap of the averaged LWE test.
This proves the stream property in Proposition~\ref{lem:slots}.
Each stream begins with an independent uniform seed. Coincidences
are allowed, and the public matrix is shared.

\paragraph{Averaging convention.}
For a list of $r$ transitions with a common direction of comparison,
the difference between endpoint probabilities is $r$ times the
\emph{signed} average difference. Taking the absolute value afterwards
gives one averaged test. Sampling the index by reducing
$\ceil{\log r}+2n$ bits modulo $r$ changes its law by at most $2^{-2n}$.
Each averaged gap below can thus be realized by a bounded-time test
with additive loss at most $2\cdot2^{-2n}$ before multiplying by $r$.
All lists are polynomially long.

\subsection{Subset sums with side information}

The following calculation serves both plain bit encryption and the
packed header. In the latter application the same subset coins appear
in many public components that remain visible after release.

\begin{proposition}[Conditional extraction]\label{lem:hash}
Let $r\leftarrow U_N$, let $F$ be a fixed function of $r$ with image
size at most $V$, and let $D_*$ consist of $j$ independent uniform
columns in $\Z_P^N$ independent of $r$. With $u$ uniform in $\Z_P^j$
and independent of the other variables,
\begin{equation}\label{eq:hash}
 \TV\big((D_*,F(r),D_*^\T r),(D_*,F(r),u)\big)
 \le \tfrac12\sqrt{VP^j2^{-N}}.
\end{equation}
\end{proposition}

\begin{proof}
The difference of two distinct binary vectors has a coordinate equal
to $1$ or $-1$, a unit even at our composite modulus. Their images
collide with probability $P^{-j}$. In a nonempty fiber of size $v$ the
expected collision probability is
$1/v+(1-1/v)P^{-j}$. Subtracting $P^{-j}$ gives the mean squared
Euclidean distance of the conditional output law from uniform.
Cauchy--Schwarz bounds its mean total variation by
$\tfrac12\sqrt{P^j/v}$. For the fiber selected by $r$,
$\E[1/v]=|\operatorname{im}F|/2^N$. Concavity of the square root
finishes the calculation. The public matrix $D_*$ is included in
both laws.
\end{proof}

\paragraph{A classical bit scheme.}
For each independent instance publish $(A,B')$ with
$B'=Av+e$, using $N$ rows and a fresh secret $v$ as above. Retain
$v$. To encrypt $b\in\bits$, choose $r\leftarrow U_N$ and send
\[
        (A^\T r,\ (B')^\T r+bP/2)\pmod P .
\]
Subtract the inner product of the first component with $v$ from the
second and choose the nearer of $0,P/2$ on the circle. Equation
\eqref{eq:noise} proves perfect correctness. The public key, secret
key and one ciphertext have respective bit lengths
\begin{equation}\label{eq:bitlength}
      p_1=N(n+1)a,\qquad s_1=na,\qquad c_1=(n+1)a .
\end{equation}

For each choice of challenge branch replace the public column by a
uniform one via \eqref{eq:lwe} and Proposition~\ref{lem:sampling}. The whole
public array is now uniform. Apply Proposition~\ref{lem:hash} with constant
$F$ and $j=n+1$. The raw subset sum is within
$\tfrac12\sqrt{P^{n+1}2^{-N}}$ of uniform jointly with the array.
Choosing messages after processing the array, adding the corresponding
offset and continuing the experiment are channels on this joint law.
Thus the bit scheme is IND-CPA secure, including against quantum
preprocessing. Encrypt strings bitwise with independent coins. A
polynomial hybrid embeds the supplied bit key at one designated
position and generates other encryptions under that key publicly.
We use this argument only where the corresponding secret is never
released.

\paragraph{Using only the packed assumption throughout.}
In Theorems~\ref{thm:joint}, \ref{thm:multi} and~\ref{thm:storage} one may instead
use \eqref{eq:bitlength} and include a uniform $p_0\times n$ matrix
in each independently drawn initial seed. Output that matrix followed
by the column in \eqref{eq:stream}. The matrix stays in the iterated
prefix. Uniformity of the whole input is required only at the step
under comparison in the hybrid. Both seed and output have gained
$p_0na$ bits, so the stretch remains $g>0$. Keep one extra bit
per step as in Section~\ref{part:basic}. The joint pseudorandomness
needed here is exactly \eqref{eq:lwe} projected to $p_0$ rows, up
to the sampler error. This realizes the two primitives from
\eqref{eq:lwe} alone. We use the lengths of Section~\ref{part:basic}
when displaying the costs of the batch and storage schemes.

\section{Local tests for a common prediction problem}\label{part:tests}

A receiver can sometimes check a proposed string much more easily
than it can produce the string. We use a binary test for the proposal.
At positive depth we need a bound on its mean acceptance operator,
even when the input contains a quantum program from the splitter.
At the root of the simultaneous construction we will only need an
averaged score on a fresh, independent proposal.

Circuit workspaces are finite dimensional. The statistical walk,
count and block estimates also apply to commuting algebras.
A binary test on a receiver
is represented by an effect $0\le E\le I$. For a list of effects on different
receivers put
\[
 \mathcal T_k(E)=\sum_{\substack{S\subseteq[p]\\ |S|\ge k}}
       \bigotimes_{i=1}^p
       \begin{cases} E_i & i\in S,\\ I-E_i & i\notin S.\end{cases}
\]
In the commuting model read the tensor signs between sites as
products. Use $I$ for $k\le0$ and zero for $k>p$. When substituting one effect $U$ for $V$
the difference is $(U-V)\otimes D$, where $0\le D\le I$ is the event of
\emph{exactly} $k-1$ hits on the other receivers. This follows by conditioning on
those hits. Consequently local order inequalities with additive scalar errors give
the same threshold inequality with the errors summed. No measurements are made on a
state in two different experiments to justify this comparison.

A family $E_i(x)$ has \emph{mean bound} $\alpha$ if
\begin{equation}\label{eq:mean}
       2^{-m}\sum_{x\in\{0,1\}^m} E_i(x)\ \preceq\ \alpha I.
\end{equation}
We require this for every fixed choice of the other inputs to the test. The state
actually tested can depend arbitrarily on $x$. Efficient tests will be uniform
quantum circuits using clean scratch space. The input register includes private
memory, retained randomness and any local program supplied by the splitter. One
may use a fixed universal circuit controlled by such a program, without
conditioning on a program measured at the split. Measurements and randomness within
a test may be purified by retaining their records. The reduction never needs a second
copy of the receiver input.

\subsection{Circuit convention and binomial filters}\label{part:filters}

The reduction has uniform descriptions of the receiver dilations,
including coherent controls and adjoints. The receiver's quantum
input, including any state prepared by the splitter, remains an
input register throughout. The uniform game has no external advice. The gate convention allows the adjoints and
controlled versions of the elementary gates, or their synthesis
to negligible error. In the latter case take, for example, operator
norm error $2^{-\lambda}$ per elementary use. A telescoping norm
bound gives negligible accumulated error over a polynomial circuit
for each fixed choice of the proof constants. We analyze the exact
circuits below. No coherent control of an unknown input state is
required.

For a purified test $U$ with accepting projection $\Pi$, its effect is the
zero-scratch block of $U^\dagger\Pi U$. A coherent, reversible sampler of a
classical parameter, followed by controlled tests with that register retained,
realizes the average effect. This applies to uniform bit strings and to all the
affine samplers used below.

We will use a contraction $R$ as a specified outcome operator. This means that the
component of the output with a designated success flag is $R|\psi\rangle$ with all
its other scratch reset. One can realize the effect $E$ itself as such an operator
by running $U$, flagging acceptance, undoing $U$, and including a clean-scratch
check in the flag. The complementary test gives $I-E$ as an outcome operator.
Composing these operations with fresh flags gives products as outcome operators. In
particular
\begin{equation}\label{eq:amp}
               I-(I-E)^{2N}
\end{equation}
is a test, obtained by accepting unless all $N$ applications of the outcome
operator $I-E$ succeed. This procedure is unitary with records until the final
readout. It makes no postselection assumption.

For any integer $L\ge1$ and $0\le\theta\le1$, define
\[
       r_\theta(u)=\Pr[\operatorname{Bin}(L,u)\le L\theta].
\]
We can use $r_\theta(F)$ as an outcome operator at cost $O(L)$ calls to a circuit
for $F$ and its inverse, with polynomial additional work. Here are details. Let $P$
project onto clean scratch and $Q=U^\dagger\Pi U$, so $PQP$ on the starting space
is $F$. Alternately measure $Q,P,Q,P,\ldots$ for $L$ steps, starting with previous
outcome 1. Count agreements with the immediately preceding outcome. For an
eigenvector $v$ of $F$ of eigenvalue $u\in(0,1)$, the second vector
$(Qv-uv)/\sqrt{u(1-u)}$ lies in $\ker P$. On this plane $P$ projects onto $v$ and
$Q$ onto the vector with coordinates $(\sqrt u,\sqrt{1-u})$. The planes for an
orthonormal eigenbasis are mutually orthogonal, by $Q^2=Q$ and the compression
identity. The cases $u=0,1$ are one-dimensional. Each next agreement therefore has
conditional probability $u$ regardless of previous outcomes. The low-count test has
effect $r_\theta(F)$ on the starting space, also on superpositions by
orthogonality. Recording outcomes coherently and using the preceding paragraph
gives the required outcome operator. This alternating measurement follows Marriott
and Watrous~\cite{mw}.
For a fixed-time approximate threshold instrument see also
\cite[Lemma~3]{bcg}.

For $a>0$ its error below $\theta-a$ or above $\theta+a$ is at most $\exp(-2La^2)$.
Indeed for a Bernoulli variable the log moment generating function after centering
has zero value and derivative at zero and second derivative at most $1/4$ (a tilted
Bernoulli variance). Apply the exponential Markov inequality to the sum with
exponent $\pm4a$.

All uses of inverses in these circuit facts are inverses of known local circuits on
the same workspace. A reduction uses one execution of the splitter, with no reset
of a challenge state, no second copy of advice, and no rewinding of a cryptographic
challenger. It is important that efficient local circuit descriptions are
available. We do not assume inverse access to an opaque physical receiver.

\subsection{A common panel of correct answers}\label{part:walk}

For a binary affine predicate, the signed observable of a receiver
separates the measurement from the correct answer. A projection for
one of $d$ symbols has no such representation with a single sign.
Instead we use the correct projections themselves. A common panel is
a list of $T$ questions with one prescribed correct symbol $a_t$ at
each index. All receivers see the same uniform index $t$. The panel
is a proof device. Its size will be polynomial even when $d$ is
exponential.

Let $P_{it}$ be the orthogonal projection accepting symbol $a_t$ at
site $i$. For circuits conjugate the output measurement by a purified
circuit, with malformed answers assigned a valid symbol. General
POVMs may be dilated locally. The column $(\sqrt{E_a})_a$ is an
isometry and extends on a doubled space by the usual block unitary
with complementary range and domain projections. Auxiliary spaces at
different sites are separate. We allow mutually commuting algebras
and take a unit vector $v$ representing the state, passing to a
vector representation if necessary. Define
\[
 W=\frac1T\sum_{t=1}^T\prod_iP_{it},\qquad
 F_i=\frac1T\sum_{t=1}^T P_{it},\qquad \alpha=1/d,\quad d\ge2 .
\]
The projections at one site may fail to commute. The following
calculation requires only a projection for the tested answer at each
index.

Choose a positive inverse-polynomial dyadic $\tau\le1/32$. Put
$c=\alpha+3\tau$, $\delta=\tau^2$, $c'=c/(1-\tau)$ and choose an integer
$L\ge\lambda/\tau^2$. At one site omit $i$. Enlarge the space once,
with clean inclusion $J$, and take a projection $R$ with
\[
 J^*RJ=r(F),\qquad
 r(u)=\Pr[\operatorname{Bin}(L,u)\le L(\alpha+2\tau)].
\]
For example the diagonal blocks $r(F),I-r(F)$ and off-diagonal
blocks $\sqrt{r(F)(I-r(F))}$ give such a projection. We shall use
the circuit dilation when implementing the test. Write
$S=I-R$, $P'_t=JP_tJ^*$ and $F'=JFJ^*$. Since $ur(u)\le c$ for
$u\le c$ and $r(u)\le e^{-2L\tau^2}\le c$ for $u>c$ eventually,
\[
 \|RF'R\|=\|F^{1/2}r(F)F^{1/2}\|\le c .
\]
The factor $1/c$ in the continuation map below uses precisely this
estimate. Define
\begin{equation}\label{eq:continuation}
 \Phi(Z)=\frac1{cT}\sum_t RP'_t ZP'_t R,\qquad
 D=\sum_{j\ge0}(1-\tau)^j\Phi^j(S),\qquad A=D+\delta I.
\end{equation}
The positive map has $\Phi(I)\preceq R$, so the series converges in
norm. Iterating $X\mapsto S+(1-\tau)\Phi(X)$ from zero gives
$0\preceq D\preceq I$. The stop projection satisfies $DS=SD=S$.
In particular $A$ commutes with $S$ and equals $1+\delta$ on its
range. The fixed point equation gives
\begin{equation}\label{eq:walkbound}
       \frac1T\sum_t RP'_t A P'_t R\preceq c'A .
\end{equation}

\begin{lemma}[Normalized walk]\label{lem:walk}
Let $w$ be $v$ with all the new scratch clean. Set
\[
 M=\ceil{2\lambda/\tau},\quad K=\ceil{\lambda/\delta},\quad
 D_0=\sum_{j<M}(1-\tau)^j\Phi^j(S),\qquad E=I-(I-D_0)^{2K}
\]
at each site. For polynomially bounded $p$ and all sufficiently large
$\lambda$,
\begin{equation}\label{eq:panelwalk}
 \langle v,Wv\rangle \le c'+6p^2\sqrt{3\delta+3P_*},
 \qquad P_*=\langle w,\prod_i E_i w\rangle .
\end{equation}
The same $P_*$ is obtained with the local effects compressed to the
initial clean spaces.
\end{lemma}

\begin{proof}
A large score must involve every site. To keep the loss polynomial
in $p$, distribute the input vector according to the local potentials
instead of taking a $p$th root. Let
\[
 N=\Big(\sum_i A_i^{-1}\Big)^{-1},\qquad
 w_i=A_i^{-1}Nw,\qquad h=\langle w,Nw\rangle .
\]
By joint functional calculus, $\sum_i w_i=w$, $A_iw_i=Nw$,
$\|w_i\|\le1$, and $b_{ij}=\langle w_i,w_j\rangle\ge0$ with
$\sum_{ij}b_{ij}=1$. Moreover
$\|S_i w_i\|^2\le\langle w_i,A_iw_i\rangle\le h\le2$.

For $i\ne j$ put $Z=(A_iA_j^{-1})^{1/2}$. Using
\eqref{eq:walkbound} and $Z^2w_i=w_j$ gives
\[
 \E_t\|ZP'_{it}R_iw_i\|^2\le c'b_{ij}.
\]
For the stop part the crucial inequality is $S_i\preceq A_i^2$,
which follows from the exact action of $A_i$ on the stop space. Thus
\begin{align}
 \E_t\|ZP'_{it}S_iw_i\|^2
 &\le (1+\delta)\langle w_i,S_i A_j^{-1} w_i\rangle \notag\\
 &\le (1+\delta)\langle w_j,A_j w_j\rangle\le2h .
 \label{eq:stoppart}
\end{align}
The last comparison uses $A_iw_i=A_jw_j$. By the triangle inequality
in the averaged norm, $\E_t\|ZP'_{it}w_i\|^2$ is at most
$(\sqrt{c'b_{ij}}+\sqrt{2h})^2$. The analogous estimate with $i,j$
interchanged uses $Z^{-1}$. With $U_t=\prod_{l\ne i,j}P'_{lt}$ we have
\[
 \langle w_i,(\prod_l P'_{lt})w_j\rangle
   =\langle ZP'_{it} w_i,U_t Z^{-1}P'_{jt} w_j\rangle .
\]
Only $U_t$ was commuted past $Z$. Cauchy--Schwarz gives the same
upper bound for the averaged real part. On the diagonal drop the
other projections and use $\|R_iF'_iR_i\|\le c$ to get
$(\sqrt{cb_{ii}}+\sqrt h)^2$. Since $c'<1$ and $h\le2$, each error
beyond $c'b_{ij}$ is at most $6\sqrt h$. Summation and clean
compression give $\langle v,Wv\rangle\le c'+6p^2\sqrt h$.

The tail $D-D_0=(1-\tau)^M\Phi^M(D)$ has norm at most $e^{-2\lambda}$.
In the harmonic inverse $N$ we can increase each $A_i$ to
$D_{0,i}+(\delta+e^{-2\lambda})I$ for an upper bound, by two order
reversals. This permits joint spectral calculus in the $D_{0,i}$.
Where any spectral value is below $\delta$ the new harmonic inverse
is at most $2\delta+e^{-2\lambda}$. Elsewhere
$\prod_i E_i\ge 1-p e^{-2\lambda}$ on that spectral region, and the
inverse is at most $2$. Hence $h\le3\delta+3P_*$. Compressing the
separate clean ancillas, including the original measurement
dilations, preserves the joint expectation.
\end{proof}

\subsection{Implementing the normalized continuation}\label{part:normalization}

The operator argument does not by itself supply an efficient test.
In the circuit model we need an outcome operator larger than the one
obtained by testing the projections in order. Repeating the latter
and conditioning on success could cost an exponential factor.

Let $T$ be a power of two. A coherent index, the projection $R$ and
the clean-supported tests give the outcome operator
\[
 V\xi=T^{-1/2}\sum_t\ket t P'_tR\xi,\qquad
 V^*V=RF'R\preceq c I .
\]
The desired continuation has outcome $V/\sqrt c$. To approximate
it, we first attenuate the singular values and then amplify by a
fixed number of reflections. The agreement-count procedure in
Section~\ref{part:filters} with grid acceptance probability $f(j/l)$
implements the Bernstein polynomial
\[
  \sum_{j=0}^l f(j/l)\binom lj F^j(I-F)^{l-j}
\]
as an effect and hence as a specified outcome operator. In particular
its low-count projection supplies the dilation $R$ above.

Choose an odd $H\ge4/\tau$ of order $1/\tau$. For $0\le s\le1$ put
$z=\arcsin\sqrt{\min(s/c,1)}$ and
\[
 g(s)=\frac1{H\sqrt c}\,
          \frac{\operatorname{sinc}(z/H)}{\operatorname{sinc}(z)},
 \qquad \operatorname{sinc}(z)=\frac{\sin z}z,\quad
 \operatorname{sinc}(0)=1 .
\]
This function takes values in $[0,1]$ since $\operatorname{sinc}(z)
\ge2/\pi$. It has modulus of continuity
$O(\sqrt{|s-s'|}/(Hc))$. Indeed
$|\sin^2 z-\sin^2 z'|\ge\sin^2|z-z'|$ on the indicated interval,
and sinc and its reciprocal have bounded derivatives there.
By the variance of a binomial proportion its Bernstein polynomial
of degree $l$ approximates it within $O(l^{-1/4}/(Hc))$ uniformly.
Grid values can be rounded to dyadics at any inverse-polynomial
accuracy in polynomial time by bisection on $\sin^2z$ and Taylor
evaluation, using this square-root modulus near the endpoints.

Apply the rounded filter $\widehat g(V^*V)$ followed by $V$. On a
right singular vector with singular value $t$ the success amplitude
in the corresponding left direction is $u=t\widehat g(t^2)$.
Apply $(H-1)/2$ amplitude amplification iterations~\cite{bhmt}. Reflect about the image
of the entire clean input subspace after flipping the success sign.
In the plane of the normalized good and bad components the product
rotates by $2\arcsin u$ per iteration. Diagonalization of the
compressed success effect makes the planes orthogonal, with zero
amplitudes remaining zero. The new amplitude is $\sin(H\arcsin u)$.
With exact $g$ this equals $t/\sqrt c$ for $t\le\sqrt c$.
The odd polynomial $\sin(H\arcsin u)$ has derivative bounded by
$H^2$ on $[-1,1]$, as follows by expressing it as a signed
$\cos(H\arccos u)$ and using $|\sin(Hv)|\le H|\sin v|$.
Thus any inverse-polynomial operator accuracy costs polynomial
time. No reflection depends on an unknown input vector.

To implement $D_0$, stop and accept on $S$. On $R$ continue with
probability $1-\tau$ using the normalized outcome, rejecting on
failure. Retain its index and never use it again. Reject after $M$
unsuccessful stops. With exact normalization the continuation is
$\Phi$ in the effect picture. The extra $R$ does not change $V$.
Norm error $\xi$ in the contraction costs at most $2\xi$ per step
by subtraction of the two factors, hence at most $2M\xi$ before
the final power filter \eqref{eq:amp}. Telescoping the power costs
a further factor $2K$. For every fixed $e>0$ we obtain actual circuit
effects $\widehat E_i$ within $\lambda^{-e}$ of the clean compressions
in Lemma~\ref{lem:walk}. All these precision choices belong to the
proof.

\subsection{Independent symbols on a panel}\label{part:moment}

We need the mean of one local test when its proposed answer list is
independent of the state. Its walk revisits indices, so the list must
be held fixed during the walk. We first treat independent uniform
symbols $a_t$ for fixed question and measurement families. Choose
\begin{equation}\label{eq:panelpars}
 \begin{aligned}
 k&=\lambda+M(1+\ceil{\log_2(1/\tau)}),&
 L&=\ceil{2k/\tau^2},\\
 T&=2^{\ceil{\log_2(16(M+k)^2/\tau^2)}},&
 \sigma&=e^{-2L\tau^2}+(k+1)16^{-k}.
 \end{aligned}
\end{equation}
These values are polynomially bounded for fixed inverse-polynomial
$\tau$.

\begin{lemma}[Conditioned panel words]\label{lem:moment}
At each site, with the notation of Lemma~\ref{lem:walk},
\begin{equation}\label{eq:panelmean}
             \E J^*EJ\preceq 2K M^3\tau^{-M}\sigma I .
\end{equation}
The right side is negligible. It suffices that the projections are
independent across indices with mean $\alpha I$ at each index.
\end{lemma}
\begin{proof}
Fix the random data at any set of at most $M$ indices. Write
$F-\alpha I=T^{-1}\sum_t X_t$ with $X_t=P_t-\alpha I$. These are
self-adjoint contractions. In a word of length $2k$ any unfixed
index occurring once gives expectation zero by averaging it alone.
The remaining words use at most $k$ distinct unfixed indices. Their
number is at most $(k+1)T^k(M+k)^{2k}$, by first naming those indices.
No factors were permuted. Below $\alpha+\tau$ the filter rejects
with probability at most $e^{-2L\tau^2}$, and above it the rescaled
moment dominates one. Thus, still conditionally,
\[
 \E(I-r(F))\preceq e^{-2L\tau^2} I+
      \tau^{-2k}\E(F-\alpha I)^{2k}\preceq \sigma I.
\]

For a unit vector $u$ and a fixed word $t_1,\ldots,t_j$, $j<M$, the
term of $\langle u,J^*\Phi^j(S)Ju\rangle$ before averaging the word is
\[
 c^{-j}\|S J P_{t_j}r(F)\cdots P_{t_1}r(F)u\|^2 .
\]
Fix the data at all indices in the word. Remove the $r(F)$ factors
one by one from the right. The next removed factor acts on a fixed
unfiltered prefix of norm at most one. The averaged $L^2$ cost of
the difference is at most $\sqrt\sigma$, since
$(I-r(F))^2\preceq I-r(F)$. The unfiltered term also costs at most
$\sqrt\sigma$ because $J^*SJ=I-r(F)$. The squared norm is therefore
at most $(j+1)^2\sigma$ in expectation. Sum over $j$ and use
$c\ge\tau$ and $E\preceq2KD_0$ to obtain \eqref{eq:panelmean}.
The choice of $k$ absorbs the entire factor $\tau^{-M}$.
\end{proof}

\subsection{A masked function on classical questions}\label{part:tree}

Use the first $2\kappa$ output bits of the stream in
Section~\ref{part:basic} as a doubling generator. Following
Goldreich, Goldwasser and Micali~\cite{ggm}, start from a
$\kappa$-bit seed $u$ and descend a binary tree for the $\lambda$
successive bits of $r$, taking the indicated half of the generator
output as the next seed. Let $f_u(r)$ be the first $\lambda$ bits at
the leaf. Define the top function by
\begin{equation}\label{eq:tree}
 x=(u,z)\in\bits^{\kappa+\lambda},\qquad h_x(r)=f_u(r)\oplus z .
\end{equation}
For a polynomial panel of classical points independent of $u$, replace
expansions of the visited prefixes by independent uniform child pairs
one level at a time. Once earlier levels have been replaced, each
distinct parent seed is fresh uniform and used only in its own
expansion. Each step is a doubling-generator comparison. A uniform
choice among padded, oriented steps gives the average signed gap.
The result is a uniform string per distinct leaf. This argument uses
only evaluations at a classical list of points.

In the application the tested symbol is the first $\ell$ bits of
$h_x(r)$ for $1\le\ell\le\lambda$. Whenever the split state given $x$
and the exterior data is independent of the uniform question $r$,
sample $T$ independent uniform points $r_t$ after the split. A common
uniform index has the original question law. The collision probability
is at most $T^2 2^{-\lambda}/2$. The receiver circuit on $r_t$ will
use a release determined by that point and fixed exterior data. Only
the list of tested symbols carries $x$ into the test circuit.

\paragraph{The independent-input comparison.}
Suppose now that a fresh uniform test input $x$ is independent of
the efficiently prepared state and the other test parameters. Replace
the leaf strings as above. Conditional on distinct points, adding a
common independent $z$ and truncating still gives independent uniform
symbols. By \eqref{eq:panelmean} and the circuit precision bound, the
averaged acceptance of a designated site satisfies
\begin{equation}\label{eq:freshlabel}
                 \Pr[\widehat E_i\text{ accepts}]
                 \le\lambda^{-e}+\negl(\lambda).
\end{equation}
Inactive positions can contribute zero. This is a comparison of
efficient experiments averaged over their coins. The actual state at
the root can depend strongly on its label $x$, so we cannot use
\eqref{eq:freshlabel} on that state with that label. The first
branch in Section~\ref{part:branching} creates exactly one place to
use it with an independent label.

\subsection{A binary affine mask with a pointwise mean bound}\label{part:mask}

For Theorem~\ref{thm:multi} we use a different top predicate.
Its Walsh coefficients give a uniform operator bound without a
computational comparison of panel symbols.
Fix $B=2^{\lceil\log_2\lambda\rceil}$, where $\lambda\ge2$.
It will also be the number of possible digits at a branching step.
In the next two lemmas $m,n$ denote local label lengths.

Let $x\in\mathbb F_2^m$, and let $v$ purify the receivers' state, possibly
depending on $x$ and other fixed data. A uniform $r\in\mathbb F_2^{m+1}$,
independent of this ensemble, is supplied at the second stage. The target is
$r\cdot(x,1)$. The affine constant is convenient in the construction. The circuits
may compute their actual release input from $r$ and the fixed data, independently
of $x$. Denote joint prediction success by $P_{\rm pred}$.

\begin{lemma}[One common mask]\label{lem:mask}
Under the circuit convention above, fix any positive integer $k$
and put $\eta=B^{-k}$. There are uniform efficient local tests $E_i(x)$ of mean
bound $2N\,2^{-m}$, $N=\lceil\lambda/\eta^2\rceil$, such that for all sufficiently
large $\lambda$ (for each fixed polynomial bound on $p$), with $P_*=\mathbb E\langle v,\prod_i
E_i(x)v\rangle$,
\begin{equation}\label{eq:GL}
 P_{\rm pred}\le \tfrac12+\eta+
       \tfrac{p^2}{2}\sqrt{(2\eta^2+2P_*)/\eta}.
\end{equation}
Averages include any exterior data. Each test uses the same circuit
for all labels, taking the label as input.
\end{lemma}

\begin{proof}
Include local workspace in the state, initially clean. The signed bit measurements
can be written as reflections $B_{i,r}$ by conjugating the output sign by the
purified receiver circuit. Put $\chi_r=(-1)^{r\cdot(x,1)}$ and
\[
 P_{i,r}=(I+\chi_r B_{i,r})/2,\quad H_i=H_i(x)=\mathbb E_r\chi_r B_{i,r},
 \qquad T_i(Z)=\mathbb E_r B_{i,r}ZB_{i,r}.
\]
Summing the squares of the Walsh coefficients over \emph{all} $m+1$ bit labels
gives $I$ by orthogonality and $B_{i,r}^2=I$. Thus $\sum_x H_i(x)^2\preceq I$.
Define
\[
 D_i(x)=\eta\sum_{j\ge0}(1-\eta)^j T_i^j(H_i(x)^2),\qquad
 L_i=D_i(x)+\eta^2 I .
\]
Positivity, unitality and norm convergence give $\sum_x D_i(x)\preceq I$,
$L_i\succeq\eta H_i^2$ and $T_i(L_i)\preceq L_i/(1-\eta)$.
For the last inequality subtract the shifted series to obtain
$L_i-(1-\eta)T_i(L_i)=\eta H_i^2+\eta^3 I$.

Use the harmonic sum and the split
\[
 N_0=(\textstyle\sum_i L_i^{-1})^{-1},\qquad v_i=L_i^{-1}N_0 v,
 \qquad A=\mathbb E\langle v,N_0v\rangle .
\]
These expressions are for analysis only. The $L_i$ act on separate factors. Thus
$\sum_i v_i=v$, $L_i v_i=N_0 v$, $\|v_i\|\le1$ and the inner products $\langle
v_i,v_j\rangle$ are real nonnegative. Joint spectral calculus gives
\begin{equation}\label{eq:harmonic}
 \eta\,\mathbb E\|H_i v_i\|^2
 \le\mathbb E\langle v_i,L_i v_i\rangle\le A.
\end{equation}

Write $W=\mathbb E_r\prod_i P_{i,r}$ with all other data fixed. A diagonal term
$\langle v_i,Wv_i\rangle$ is at most $(\|v_i\|^2+\|H_i v_i\|)/2$. For $i\ne j$ let
$Z=(L_iL_j^{-1})^{1/2}$ and $U_r=\prod_{l\ne i,j}P_{l,r}$. At the very same mask,
\[
 \langle v_i,(\prod_l P_{l,r})v_j\rangle
   =\langle ZP_{i,r}v_i,U_r Z^{-1}P_{j,r}v_j\rangle .
\]
Only $U_r$ must commute with $Z$. The real part is bounded by half the sum of the
two squared norms after dropping $U_r$. For the first one,
\[
 \mathbb E_r P_{i,r} L_i P_{i,r}
 \preceq cL_i+\tfrac14(H_iL_i+L_i H_i),\qquad
 c=\tfrac14(1+(1-\eta)^{-1}).
\]
Multiply by the commuting $L_j^{-1}$ and use $L_iL_j^{-1}v_i=v_j$. This bounds
$\mathbb E_r\|ZP_{i,r}v_i\|^2$ by
$c\langle v_i,v_j\rangle+\operatorname{Re}\langle H_i v_i,v_j\rangle/2$.
Interchanging $i,j$ bounds the second norm. With $h_i=\|H_iv_i\|$, the contribution of an ordered pair is at
most $c\langle v_i,v_j\rangle+(h_i+h_j)/4$, including the diagonal
since $c\ge 1/2$. Sum over pairs, use
$\sum_{ij}\langle v_i,v_j\rangle=1$, and apply
$\E h_i\le\sqrt{A/\eta}$ from \eqref{eq:harmonic}. This gives
\[
                    P_{\rm pred}\le c+\tfrac{p^2}{2}\sqrt{A/\eta}.
\]

A direct estimate through a geometric mean would introduce a
$p$th root of a small probability. Instead we amplify a test for
each supplied label before comparing with the harmonic sum. Truncate $D_i$ to $0\le
j<J=\lceil 2\lambda/\eta\rceil$, writing $\widehat D_i$ for the result. The omitted
norm is at most $e^{-2\lambda}$. This is an efficient test. An $\eta$ coin uses
exactly
$k\log_2 B$ fair bits, succeeding when all are zero. Thus no parameter
advice is required. Toss independent $\eta$ coins until the first success or the
cutoff, rejecting on timeout. Before testing $H_i(x)^2$, apply $j$ independent
uniform-mask reflections. To test $H_i(x)^2$, prepare a uniform mask register,
apply the phase $\chi_r$ and the controlled reflection, then undo the preparation.
Accepting on the zero mask register has precisely that effect. All randomness can
be coherent.

Use \eqref{eq:amp} to take $E_i=I-(I-\widehat D_i)^{2N}$. The scalar inequality
$1-(1-u)^{2N}\le2Nu$ proves \eqref{eq:mean} with the stated bound. To compare with
the infinite sum, set
\[
 \widetilde L_i=\widehat D_i+(\eta^2+e^{-2\lambda})I,\qquad
 \widetilde N=(\textstyle\sum_i\widetilde L_i^{-1})^{-1}.
\]
Since $L_i\preceq\widetilde L_i$, inversion reverses order twice to give
$N_0\preceq\widetilde N$. Order reversal follows by conjugating by the inverse
square root of the smaller positive definite operator and inverting eigenvalues.
This step needs no commutation between the full and truncated sums at a receiver.

On a common eigenspace of the $\widehat D_i$, if any eigenvalue is at most
$\eta^2/2$, then $\widetilde N\le2\eta^2$ there for sufficiently large $\lambda$.
Otherwise the product of the $E_i$ there is at least $1-p e^{-\lambda}$, and
$\widetilde N\le 1+\eta^2+e^{-2\lambda}$. Hence $N_0\preceq\widetilde N\preceq
2\eta^2 I+2\prod_i E_i$ for sufficiently large $\lambda$. Taking the expectation in
the definition of $A$ gives
$A\le 2\eta^2+2P_*$. This proves \eqref{eq:GL} since $c\le1/2+\eta$.
The coefficient of the square root grows only quadratically in $p$.
\end{proof}

\section{Comparing counts across sub-batches}\label{part:count}

We now transfer the excess of one receiver from a parent to its
children. The obstacle is local. Two different child tests can act on
the same quantum memory, so their successes need not have a joint
distribution. We compare a running count with the next count using
a separate three-outcome measurement at each step.

Let $m\ge1$ and $n=m+\lambda$. Let $M_j=(A_j,c_j)$ represent the affine function
$h_{M_j}(y)=A_j y+c_j$ from $n$ bits to $m$ bits. Write $M=(M_1,\ldots,M_B)$. A
free map has independent uniform entries. Given fixed child strings
$y_1,\ldots,y_B$, define law $\mu_j$ for $0\le j\le B$ by drawing $x$ uniformly on
$m$ bits and drawing independent maps conditional on $x$ as follows.

\begin{itemize}
\item For $l\le j$, draw $A_l$ freely and set $c_l=x+A_ly_l$.
\item For $l>j$, draw a free map.
\end{itemize}

Thus $\mu_0$ is independent of the child strings. Under $\mu_B$ all child strings
map to the common $x$.

Let $E_i(x,M)$ be local effects. All auxiliary parameters of the
tests are fixed and exclude the child strings. The joint state can
depend arbitrarily on the $y_j$, but is fixed before the draw from
$\mu_B$. Let $q_1,\ldots,q_B$ be nonnegative counts and
$q'=\sum_j q_j$. Write $F_{ij}=\E_{\mu_j} E_i(x,M)$.
The two root constructions differ at $j=0$. We state the count
inequality with an explicit initial event so we can use it even
when the parent has no pointwise mean bound.

\begin{lemma}[Count comparison]\label{lem:count}
Fix an integer $C\ge3$ and set
$a=B^{-C}$, $L=\ceil{\lambda/a^2}$, $N=a^{-2}$, $b_0=e^{-2\lambda}$.
For sufficiently large $\lambda$ there are effects $S_{i0}$ and
$Q_{ij}(y_1,\ldots,y_j)$ such that, for every tuple of child strings,
\begin{align}
 S_{i0}&\preceq F_{i0}/a+2b_0 I,\label{eq:zero}\\
 \E_{\mu_B}\mathcal T_{q'+1}(E(x,M))
 &\preceq \mathcal T_1(S_{\cdot0})+
   \sum_{j=1}^B\mathcal T_{q_j+1}(Q_{\cdot j})
    +p(Ba+u+2\sqrt u) I ,\label{eq:count}
\end{align}
where $u=(3B+3)a+b_0^2$. For every fixed earlier prefix,
\begin{equation}\label{eq:childmean}
 2^{-n}\sum_{y_j}Q_{ij}\preceq\beta I,\qquad
 \beta=2N(2^{1-\lambda}/a^2+2b_0^2+2b_0).
\end{equation}
If $F_{i0}\preceq aI$ at every site, one may instead take
$S_{i0}=0$ and $u=(3B+1)a+b_0^2$ throughout. This applies in
particular under \eqref{eq:mean} with $\alpha\le a$ at every fixed
$M$. Under the circuit convention of Section~\ref{part:tests}, each
child test has polynomial cost, with $O((N+1)(L+1))$ calls to the
parent test or its inverse, independently of the number of earlier
children apart from preparing the parameters.
\end{lemma}

\begin{proof}
We first bound the average effect of imposing one affine constraint.
We then turn the bound into an exclusive new outcome. Finally we
compare the true joint test, with its common random choice, to the
last running count.

\paragraph{One extra affine constraint.}

Fix a receiver for the moment. Let
\[
        F_j=\mathbb E_{\mu_j} E_i(x,M).
\]
These effects are implementable by the samplers above. For fixed earlier strings and variable $y=y_j$,
\begin{equation}\label{eq:affine}
       2^{-n}\sum_y (F_j(y)-F_{j-1})^2\ \preceq\ 2^{-\lambda}I.
\end{equation}
Indeed, under $\mu_{j-1}$ the density change minus one is
$g_y=2^m\mathbf{1}_{h_{M_j}(y)=x}-1$. The $g_y$ are orthogonal in scalar $L^2$ with
squared norms $2^m-1$. For two distinct inputs the affine outputs are independent
uniform even given $x$ and the other maps, since the dot product of each row with
the nonzero difference is a fair bit and the offset is independent. For any $v$,
apply the orthogonal projection inequality to the vector-valued function
$E_i(x,M)v$ and the $g_y$. It gives
$\sum_y\|(F_j(y)-F_{j-1})v\|^2\le(2^m-1)\|v\|^2$.
Dividing by $2^n$ proves \eqref{eq:affine}.

\paragraph{Filters with separated cutoffs.}

For the general bound let
$\theta_j=(3j+2)a$, $R_j=r_{\theta_j}(F_j)$ and
$S_j=I-R_j^2$ for $0\le j\le B$. These $R_j$ are binomial
polynomials, distinct from the dilation projection of the walk.
Below $a$ the scalar $S_0$ is at most $2b_0$, and above $a$ it is
at most $F_0/a$ in spectral calculus. This proves \eqref{eq:zero}.
For the special case $F_0\preceq a I$, set $\theta_j=3ja$ instead,
take $R_0=I$, $S_0=0$, and use the same filter definitions for
$j\ge1$. In both cases $u=\theta_B+a+b_0^2$. We claim, with
$R=R_{j-1}$,
\begin{equation}\label{eq:stack}
 \mathbb E_y\, R S_j(y)R\ \preceq\
                   (2^{1-\lambda}/a^2+2b_0^2+2b_0)I.
\end{equation}
Let $P$ be the spectral projection of $F_{j-1}$ for the interval ending at
$\theta_{j-1}+a$, and $P_y$ that of $F_j(y)$ for the interval starting at $\theta_j-a$.
Then
$\|(I-P)R\|\le b_0$ (in the special case $P=I$ at $j=1$), and $S_j(y)\preceq P_y+2b_0 I$.

Here the spectral projections need not commute. We use
a separated-spectrum argument as in \cite[Lemma~4]{bcg} after
forming one column over all possible new labels. The averaging in
\eqref{eq:affine} controls this column directly. As a column from
$\operatorname{ran}P$ to $\bigoplus_y\operatorname{ran}P_y$ form $X=(2^{-n/2}P_y
P)_y$. Take $D$ block diagonal with $F_j(y)$ restricted to those high spaces, and
$G$ the restriction of $F_{j-1}$ to the low space. Then
\[
 D X-XG=Y=\big(2^{-n/2}P_y(F_j(y)-F_{j-1})P\big)_y,\qquad
 \|Y\|\le2^{-\lambda/2}.
\]
Indeed, for $\Delta_y=F_j(y)-F_{j-1}$, \eqref{eq:affine} gives
\[
 Y^\dagger Y=2^{-n}\sum_y P\Delta_yP_y\Delta_yP
 \preceq 2^{-n}\sum_yP\Delta_y^2P\preceq 2^{-\lambda}P.
\] The bottom of the spectrum of $D$ exceeds the top of that of $G$ by at least
$a$. Integrating the derivative of $e^{-tD}X e^{tG}$ gives
$X=\int_0^\infty e^{-tD}Y e^{tG}\,dt$, whence $\|X\|\le2^{-\lambda/2}/a$. Empty
spaces cause no contribution. Decompose $Rv$ into its $P$ and $I-P$ parts. The
inequality $\|z+w\|^2\le2\|z\|^2+2\|w\|^2$ now gives \eqref{eq:stack} on every
vector. This use of a column of operators avoids any dimension factor.

\paragraph{Accounting for a new hit.}

Set $D_j=R S_j R$ and
\begin{equation}\label{eq:increment}
          Q_{ij}=R\,[I-(I-D_j)^{2N}]\,R.
\end{equation}
This is an efficient effect by Section~\ref{part:tests}. Apply the outcome operator
$R$ first and, upon its success, run the amplified test of $D_j$. The latter itself
uses $R$ followed by the $S_j$ test. Since $Q_{ij}\preceq 2N R D_j R$ and $R$ is
independent of $y_j$, \eqref{eq:stack} proves \eqref{eq:childmean}.

The two estimates needed for comparing counts are
\begin{equation}\label{eq:exclusive}
       S_{j-1}+Q_{ij}\preceq I,\qquad
       S_j\preceq S_{j-1}+Q_{ij}+aI.
\end{equation}
The complement of the sum is $R(I-D_j)^{2N}R$. The row with entries $S_j^{1/2}$ and
$R(I-D_j)^N$ has a block Gram matrix with diagonal blocks at most $I$. The
off-diagonal block has squared norm
\[
 \|(I-D_j)^N D_j(I-D_j)^N\|
      \le \max_{0\le t\le1} t(1-t)^{2N}\le 1/(2N+1)\le a^2 .
\]
The Gram matrix is at most $(1+a)I$, by bounding the mixed term on a pair of
vectors. The row times its adjoint is bounded by the same scalar. This proves
\eqref{eq:exclusive} without moving $R$ through $S_j$.
The slack has a specific purpose. If $R$ projects onto the first
coordinate and $S_j$ onto $(\sqrt t,\sqrt{1-t})$, $0<t<1$, then
$\det(S_j-S_{j-1}-Q_{ij})=-t(1-t)^{2N}$. Thus zero slack would
fail for general noncommuting projections.

Restore the receiver index, writing $S_{\cdot j}$ for the list. Let
$k_j=1+\sum_{l\le j}q_l$, $k_0=1$. By \eqref{eq:exclusive} and the pivotal-effect
identity of Section~\ref{part:tests},
\begin{equation}\label{eq:telescope}
 \mathcal T_{k_j}(S_{\cdot j})\preceq
    \mathcal T_{k_{j-1}}(S_{\cdot,j-1})+
    \mathcal T_{q_j+1}(Q_{\cdot j})+paI.
\end{equation}
Indeed each receiver has a three-outcome POVM with effects $S_{i,j-1},Q_{ij}$ and
the complement. If the total of the first two counts reaches $k_j$, then the first
reaches $k_{j-1}$ or the second reaches $q_j+1$. Summing the positive effects for
these classical outcomes proves the inequality. This is a fresh comparison for each
$j$. It does not require a joint measurement of all the $Q_{ij}$ at one receiver.
Summing \eqref{eq:telescope} leaves exactly
$\mathcal T_1(S_{\cdot0})$ at the initial end, with coefficient one.

\paragraph{The same keys at every receiver.}

It remains to replace the actual effects by $S_{\cdot B}$ before applying
\eqref{eq:telescope}. The common draw of $x,M$ prevents a product of independent
averages. For one substitution write $S=S_{iB}$, $F=F_{iB}$ and let $D(x,M)$ be the
pivotal effect of the other receivers, including any substitutions already made.
For a fixed unit vector $v$ decompose it as $Sv+(I-S)v$. In the expectation of
$E_i(x,M)\otimes D(x,M)$, the first diagonal term is bounded by the expectation of
$S\otimes D(x,M)$ on $v$ since $E_i\preceq I$ and $S^2\preceq S$. The second is at
most
\[
      \|(I-S)F(I-S)\|\le u
\]
by dropping $D$ and using the filter bound above $\theta_B+a$. The cross terms
together cost at most $2\sqrt{u}$ by Cauchy--Schwarz, including the classical
average. This works for every $v$ independent of the draw. Summing $p$
substitutions and then \eqref{eq:telescope} proves \eqref{eq:count}.

Finally \eqref{eq:increment} uses only two binomial filters constructed
\emph{directly} from $F_{j-1},F_j$. Each uses the parent circuit with fresh
classical parameters in superposition. No earlier child test is invoked in building
a later child test. This proves the circuit bound.
\end{proof}

\section{The quantum block at a singleton}\label{part:block}

When the sub-batch contains one ciphertext, two receivers passing
the test would suffice. We need a bound for testing a uniform label $x$
even if the actual block encodes an arbitrary fixed function of $x$.
We adapt the hash and phase method of \cite{realsigns} to this purpose. Let the block
input length be $L$, the redundancy $s=\lambda$, the number of qubits $n=L+s$, and
$d=2^n$. A uniform key $k$ consists of an $L$-bit $w$, an $s\times L$ binary Hankel
matrix $A$ and an $n\times n$ binary Hankel matrix $D$. All anti-diagonal bits for
each matrix are independent, and the components are independent. Thus
\[
                  K=L+(n-1)+(2n-1)=L+3n-2 .
\]
The square matrix is symmetric. For $f_D(y)=y^{\mathsf T}Dy\bmod4$ using integer
lifts, encrypt $z$ by sampling a private uniform $s$-bit $t$ and preparing
\[
    \operatorname{diag}_y(\mathrm i^{f_D(y)})\,
    H_2^{\otimes n}|z+w+A^{\mathsf T}t,t\rangle ,
\]
where $H_2$ is the normalized Hadamard. Invert the diagonal and Hadamards, measure,
then add the mask and the hash to the first part. This decrypts exactly.
Single-qubit phase gates and controlled signs suffice for the diagonal.
For each fixed $t$ these amplitudes form a quaternary Hankel codeword
in the terminology of \cite[Definition~4 and Sections~3--4]{cgs}.
The $2^s$ possible private suffixes give orthogonal input strings.
The density matrix is consequently a rank-$2^s$ projection divided by
$2^s$.

Let $\rho_{k,z}$ be the density matrix averaging $t$ and let
$F_{k,z}=d\rho_{k,z}^{\mathsf T}-I$, with computational-basis transpose. For fixed
$z$,
\begin{equation}\label{eq:cov}
 \mathbb E_k F_{k,z}=0,\qquad
 \mathbb E_k\left|\sum_{ij}(F_{k,z})_{ij}v_{ij}\right|^2
       \le 2^{-s}\sum_{ij}|v_{ij}|^2.
\end{equation}
For endpoints $y,y'$ with binary difference $J=(u,v)=y+y'$, averaging the Walsh
character over $t$ gives the corresponding entry of $d\rho^{\mathsf T}$ as
\[
   \mathrm i^{f_D(y')-f_D(y)}(-1)^{u\cdot(z+w)}\mathbf{1}_{Au=v}.
\]
The diagonal is one. A nonzero off-diagonal term needs $u\ne0$, so the mask centers
it. In a covariance with conjugation the two $u$'s must agree by the mask, then so
must the two $v$'s. The identity $f_D(y+J)-f_D(y)=f_D(J)+2y^{\mathsf T}DJ\bmod4$
follows by expanding the binary sum as an integer sum minus twice the carries,
using symmetry. For fixed nonzero $J$, $DJ$ is uniform. Thus the two first
endpoints must agree too. Finally $Au$ is uniform, giving the bound $2^{-s}$ on
each diagonal covariance. In either Hankel calculation the linear forms in the
anti-diagonals are shifts of a nonzero vector and have distinct last nonzero
positions. This proves uniformity and \eqref{eq:cov}.

\begin{lemma}[One active block]\label{lem:active}
Let $x$ be a uniform string and $k$ an independent uniform key.
After fixing exterior data the input to a fixed splitting channel is
$\rho_{k,z(x)}\otimes\sigma$ for an arbitrary fixed map $z$ and
fixed auxiliary state $\sigma$. In particular the active block's
private coins $t$ are fresh, independent of all auxiliary registers
and still averaged in $\rho_{k,z(x)}$. Two receivers subsequently have effects
$E_1(k,x),E_2(k,x)$ in commuting algebras obeying
\eqref{eq:mean} for each $k$. Then their simultaneous
acceptance probability is at most
\begin{equation}\label{eq:active}
                         \sqrt{2^{-s}+2\alpha+\alpha^2}.
\end{equation}
\end{lemma}
\begin{proof}
On the finite input reference and the common output space use
\[
 W=\E_{k,x}[(I+F_{k,z(x)})\otimes E_1(k,x)E_2(k,x)],\qquad
 W_i=\E_{k,x}[(I+F_{k,z(x)})\otimes E_i(k,x)].
\]
By \eqref{eq:choi} and its commuting formulation the expectation of
$W$ in the normalized channel state gives the probability.
These marginal tests retain the shared reference. They obey $0\preceq W\preceq W_i\preceq I$ by \eqref{eq:cov}. Write $W_i=D_i+U_i$,
where $D_i$ is the identity-reference contribution of norm at most $\alpha$.

For two different groups the centered parts satisfy $\|U_1U_2\|\le2^{-s}$. To see
this, first fix the two string indices in the two separate
averages. For $U=\E_k F_{k,z}\otimes B_k$ on receiver 1, \eqref{eq:cov}
and \eqref{eq:dual} give
$\sum_{ij}U_{ij}^\dagger U_{ij}\preceq 2^{-s}I$.
For $V=\E_{k'} F_{k',z'}\otimes C_{k'}$ on receiver 2 the
adjoint version gives $\sum_{jl}V_{jl}V_{jl}^\dagger\preceq 2^{-s}I$.
Proposition~\ref{lem:overlap} bounds $\|UV\|$ by $2^{-s}$.
Now average over the two string indices. These separate indices arise
in the product of the averaged marginals. The joint operator $W$
still uses the same key and label at both sites.

Expanding as
$W_1W_2=U_1U_2+D_1W_2+W_1D_2-D_1D_2$ proves the bound on its norm by the radicand
of \eqref{eq:active}.

For $\xi>0$, put $C_i=(W_i+\xi I)^{-1/2}W^{1/2}$.
Since $C_i C_i^*\preceq I$, factoring $W$ as
$C_1^*(W_1+\xi I)^{1/2}(W_2+\xi I)^{1/2}C_2$ and taking
$\xi\downarrow0$ gives
\[
 \|W\|\le\|W_1^{1/2}W_2^{1/2}\|\le\sqrt{\|W_1W_2\|}.
\]
The squared middle norm is the spectral radius of
$W_2^{1/2}W_1W_2^{1/2}$. The nonzero spectra of $AB$ and $BA$
coincide by the resolvent identity. This proves \eqref{eq:active}
without a closed-range or eigenvector assumption.
\end{proof}

\section{A classical layer of fixed label length}\label{part:tables}

Use a bit public-key encryption scheme $P$ with quantum IND-CPA security, and
prefix-consistent pseudorandom pads $G_t$ with a $\kappa$-bit seed and any
polynomial output length $t$. Section~\ref{part:basic} constructs them from one LWE
assumption. All uses of $P$ on strings are bitwise with independent coins. Put
$g=1+\kappa$ and $w=1+2g$.

A layer has $m$ output rows and $n$ input bits. The secret selector is an
$m\times(n+1)$ affine matrix $M$. Each entry has two public keys indexed by 0 and
1. The key holder has the entry value and only the corresponding private key. A
layer takes pairs $h_{j,0},h_{j,1}\in\{0,1\}^g$ for $j\in[m]$. Its public data and
two possible new labels $Z_{t,0},Z_{t,1}$ per input bit are generated
\emph{without} $M$ or the input $y$. Given the public data, the selector and its
private keys, and $Z_{t,y_t}$ for $t\in[n]$, evaluation returns the $m$ strings
$h_{j,h_M(y)_j}$. Real encryption uses equal alternatives in each pair. Unequal
alternatives are used only in proofs.

\subsection{Row tables}

In one row suppress $j$ and set $\Delta=h_0+h_1$. All label operations are binary
XOR. Choose independent uniform $g$-bit shares $d_t$ for $t\le n$ and choose
$d_{n+1}$ to make their total $h_0$. For each $t\in[n+1]$ sample independent
permutation bits $\alpha,\gamma$ and independent uniform $g$-bit pads
$U_{ab},V_{ab}$ for $a,b\in\{0,1\}$. Use fresh variables in every cell position
$(j,t)$. Define
\[
 \begin{aligned}
 X_{jt,u}&=(a,U_{a0},U_{a1}), &a&=u+\alpha,\\
 Y_{jt,v}&=(b,V_{0b},V_{1b}), &b&=v+\gamma,\\
 T_{jt,ab}&=d_t+(a+\alpha)(b+\gamma)\Delta+U_{ab}+V_{ab}.
 \end{aligned}
\]
Publish the four table cells, and encrypt each $Y_{jt,v}$ under the public key for
$(j,t,v)$ in the designated selector array. Publish $X_{j,n+1,1}$ for the affine
constant. The two active labels reveal their intersection by XOR. Summing the
unmasked intersections in row $j$ gives the stated output.

For fixed inputs $(y,1), M$, the joint distribution of the tables and the
\emph{active} $X,Y$ labels depends only on the row outputs. Indeed the displayed
indices and exposed pads are independent uniform, the unmasked cells are uniform
shares of their required sum, and every other cell has a fresh unused pad
independent of all exposed data. This identity holds row by row even when the same
input bit appears in many rows.

\subsection{Compressing the input labels}

For $t\le n$, let $D_{t,u}$ be the concatenation of the $m$ labels $X_{jt,u}$, of
length $mw$. Sample a uniform permutation $\pi_t$ of the two slots and independent
uniform seeds $s_{t,0},s_{t,1}$. Publish
\[
 C_{t,\pi_t(u)}=D_{t,u}+G_{mw}(s_{t,u}),\qquad
 Z_{t,u}=(\pi_t(u),s_{t,u})\quad\text{as the associated label}.
\]
Only the two $C$ strings are published at this step. The selected $Z$ goes to the
next layer or the quantum block. Opening the indicated slot recovers all the active
$X$ labels for that input bit. The new labels always have length $g$. Without
compression the replication across rows would cause growing label lengths at
successive levels.

\subsection{Changing a layer while preserving its selected outputs}\label{part:erased}

There are two kinds of claims in this step. The identity after
erasure is pointwise in the exterior inputs, including the chosen
matrix. The IND-CPA and stream comparisons are only between efficiently
sampled, unconditioned experiments. In particular we never infer
computational hiding for every fixed public key.

Suppose the surrounding experiment receives this layer's public data and its active
$Z$ array, with no other access to its fresh local coins or hidden labels. Only the
selected private keys of this layer are needed in its final test. Other layers can
have entirely different auxiliary information in that test. We can change the input
bits and output pairs of the present layer while preserving the evaluated outputs
at its selected matrix.

\begin{enumerate}
\item Replace the unselected $Y$ encryptions by encryptions of zeros. The key for
each changed branch is never released or used by this test. Its public key suffices
to generate any other encryptions at this slot. Bit IND-CPA permits the changes.
\item Replace the inactive compressed slots by independent uniform strings. The
inactive seeds occur nowhere else in the experiment, so a pad comparison permits
this.
\item With these erasures the previous exact distribution identity applies. The
active compressed label consists of a uniform slot and seed. Conditional on them,
the active ciphertext is a function of the raw active labels. The inactive
ciphertext is uniform. Thus the joint view \emph{including the active $Z$ array}
depends only on the evaluated outputs, for the fixed selector. Resampling with
different inputs and pairs having those outputs is exact. Any subsequent channel on
this view preserves equality.
\item Restore the two kinds of erased data for the new parameters by the reverse comparisons.
\end{enumerate}

The same argument holds on selected ciphertexts only, with fresh coins for each.
Before the erasures and after the restorations one may reason using the full hidden
descriptions of the layer generators. The intermediate test must be implementable
without the erased secrets. In particular, we will vary a layer's selector in a
test only \emph{after} all its branches have been restored, and will never again
make a computational change to that layer in the same descent. This order keeps
every IND-CPA comparison compatible with the release.

\subsection{A layer for a fixed Boolean circuit}\label{part:general}

The row tables above realize the affine construction with the cost
in \eqref{eq:layout}. For the simultaneous construction we need to
evaluate the nonlinear function \eqref{eq:tree} at the top. We use
the following version of Yao's garbled circuit method~\cite{yao}
for all its layers. It obeys the
same rule for changing an input while preserving selected outputs.

Fix a public acyclic topology with ordinary input bits $y$, selector
bits $r$ and gates of arity one or two. Fan-out and repeated input
ports are allowed. Internal gates produce bits and terminals produce
strings of prescribed lengths. The generator is given the truth
tables privately. A constant gate may ignore its inputs. As before
each selector position has two independently generated public keys.
Its uniform bit and only the selected private key are retained.

For each bit wire $v$, including inputs, take a uniform permutation
$\pi_v$ of two slots and two independent uniform $\kappa$-bit seeds.
The two $g$-bit labels are
$Z_{v,e}=(\pi_v(e),s_{v,e})$ for $e=0,1$. Encrypt both labels of each
selector input under their respective public keys. The ordinary
input labels will come from the next layer. Publish a cell for each
tuple of displayed slots $a=(a_1,\ldots,a_l)$ at a gate $G'$ of
arity $l$ with ports $v_1,\ldots,v_l$. For
$e_j=\pi_{v_j}^{-1}(a_j)$ the cell is
\[
    L_{G'}(e_1,\ldots,e_l)
      \ \oplus\ \bigoplus_{j=1}^l
       \operatorname{pad}(s_{v_j,e_j},G',j,a_{-j}) .
\]
Here $L_{G'}$ is the output wire label for the gate value, or the
literal terminal string. The pad is a segment of the stream of the
indicated seed of that same length. Assign disjoint segments in a
fixed public order by gate, port and the other displayed slots.
Even if a wire feeds both ports, the two pad positions differ.
The active labels identify the cell and recover its output.

\begin{proposition}[Changing a circuit layer]\label{prop:layer}
Suppose an efficient experiment uses the public data and active
ordinary input labels of a fresh layer, has no other access to its
fresh coins, and needs only selected private keys of this layer.
At fixed topology, changing the ordinary input and truth tables
while preserving all terminal outputs at the actual selector costs
at most the corresponding bit encryption and stream comparisons.
\end{proposition}
\begin{proof}
First replace the unselected selector encryptions by encryptions of
zeros. Next traverse the wires in topological order, replacing the
stream from each inactive label by fresh independent pads. On an
ordinary input the inactive seed was never supplied. At a selector
input its encryption has already been removed. At an internal wire
the producing gate's active cell contains only the active output
label. Every other cell of that gate has an unused uniform pad from
an earlier inactive wire and can already be sampled uniformly.
Thus the seed at the current replacement is unnecessary elsewhere.
This samples the view after averaging unused pads and needs no
conditioning on distinct seeds.

After these replacements every inactive cell is independent uniform.
The active slots and seeds can be sampled independently and uniformly.
The active cells are then determined by those labels and the terminal
outputs. This specifies the joint law including the active ordinary
input labels, the selected encryptions and all public cells. It gives
an exact identity for the new input and tables. Restore streams and
encryptions in reverse order. Only the identity after erasure is
pointwise. The computational comparisons are averaged as in
Section~\ref{part:erased}.
\end{proof}

\section{One public key for all tag prefixes}\label{part:scheme}

\subsection{Simultaneous recovery and chosen pairs}\label{part:bothscheme}

Use the gate implementation of Section~\ref{part:general}. The tag
alphabet has size $B=2^{\ceil{\log_2\lambda}}$. Set
\[
 d_{\max}=\ceil{\log_2(\lambda+1)},\qquad
 n_0=\kappa+\lambda,\qquad n_d=n_0+d\lambda,\qquad
 g=1+\kappa .
\]
The block of Section~\ref{part:block} has input length $L=n_{d_{\max}}g$,
$n=L+\lambda$ qubits and $K=L+3n-2$ key bits. These parameters depend
only on $\lambda$. We specify two topologies.
\begin{itemize}
\item The top takes $n_0$ ordinary bits $x=(u,z)$ and $f_0=\lambda$
selector bits $r$. Compute $h_x(r)$ of \eqref{eq:tree} by a uniform
polynomial-size Boolean circuit. Its $t_0=\lambda+g$ one-bit
terminals each have two ports. Terminal $j$ takes bit 1 of $h_x(r)$
and bit $j$ if $j\le\lambda$, or bit 1 twice otherwise. Its truth
table is constant in real encryption.
\item At depth $d\ge1$ take $n_d$ ordinary inputs $y$ and
$f_d=n_{d-1}(n_d+1)$ selector bits $M$. Compute the affine map
$h_M(y)$ with AND and XOR gates. Each of its $n_{d-1}$ output bits
feeds a unary terminal returning a $g$-bit string from a prescribed
pair. The two strings agree in real encryption.
\end{itemize}

\paragraph{Key generation.}
Generate one selector array for the top and one for each $(d,j)$
with $1\le d\le d_{\max}$ and $j\in[B]$. For each header position
$l\in[K]$ generate two independent bit encryption key pairs and an
independent fair selector $e_l$. All arrays are independent. Publish
the public keys and retain the selectors and just their selected
private keys. No tag prefix is part of a key index.

\paragraph{Encryption.}
Write the plaintext as $b=b^{\rm pre}\Vert b^{\rm tail}$ with
$\ell=\min(m,\lambda)$ prefix bits. Choose a uniform slot $j_*$ and
an independent uniform seed $s_*\in\bits^\kappa$. Form the payloads
and token
\begin{equation}\label{eq:payloads}
 \begin{aligned}
 C_{j_*}&=b^{\rm tail}\oplus G_{m-\ell}(s_*),&
 C_{1-j_*}&\leftarrow U_{m-\ell},\\
 U&=b^{\rm pre}\Vert 0^{\lambda-\ell}\Vert j_*\Vert s_* .
 \end{aligned}
\end{equation}
Send $\ell$ in a $d_{\max}$-bit field, the two payloads and a fresh
uniform public tag of $d_{\max}$ digits in $[B]$. Generate the top
layer with constant terminals $U$. Include its public data and take
the list of ordinary input labels for $0^{n_0}$. At each successive
depth use the array at the current digit, setting the terminal pairs
to two copies of the respective preceding labels. Include its public
data and take the new list for $0^{n_d}$. For a fresh uniform
$K$-bit block key $k$, include encryptions of $k_l$ under both public
keys at each header position and a block encrypting the last
concatenated list under $k$. Every invocation uses new coins, including
the tag, gate labels, encryption tapes and private block suffix.

\paragraph{Decryption.}
Decrypt the selected header entries, invert the block, and open the
layers in reverse tag order with the selected label decryptions.
Each active terminal returns the preceding label independently of
the selector. The top returns $U$, which gives the prefix and opens
the designated tail. The fixed field and the two equal payload lengths
specify the parsing, including empty tails. Correctness is exact for
all sufficiently large $\lambda$ without any rank requirement.

\paragraph{Cost.}
Let $\mathcal C_d$ be the sum over gates at depth $d$ of $2^{\rm arity}$ times
the cell length, $g$ for internal gates and the literal length at
terminals. Write $J=K+\lambda+B\sum_{d=1}^{d_{\max}} f_d$. With the
bit encryption lengths of Section~\ref{part:basic}, the layout is
\begin{equation}\label{eq:jointlayout}
 \begin{aligned}
 |\pk|&=2Jp_0,\qquad |\sk|=J(1+s_0),\\
 |\ct|&=2(m-\ell)+H(\lambda),\\
 H(\lambda)&=d_{\max}(1+\log_2 B)+2Kc_0+n
       +\sum_{d=0}^{d_{\max}}(\mathcal C_d+2 f_d g c_0).
 \end{aligned}
\end{equation}
Only $n$ qubits are transmitted. In particular $\mathcal C_0$ includes the
entire tree evaluation circuit along the chosen path of bits $r$.
All costs other than the payloads are polynomial in $\lambda$ alone.
For $m\ge H(\lambda)$ the rate is at least $1/3$. No constant rate
for a one-bit message at growing $\lambda$ is asserted.

\subsection{The affine implementation for the decision game}\label{part:affscheme}

Theorem~\ref{thm:multi} uses the compressed rows of
Section~\ref{part:tables} at every layer and a single affine predicate
at the top. We now reset the layer parameters and write $H_{\rm aff}$
for this different overhead.

Let $\lambda\ge2$, $B=2^{\lceil\log_2\lambda\rceil}$, $n_{-1}=1$ and
$n_d=(d+1)\lambda$ for $0\le d\le\lambda$. Layer $d$ has $n_{d-1}$ rows and $n_d$
input bits. Its number of matrix entries is $f_d=n_{d-1}(n_d+1)$. Use the block of
Section~\ref{part:block} with $L=n_\lambda g$, $s=\lambda$, $n=L+s$, $K=L+3n-2$.

\paragraph{Key generation.} At layer 0 generate one selector array as in
Section~\ref{part:tables}. At each layer $1\le d\le\lambda$ generate $B$ such arrays
indexed by the digit $j\in[B]$. All selectors are independent uniform bits.
Independently, for each $l\in[K]$ generate two more bit-PKE key pairs and a uniform
selector $e_l$. Publish all public keys in a fixed order. Keep all selectors and
exactly the corresponding selected private keys. There is no tag prefix in the key
indices.

\paragraph{Encryption.} On input $m^*$ of length $m$, draw a public tag
$(j_1,\ldots,j_\lambda)$ of independent uniform digits in $[B]$. Draw a uniform
slot $a$ and a seed $s_*$ independently. Use two payloads
\[
           C_a=m^*+G_m(s_*),\qquad C_{1-a}\text{ uniform independent}.
\]
Start with the one-label vector $V_{-1}=((a,s_*))$. At $d=0,\ldots,\lambda$ do the following.

\begin{itemize}
\item Use the top array at 0 and the array indexed by $j_d$ at positive depth.
\item Generate the layer of Section~\ref{part:tables} with
$h_{t,0}=h_{t,1}=V_{d-1,t}$ in each output row. Include its public data. Set
$V_d=(Z_{t,0})_{t\in[n_d]}$ from this layer.
\end{itemize}

Draw a uniform $K$-bit $k$. For each $l$ encrypt $k_l$ under \emph{both} header
public keys at $l$. Include this header and one block encrypting the concatenation
of $V_\lambda$ under $k$. Send the tag, payloads, layer data, header, and block.
All randomness for every invocation is fresh. There is no challenge counter.

\paragraph{Decryption.} Decrypt the selected header entries, invert the block, and
evaluate the layers in reverse order using the tag digits and the selected $Y$
decryptions. Equal output alternatives give the previous label vector exactly at
every step. Finally use the slot and seed to unmask the message. The construction
uses no rank assumption for correctness. Rank conditions appear only in the proof.

\paragraph{Lengths.} With the public, private and ciphertext bit lengths
$p_0,s_0,c_0$ of Section~\ref{part:basic}, set $J=K+f_0+B\sum_{d=1}^\lambda f_d$. The fixed
layout gives
\begin{equation}\label{eq:layout}
 \begin{aligned}
 |\pk|&=2Jp_0,\qquad |\sk|=J(1+s_0),\\
 H_{\rm aff}(\lambda)&=\lambda\log_2B+2Kc_0+n\\
 &\quad+\sum_{d=0}^\lambda
      \left[f_d(4g+2wc_0)+n_{d-1} w+2n_d n_{d-1} w\right],\\
 |\ct|&=2m+H_{\rm aff}(\lambda).
 \end{aligned}
\end{equation}
The summands count the four table entries and two $Y$ encryptions per position, the
public constant-column labels and the two compressed slots per input bit. Only $n$
qubits are sent. The payload boundary follows from the length. For $m\ge H_{\rm aff}$ the
rate is at least $1/3$. The algorithms run in polynomial time in their input
lengths. A union bound suffices for correctness with a negligible-error bit PKE,
and Section~\ref{part:basic} gives a bounded-error sampler with deterministic
decryption correctness at sufficiently large parameters.

To see how these lengths grow, write $F_+=\sum_{d=1}^\lambda f_d$.
Direct summation yields
\[
 F_+=\lambda^3(\lambda+1)(\lambda+2)/3+\lambda^2(\lambda+1)/2.
\]
With the seed length of Section~\ref{part:basic},
$g=\Theta(\lambda^2\log^2\lambda)$. Consequently $J=\Theta(\lambda^6)$,
$n=\Theta(\lambda^4\log^2\lambda)$ and
$H_{\rm aff}(\lambda)=\Theta(\lambda^8\log^3\lambda)$. The term
$2wc_0F_+$ already has this last order. In particular the exact overhead is polynomially bounded.

\section{The reduction with a single released key}\label{part:paths}

All cryptographic comparisons below are comparisons of acceptance probabilities. A
reduction can prepare the instance, run the message chooser and splitter once, and
evaluate local circuits and the indicated classical event. It knows the symbol or test
label in the comparison. The tests may be different from the players' real
measurements. They are used by a distinguisher bounding a probability, and are
never issued to the adversary as additional keys. An operator bound in an ideal
ensemble may condition on secret data that an efficient comparison did not have. We
specify separately which data each efficient comparison needs.

\subsection{The common symbol in the two games}\label{part:bothroot}

Consider first the scheme of Section~\ref{part:bothscheme}. In either
experiment we will choose a prediction length $\ell$ and a uniform
symbol $b'\in\bits^\ell$. In the decision game this length is always
one, even if the rows have very different plaintext lengths.

\paragraph{Common recovery.}
For an upper bound require only correct prefix answers. Here
$\ell=\min(m,\lambda)$ and $b'=b^{\rm pre}$. Sample the common
uniform tail and all payloads, slots and seeds first. Conditional on
these choices $b'$ is uniform and independent of the rest. This
independence is the reason for placing the prefix inside the token.

\paragraph{Chosen pairs.}
In each row replace the filler by the other candidate tail masked
under an independent seed. The comparison uses that seed only for
the filler. It generates the true token, knows the decision bit and
can include the release in the win test. As in
Proposition~\ref{lem:slots}, one can now draw an independent
permutation of the two slots in each row and independent seeds for
the two candidates. Construct both payloads and both candidate tokens
$U_{i,0},U_{i,1}$ according to \eqref{eq:payloads} before drawing the
column bit $b'$. Each token contains its own padded prefix, slot and
seed. This gives exactly the changed law even when seeds coincide.
Set $\ell=1$ for prediction.

\paragraph{Program the terminals.}
Let $r$ be the original top selector. Draw $u$ uniformly. Choose the
first $\ell$ bits of $z$ as $b'\oplus f_u(r)_{[\ell]}$ and the
remaining bits independently uniformly. Change the active ordinary
inputs of every top layer from zero to the common $x=(u,z)$.
In recovery let terminals $1$ through $\ell$ return their second port,
leaving all other terminals constant. For chosen pairs let each
terminal in row $i$ return the corresponding bit of $U_{i,v}$ on
first port $v$. The selected outputs remain identical at $r$.
Proposition~\ref{prop:layer} applies because only selected private
keys are needed and the suffix uses only the active list.

The new law can equivalently be generated with independent uniform
$x,r$ and $b'=h_x(r)_{[\ell]}$. Indeed for fixed $u,r$ the assignment
of the first $\ell$ bits of $z$ is a permutation of the uniform
symbol. All top tables, encrypted selector labels and both alternatives
for each ordinary wire can now be generated independently of $x,r$.
Only selection of the list passed to the suffix uses $x$. Given $x$
and the other fixed preparations, the split state is independent of
$r$.

\paragraph{From unanimous prediction to a root event.}
Sample the panel of Section~\ref{part:tree}. On $r_t$ all receivers
assemble the same release by taking the top private keys selected
by $r_t$ and the actual selected keys at later layers and the header.
Test the correct symbol $h_x(r_t)_{[\ell]}$. The ordinary joint
win event, or the prefix event in recovery, sufficed through the
last top change. Both top branches are available to the reduction
from here on.

For fixed $\tau=B^{-b_1}$ with integer $b_1>0$, let $P_*$ now denote
the averaged probability that all exact tests of
Lemma~\ref{lem:walk} pass. Conditional on the initial data we have
$c'-2^{-\ell}\le5\tau$. Averaging \eqref{eq:panelwalk} and applying
Cauchy--Schwarz, for $p\le p_{\max}$ we obtain
\begin{equation}\label{eq:fromroot}
 \Pr[\text{win}]\le\E[2^{-\ell}]+5\tau+
       6p_{\max}^2\sqrt{3\tau^2+3P_*}+\negl(\lambda).
\end{equation}
For the recursion use the circuits of Section~\ref{part:normalization}
to accuracy $\lambda^{-e}$. The pivotal-effect identity changes the
all-pass probability by at most $p_{\max}\lambda^{-e}$. We vary $e$
in the proof while keeping the exact $P_*$ fixed.

\subsection{The affine decision root}\label{part:root}

The token scheme takes $V_{-1}$ as input and omits the two payloads
in Section~\ref{part:affscheme}. Apply Proposition~\ref{lem:slots} with
no public stream matrix. We analyze the resulting token strategy.
For ciphertext $i$ in \eqref{eq:slots} abbreviate $\pi_i$ by $\pi$
and $z_{i,v}$ by $s_v$. The two possible handles are
$h_v=(\pi(v),s_v)$. Initially the top row has alternatives $h_b,h_b$.

Write $r$ for the top selector row. Except with probability $2^{-n_0}$ its linear
part is nonzero. In this case draw one common uniform $x$ subject to
$r\cdot(x,1)=b$. In each top layer change the equal alternatives $h_b,h_b$ to
$h_0,h_1$ and the active input $0^{n_0}$ to $x$. The evaluated output remains
$h_b$. This is exactly the change of Section~\ref{part:tables}. Its efficient
comparisons need only the actual selected top private keys. In particular the other
payload was made meaningful \emph{before} introducing its handle into the tables.

For nonzero linear part the resulting law of $r,x,b$ is the same as drawing an
independent uniform $x$ and setting $b=r\cdot(x,1)$. Allow all $r$ in this latter
sampling order, at total statistical cost at most $2^{1-n_0}$ including any
conditioning. Equivalently, couple the two experiments on all good rows and pay
only for the bad rows. Linear equations here and below can be solved by elimination
and sampling independent free variables.

Now the public top data and both labels for each input bit can be sampled without
$x,r$. The lower layers encrypt the selected labels for $x$. No part of the state
at the split depends on $r$ given $x$ and the fixed other data. In particular both
sets of top private keys can be generated before drawing $r$. The receivers'
circuits as functions of $r$ assemble the specified release by selecting just the
corresponding top keys and adjoining the other fixed portions of $\sk$.
Lemma~\ref{lem:mask} applies. Its tests may now use \emph{both} top private key
sets. They need only the actual selected keys at all lower levels and in the
header.

We will show that the probability $P_*$ of all $p$ root tests passing is negligible
for every fixed $k$ in $\eta=B^{-k}$. The proof works for any efficient root tests
satisfying the mean bound of Section~\ref{part:tests} with negligible $\alpha$ and
the data restrictions just stated.

\subsection{The path invariant}\label{part:invariant}

Both roots now have the same label interface. Let $d_{\max}$
denote the height, $\ceil{\log_2(\lambda+1)}$ for the simultaneous
scheme and $\lambda$ for the affine scheme. At depth $d$ after
layer $d$ has been changed, a node is a specified prefix of $d$ digits. Its active set $I$ contains the indices matching that prefix. At the root
this is the whole batch. Put $t=|I|$. The event requires at least $t+1$ passes among the
\emph{original $p$} receivers. The following describes a family of experiments, one
for each path. It is not a sequence of physical measurements on the same state.

\begin{itemize}
\item The node has a uniform $n_d$-bit string $x$. Each active ciphertext's input
to the still-real suffix is the list $(Z_{i,l,x_l})_{l\in[n_d]}$ selected
from the fixed pairs of labels of its last changed layer. Only this selection uses $x$ in preparing the
split state. All earlier tables, both label alternatives there, payloads, tag and
key-pair data, prechallenge history, and the starting auxiliary state are
independent of this new $x$. The other ciphertexts have inputs fixed independently
of $x$.
\item At depths $>d$ all layers are still real. The header is real for every
ciphertext. Public keys and encryption of \emph{both} branches are generated
independently of these remaining selectors. The split state, conditional on $x$ and
the other data, is independent of these selectors.
\item Local tests take $x$ as an input. At positive depth they obey
\eqref{eq:mean} with $\alpha=\beta$ of \eqref{eq:childmean} for every
fixed choice of other parameters. The affine root has the bound of
Lemma~\ref{lem:mask}. At the simultaneous root no pointwise mean
bound is assumed. They can use full key pairs
at already processed layers and fixed sibling strings from ancestor steps. For
deeper layers and the header they use only the actual selectors and selected
private keys. In particular they can be run on alternative supplied values of these
portions by a reduction that generated the corresponding key pairs. The circuit
family, apart from its explicit label input, does not require the node's true $x$.
\end{itemize}

The classical layer generators in a real suffix may be viewed as
functions of the selected labels and independent tapes. The quantum
block's private suffix (denoted by $t$ in Section~\ref{part:block},
separately from the node size) stays averaged in its density matrix. The tests
operate on the receivers' input spaces, which can include any transcripts passed to
them by the splitter. We never condition on a splitter output that depends on the
hidden string. The description holds at depth zero by
Sections~\ref{part:bothroot} and~\ref{part:root}.

\subsection{A branching step}\label{part:branching}

Branch when $t\ge2$ and $d<d_{\max}$. For the simultaneous
scheme also branch at the root when $t=1$. Partition $I$ into $I_j$ by digit $d+1$, writing
$q_j=|I_j|$. Let $M_j$ be the corresponding selector matrix in layer $d+1$,
$m=n_d$, $n=n_{d+1}=m+\lambda$. Each linear part fails to have full row rank with
probability at most $(2^m-1)2^{-n}<2^{-\lambda}$. This follows by testing all
nonzero linear combinations of rows. On full rank draw independent $y_j$ uniformly
in $h_{M_j}^{-1}(x)$, including for empty groups.

For each $i\in I_j$ change layer $d+1$ from equal alternatives $Z_{i,l,x_l}$ in row
$l$ to the pair $(Z_{i,l,0},Z_{i,l,1})$, and from input zero to $y_j$. The selected
outputs agree. Proposition~\ref{prop:layer} or the row change in
Section~\ref{part:erased} applies because the parent test uses only
the selected private keys of this layer. Other ciphertexts, including those outside
$I$ with the same current digit, need no change. Encryption at any unselected
public key can be carried out publicly. Bad ranks can be handled by a common abort
in the comparisons.

In the new order draw independent uniform $y_1,\ldots,y_B$, then draw $(x,M)$ by
$\mu_B$ of Section~\ref{part:count}. Indeed, for fixed full-rank $A_j$, drawing
$y_j$ uniformly and setting $c_j=x+A_jy_j$ gives a uniform offset and a uniform
preimage conditional on it. For each compatible offset and preimage the two masses
given
$A_j,x$ are both $2^{-m}2^{-(n-m)}=2^{-n}$. This establishes
equality of the whole law on good ranks. The unrestricted ideal order costs at most
$2B\,2^{-\lambda}$ including the abort. It is essential to return to the
unrestricted law before using
\eqref{eq:affine}, which uses free affine maps. The new order has two features.

\begin{enumerate}
\item The split state can now be generated given the $y_j$ \emph{without} the draw
from $\mu_B$. All alternatives and both branches of each selector encryption have been
restored, and all remaining real suffixes use only the chosen new labels. The
previous $x$ has disappeared from the state preparation. All underlying public and
private key pairs are independent of the draw.
\item With those key pairs fixed, the parent tests are $E_i(x,M)$ of
Lemma~\ref{lem:count}. They select the appropriate private keys from $M$
internally. At positive depth and at the affine root the mean bound
holds at every fixed $M$, one fixed choice of the still-real release.
At the simultaneous root we use the general initial event of
\eqref{eq:count}.
\end{enumerate}

Apply \eqref{eq:count} pointwise at fixed child strings and then average. In
summand $j$ the local test is \eqref{eq:increment}, constructed with the full key
pairs of layer $d+1$. Its inputs $y_1,\ldots,y_{j-1}$ may be fixed. All siblings'
ciphertexts now have fixed inputs independent of $y_j$. The only dependence of the
state on $y_j$ is through selecting the new labels of ciphertexts in $I_j$. The
circuit can sample the two prescribed laws $\mu_{j-1},\mu_j$ with its explicit
input $y_j$, using no actual parent string or actual matrix from the removed draw.
Equation \eqref{eq:childmean} holds for every fixed value of its other parameters.
It has only selected keys below this level. These are exactly the conditions of
Section~\ref{part:invariant} for the child.

In particular there is no simultaneous assignment of different $M$'s to separate
real receivers. The left side of \eqref{eq:count} uses \emph{one common draw}. The
right side consists of new local tests in separate probability bounds. Their use of
coherent averages is justified by the operator inequality and the availability of
all keys of the finished layer in subsequent reductions.

\paragraph{The zeroth event.}
In the affine construction the special case of Lemma~\ref{lem:count}
applies throughout for sufficiently large $\lambda$. In the
simultaneous construction use the general form at every branch.
At positive depth \eqref{eq:zero} and the pointwise child mean give
a union bound $p(\beta/a+2b_0)$ for the initial event.

At the simultaneous root first bound $\mathcal T_1(S_{\cdot0})$
by the sum of the individual $S_{i0}$ and apply \eqref{eq:zero}.
Each score of $F_{i0}$ can now be computed by generating the
post-change state from the children and drawing a fresh label $x$
and free maps by $\mu_0$ independently. The test receives this $x$
only through the panel answers. The entire state and the free maps
can be generated without the tree seed. Equation~\eqref{eq:freshlabel}
therefore applies. Including the collision estimate and padding to
$p_{\max}$ sites gives the averaged cost
\begin{equation}\label{eq:rootzero}
         p_{\max}(\lambda^{-e}/a+2b_0)+\negl(\lambda).
\end{equation}
The signed tree comparison chooses a padded site uniformly. For a
fixed $C$ the polynomial factor $1/a$ preserves negligibility.
At no point is pseudorandomness asserted relative to a state prepared
from the tested seed. With $q=1$, going directly to the singleton
would have required the missing pointwise bound.

\subsection{Empty nodes and singletons}\label{part:leaf}

Use the appropriate mean bound $\alpha$ at the node. The
simultaneous root cannot be a terminal node.
For an empty node the state is independent of the label. By \eqref{eq:mean} and the
union bound the chance of at least one hit is at most $p\alpha$.

For a singleton with label $x$, finish every remaining real layer on its one active
ciphertext by the same change as in Section~\ref{part:branching}, with \emph{no more
test transformations}. For clarity, keep the original node test and its input $x$.
At each deeper level take just the matrix indicated by the active tag and choose a
uniform preimage of the previous string. The lookup pairs are those of the
preceding changed layer. Treat the actual matrices as fixed on the good-rank event,
and choose the coins specifying the free coordinates of each preimage
independently. The next string is then a function of the preceding one and these
fixed data. After the changes all tables, pairs of alternative labels and classical
encryptions can be generated independently of $x$. The sole $x$-dependent block
input is a fixed map $z(x)$ obtained by following the preimages and selecting the
last labels. All other ciphertexts are auxiliary data independent of $x$. The local
quantum tests have not acquired any new dependency on $x$ apart from their label
parameter. There are at most $d_{\max}$ matrices, for rank error at most
$2d_{\max}2^{-\lambda}$. These
steps use polynomially many ordinary comparisons at unchanged test cost.

Finally, for that ciphertext alone change the unselected plaintext at each header
position $l$ from $k_l$ to $1+k_l$. At this point the test still has just the
selected header keys. IND-CPA therefore permits the changes, even with the other
real headers present. The joint law can now be sampled as follows. Choose uniform
$a,k\in\{0,1\}^K$ independently. At position $l$ in branch $v$ encrypt $a_l+v$ and
set
\begin{equation}\label{eq:selector}
                              e=a+k .
\end{equation}
Indeed, starting with independent $e,k$ and putting $a=k+e$ gives exactly the
changed plaintexts. The other headers use equal plaintexts in the two branches and
are independent of $e$. All one needs to disclose for each $k$ is the \emph{same}
string of selectors $e$ and the private keys at those selectors, along with the
other portions of the release.

Fix $a$, the header encryption tapes and underlying key pairs,
the good-rank suffix matrices and free-coordinate tapes, and the
other preparations independent of $x,k$. Exclude the active block's
private coins $t$ from this conditioning. They are sampled independently
of every other register and remain averaged. Thus the input to the
splitter is exactly $\rho_{k,z(x)}\otimes\sigma$ with $\sigma$ fixed,
including the conditional prechallenge state and all other ciphertexts. For each
fixed $k$ the test using \eqref{eq:selector} obeys \eqref{eq:mean} in $x$. Apply
Lemma~\ref{lem:active} to each pair of receivers and use the union bound.
For a potential prefix $v$, let $I_v$ indicate that the path reaches
$v$ as a singleton, including any common tag restriction, and let
$A_v$ be the event of at least two passes. Averaging the pointwise
bound and restoring the original node experiment gives
\begin{equation}\label{eq:leaf}
 \Pr[I_v=1, A_v]\le
 \E\!\left[I_v\binom{p}{2}\right]\sqrt{2^{-\lambda}+2\alpha+\alpha^2}
 +2d_{\max} 2^{-\lambda}+d_v .
\end{equation}
Here $d_v$ sums the signed changes (before minus after) for the
computational steps with $I_v$ inside each acceptance test. We sum
these terms by type in Section~\ref{part:quantifiers} before taking
absolute values. No computational loss is divided by the probability
of reaching $v$. Only one header opens to a newly specified block key.

\subsection{Direct sampler for a path}\label{part:direct}

One can generate the experiment at a specified prefix $v=(v_1,\ldots,v_d)$
directly. This makes explicit which data survive the successive changes of sampling
order.

\begin{enumerate}
\item Generate the keys and prechallenge history, tags and the payloads as in
Section~\ref{part:bothroot} or~\ref{part:root}. In recovery draw the
common tail and the independent fillers. Generate every programmed
top table, including the token alternatives in the decision game. At each depth
$r=1,\ldots,d$ independently sample a uniform $n_r$-bit string $y^r_j$ for each
off-path digit $j\ne v_r$. Sample the one current uniform $n_d$-bit label $x$.
\item A ciphertext first differing from $v$ at depth $r\le d$ uses the changed
layers through \emph{and including} $r$. Each such positive-depth layer takes both
alternatives of its predecessor as its lookup pairs. At $r$ select the labels
indexed by $y^r_{j_r}$, where $j_r$ is that ciphertext's digit, and run the
remaining suffix honestly. A ciphertext matching all of $v$ uses changed layers
through $d$ and selects the labels for $x$ there. At $d=0$ all ciphertexts take
this latter case. Make all headers and blocks honestly.
\item Use an independent panel for the simultaneous root. On the split
state, take the corresponding root test and apply
transformation \eqref{eq:increment} successively for digits $v_1,\ldots,v_d$. At
step $r$ the lower-index sibling strings $y^r_j$ for $j<v_r$ are fixed parameters.
The on-path label is the input of this step. The parent label and the needed maps
are generated inside the two averages. At the last step use $x$. Accept when the
count reaches $1+|I|$.
\end{enumerate}

At depth zero this gives the chosen root experiment. Extending a
prefix by one digit replaces only the still-active selections in step 2 by one more
changed layer. The newly sampled sibling strings and the new outside label are
exactly the independent $y_1,\ldots,y_B$ on the right of \eqref{eq:count}. Step 3
is the corresponding summand there. This proves the direct description by
induction. In particular, an on-path ancestor string is \emph{never} needed as
fixed advice to its descendants. Storing one could invalidate the mean bound. No
key for the opposite branch of an unprocessed layer or of the header enters this
sampler's test.

For example, consider tag prefixes $(1,1),(1,2),(2,1)$ and the path
$(1,1)$. The third ciphertext leaves at level one. Its second layer
is honest, although it uses the same digit as the first ciphertext.
The second ciphertext changes through level two and takes that level's
sibling label. Only the first uses the current string. Thus the shared
array at digit 1 of level two is never asked to realize conflicting
choices.

\begin{center}
\small
\begin{tabular}{@{}p{.32\linewidth}p{.62\linewidth}@{}}
\toprule
Probability comparison & Private keys needed by its test\\
\midrule
Top table changes & Actual selected keys at every level.\\
Root test & Both top branches, selected deeper and header keys.\\
Change at depth $d+1$ & Both branches through $d$, selected keys below $d$.\\
Child test & Both branches through $d+1$, selected keys farther down.\\
Singleton suffix and header & Unchanged node test with selected suffix and header keys.\\
\bottomrule
\end{tabular}
\end{center}
The extra keys in this table belong to the reduction. Every receiver
in the real experiment receives only the same original $\sk$.

\section{Negligibility and uniform running time}\label{part:quantifiers}

\begin{proof}[Conclusion of the proofs of Theorems~\ref{thm:joint} and~\ref{thm:multi}]
Fix the strategy. Fix the exponent in $\tau=B^{-b_1}$ for the
simultaneous root, or that in $\eta=B^{-k}$ for the affine root.
Keep the corresponding exact root probability $P_*$ fixed.
Choose an integer $c>0$ with $p\le p_{\max}=\lambda^c$ on every
transcript eventually. Here $c$ is an exponent, independent of the
normalization in \eqref{eq:continuation}. For any positive integer $h$
choose the proof parameters
\[
 D=2c+h+4,\qquad C=4(D+c+h+5),\qquad e=2C+2c+2h+10 .
\]
Eventually $D\le d_{\max}$ in either construction. The
probability of any collision among tag prefixes of length $D$ is at most
$\lambda^{2c}/(2B^D)$, even conditional on the message choices, by fresh
independent tags. We may multiply all root and descendant events by the indicator
of no such collision, charging the complementary probability \emph{once}. The
indicator depends only on tags and the batch size. Stop at empty
nodes and singletons, except for the mandatory first branch of the
simultaneous scheme. Every reached path then stops by depth $D$.

Let $U_D=\sum_{d=0}^D B^d$. In the simultaneous scheme put
$\alpha_\star=\beta$ and
\[
  R_* = p_{\max}\lambda^{-e}(1+1/a),\qquad
  Z_* = \beta/a+2b_0 .
\]
Here $R_*$ covers both approximations at the root and $Z_*$ bounds
the other initial-event terms per site, including the $2b_0$ in
\eqref{eq:rootzero}. For the affine scheme put $R_*=Z_*=0$ and
$\alpha_\star=\max\{2\ceil{\lambda/\eta^2}2^{-n_0},\beta\}$.
Use $u$ from the corresponding case of Lemma~\ref{lem:count}.
For fixed exponents $\alpha_\star$ is negligible and eventually
at most $a$. Denote by $\Gamma_P,\Gamma_G$ the sums of signed
bit encryption and stream gaps below the root test. The independent
panel comparison of \eqref{eq:rootzero} is included separately in
the negligible term. The recursion gives
\begin{equation}\label{eq:sum}
\begin{aligned}
 P_* \le {}&R_*+\frac{p_{\max}^2}{2B^D}
              +|\Gamma_P|+|\Gamma_G|+\negl(\lambda)\\
 &+U_D p_{\max}(Ba+u+2\sqrt{u}+\alpha_\star+Z_*)\\
 &+U_D\left[\binom{p_{\max}}{2}\sqrt{2^{-\lambda}+2\alpha_\star+\alpha_\star^2}
 +(2B+2d_{\max})2^{-\lambda}\right].
\end{aligned}
\end{equation}
At each reachable prefix use the appropriate terminal or branching
bound with its reach indicator. The sum of child terms is exactly
the sum of next-depth events with their indicators by
Section~\ref{part:direct}. This proves \eqref{eq:sum} by summing over
depths, bounding statistical errors by their suprema times the
number of potential nodes. No path selection depends on a measurement
outcome.

There are $U_D=O(B^D)$ potential nodes. The branching errors of \eqref{eq:count}
cost in total at most
\[
 O\left(B^D\lambda^c
    \big(B^{1-C}+\sqrt{B^{1-C}+e^{-4\lambda}}\big)\right)
       =o(\lambda^{-h}).
\]
Indeed the largest power exponent from the square root is
$D+c+(1-C)/2=-D-c-2h-19/2<-h$. Also $R_*=O(\lambda^{c+C-e})=o(\lambda^{-h})$ and
$2c-D<-h$. The statistical leaf contributions
and rank errors remain negligible after summation.
Inequality \eqref{eq:telescope} has coefficient one on the preceding threshold
probability. The proof does not incur a product of amplifications in the
probability bound. All these parameter estimates are asymptotic. Large proof
exponents can require very large $\lambda$ even for $\alpha_\star\le a$.

For clarity, there are two separate efficiency issues.

\begin{itemize}
\item \emph{Circuit size.} With the exponents fixed, the root circuit has polynomial
size by Section~\ref{part:normalization} or Lemma~\ref{lem:mask}.
A symbol is tested by string equality using its $\ell$ bits.
There is no table of $2^\ell$ possibilities. Each \emph{branching} level composes a
polynomial-size sampler and a polynomial number of invocations of the preceding
circuit with clean scratch. This multiplies circuit size by at most a fixed
polynomial, at most $D$ times. At a singleton the remaining up to $\lambda$ layer
changes only generate classical data and run a single unchanged test family. The
computation remains QPT. It does not compute an exact spectral projection,
an operator inverse or an infinite series.
\item \emph{Uniform reductions and adaptive counts.} All computational errors refer
to unconditioned event probabilities, with indicators for reaching a node, rank
checks as needed, and zero for nonexistent positions. A node's reachability is
determined by the tag partition and the batch size. No computational claim is made
after conditioning on a favorable public key, outcome of a hidden test or rare
prefix. To sum the signed adjacent gaps, pad the path, ciphertext and slot indices
to polynomial upper bounds for this adversary and choose one uniformly, using dummy
zero gaps. For an unselected bit-PKE comparison the path, layer, digit, entry and
ciphertext position can all be designated before generating $\pk$. Sample the
selector first and embed the supplied public key at its opposite branch. The
selector of a still-real layer is independent of the public keys, including at a
node reached by earlier changes. If the designated position is absent or inactive,
output a fixed bit. Otherwise generate all other encryptions publicly and run the
event test using the selected private keys and available completed-layer keys. The
two challenge plaintexts are known to the reduction. This also works for the last
header. For pad comparisons the designated stream is the only remaining
use of its seed by Section~\ref{part:erased} or
Proposition~\ref{prop:layer}. Supply all required segments from one
stream of the maximum polynomial length. The separate tree transition
is used only with the independent input of \eqref{eq:rootzero}. The two
orientations of an adjacent comparison can be handled by complementing the output.
\end{itemize}

For each comparison type orient the differences $d_s$ as before
minus after, including the terms in $d_v$. With $T$ padded indices
the resulting signed gap is $T^{-1}\sum_s d_s$. This controls $|\sum_s d_s|$ with no index
advice. No bound on $\sum_s|d_s|$ is inferred or needed. One may pad to powers of
two. For a fixed path, its ancestor samplers and test descriptions can be
constructed from scratch in order, drawing sibling strings and key pairs as in
Section~\ref{part:paths}. There is no need to run, or condition on, tests at
ancestors. These observations apply equally when the initial strategy retains a
quantum state.

Thus $P_*$ is negligible, since $h$ was arbitrary and $P_*$
was fixed. For Theorem~\ref{thm:joint}, given any desired final
exponent $r>0$, take $b_1>2c+r+2$ in \eqref{eq:fromroot}. For
recovery the substitution of the full-message benchmark costs at most
\[
           0\le 2^{-\min(m,\lambda)}-2^{-m}\le2^{-\lambda}.
\]
For chosen pairs $\ell=1$. This proves \eqref{eq:games} for the
same scheme in both experiments.

For Theorem~\ref{thm:multi}, \eqref{eq:GL} is valid with $p$ replaced
on its right by the deterministic
upper bound $\lambda^c$, also when the instance size is random, by averaging
\eqref{eq:harmonic} and Cauchy--Schwarz. For a desired final exponent $r>0$ take
the fixed integer
$k=4c+2\lceil r\rceil+2$ and use $\eta=B^{-k}$. The excess in
\eqref{eq:GL} is at most
\[
 \eta+\lambda^{2c}\sqrt{\eta/2}
       +\lambda^{2c}\sqrt{P_*/(2\eta)}=o(\lambda^{-r}).
\]
For each fixed $k$, the preceding proof varies $h,D,C$ while
keeping $P_*$ fixed. Varying $k$ in this last step leaves the real
advantage unchanged. Undoing the root comparisons of Section~\ref{part:root} therefore
proves the theorem.
\end{proof}

\section{Commuting-operator interfaces without Connes embedding}\label{part:interfaces}

Theorem~\ref{thm:boundary} makes the location of a computational
restriction essential. We keep the chooser and splitter efficient.
After release, the receivers have local QPT circuits and one use of
an additional resource. Its algebras can be arbitrary commuting von
Neumann algebras. We make no assumption of Connes embedding or
approximation of their correlations by finite-dimensional spatial
ones. A resource may be specified separately for each parameter and
receiver count. Its initial state is independent of the QPT experiment.
Section~\ref{part:release} will allow dependence on the common secret
release as well.

Throughout this section the assumption is \eqref{eq:matrix} against
\emph{nonuniform QPT with polynomial classical advice}, except where
uniform sampling is specified. The advice is a string fixed before
key generation. It supplies short descriptions for individual
comparisons. It gives no oracle access to an infinite-dimensional
system. The scheme, its parameters and the benchmarks of
\eqref{eq:games} are unchanged.

\subsection{Polynomial local question sets}\label{part:questions}

After release, let local circuits produce correlated classical records
$u_i$ of polynomial bit length, containing questions $z_i$ from sets
of polynomial cardinality at each site. On those questions the
resource returns polynomial-bit answers with law
$P(\mathbf y\mid\mathbf z)$. Its marginal at site $i$ depends only
on $z_i$. The final local answer is an efficient classical function
$g_i(u_i,y_i)$, with any local coins included in $u_i$. The resource
receives no quantum system. A list of legal questions can be part
of the advice. The number of joint question tuples can be exponential.

\begin{theorem}[Classical interface]\label{thm:questions}
Both bounds in \eqref{eq:games} hold in this model for arbitrary
no-signalling correlations, including $C_{qc}$. With efficient marginal
samplers the local question sets can also have exponential cardinality.
Uniform samplers and uniform machines in the latter statement require
only uniform QPT hardness.
\end{theorem}
\begin{proof}
In recovery keep just the prefix of the answer. Given the records,
write $q_i(a\mid u_i)$ for the marginal probability of the tested
symbol $a$. The conditional probability that everyone is correct is
at most $\min_i q_i(a\mid u_i)$, by independence of the resource
from the prior workspace and the marginal condition.

Fix an inverse polynomial $\epsilon>0$. At each site, count and
question, take $J_c$ independent samples of its answer marginal,
where $J_c$ is a polynomially bounded power of two. Store these samples
in a classical table. For each fixed record and symbol the empirical
probability $\widehat q_i(a\mid u_i)$ differs from the true marginal
by more than $\epsilon$ with probability at most
$2\exp(-2J_c\epsilon^2)$. The logarithm of the number of records,
symbols and sites is polynomial. A union bound permits fixing a table
accurate simultaneously for all of them before key generation.
For each record the table gives an actual distribution.

Alternatively, with marginal samplers generate the lists locally
for the records actually drawn, retaining the lists as further
records. For a fixed tested symbol the conditional expected absolute
error is at most $1/\sqrt{J_c}$. The expected minimum changes by at
most $p_{\max}/\sqrt{J_c}$, which we take at most $\epsilon$.
Neither construction uses the correct symbol to generate the lists.

Draw one common uniform threshold $j\in[J_c]$. At additive cost at
most $\epsilon$ we can upper bound the joint win by requiring at
every site
\begin{equation}\label{eq:threshold}
                 J_c\widehat q_i(a\mid u_i)\ge j .
\end{equation}
Indeed the fraction of thresholds accepted by all sites is the
minimum empirical probability. This is a verifier's score for a
specified $a$. It requires no joint simulation of answers for all
symbols. The score can be evaluated through the top changes by an
efficient verifier knowing the target.

After those changes append a fresh independent threshold $j_t$ to
each panel point, shared across sites. Use the projections accepting
\eqref{eq:threshold} on purified record circuits. For a fixed record,
summing the counts of accepted thresholds over all symbols gives
$J_c$. Hence the mean projection for a uniform symbol and independent
threshold is $I/d$ on the whole record space. Use total parsing on
malformed records and conjugate by the purified unitary to preserve
this identity. In the independent-symbol comparison condition on
the distinct mask points and average the independent pairs
$(a_t,j_t)$. Lemma~\ref{lem:moment} applies even though different
symbols at a fixed threshold need not have orthogonal acceptance
projections. Lemma~\ref{lem:walk} uses only the tested projection.
All subsequent tests are efficient with the specified table or
sampler. Sections~\ref{part:paths}--\ref{part:quantifiers} apply.
For each desired final exponent choose $\epsilon$ smaller than the
target error by a further inverse-polynomial factor and keep that
advice family fixed for the proof.
\end{proof}

\subsection{Quantum ports and a two-step Krylov dilation}\label{part:ports}

Allow local QPT preprocessing after the split and release,
simultaneous interaction with a device through one quantum port per
receiver, then local QPT postprocessing with retained quantum memory.
Pad input and output to the same port dimensions $d_i$. The product
$\prod_i d_i$ is polynomial. The device has an arbitrary Hilbert
space $\mathcal K$ with unit vector $\Omega$. The port interaction
$U_i$ is a unitary matrix whose entries belong to the algebra of site
$i$ on $\mathcal K$. The algebras commute across sites. Settings
may be part of the port. The device vector and unitaries need not
be computable. This includes finite-input, finite-output measurements
by unitary dilation, for example any fixed finite nonlocal game on
a fixed set of parties.

\begin{theorem}[Quantum interface]\label{thm:ports}
The simultaneous scheme satisfies \eqref{eq:games} with the quantum
interface above under the classical-advice assumption.
\end{theorem}
\begin{proof}
Two different finite descriptions are needed. A central channel is
enough to evaluate a single joint score. The walk also needs repeated
coherent local calls, which require a separate argument.

\paragraph{Through the top changes.}
Trace out $\mathcal K$ to obtain the one-use channel on all ports.
For input and output dimensions $d_{\rm in},d_{\rm out}$ the Choi
matrix supplies at most $d_{\rm in}d_{\rm out}$ Kraus operators by
positive factorization. Stacking these gives an isometry, which
extends to a polynomial-dimensional unitary after padding. Successive
elimination down the columns decomposes it into polynomially many
two-level rotations and phases. Rounding and gate synthesis yield a
central circuit to any inverse-polynomial accuracy as classical
advice. Isometries within norm $\xi$ give output trace-norm error
at most $2\xi$ even on a reference, by subtracting the two factors
and tracing the environment. Use the same approximation at both
endpoints of the top comparisons. Its two errors can be charged
outside the telescoping sum. The existence of this central circuit
does not imply separated implementation.

\paragraph{The actual joint score.}
For the post-change panel use the true commuting realization. Let
$P_{it}$ be the purified local correct projections on finite workspace
and $\mathcal K$. Each uses $U_i$ once forward and once adjoint.
Writing $J_\Omega\xi=\xi\otimes\Omega$, define maps on finite local
spaces by
\[
  T_{it}(Y)=J_\Omega^*P_{it}(Y\otimes I)P_{it}J_\Omega,
          \qquad F_i=\E_t T_{it}(I).
\]
On the finite space dilate $r(F_i)$ as before, and extend the clean
inclusion by the device identity when forming $P'_{it}$. In
\eqref{eq:continuation} use the compression
$J_\Omega^*P'_{it}(Y\otimes I)P'_{it}J_\Omega$ in place of
$P'_{it}YP'_{it}$. The same estimate for $RF'R$ gives
$\Phi(I)\preceq R$. Thus $D,A,N,w_i$ live on finite spaces.

In the true cross term use $w_i\otimes\Omega$. The weight $Z$
acts only on finite spaces and commutes with every other site's
projection. After dropping $U_t$ each squared norm involves just
one site's projection and the finite weights. These are precisely
the compressed norms, so \eqref{eq:walkbound} and
\eqref{eq:stoppart} apply. The diagonal term uses the compressed
$F_i$. This proves \eqref{eq:panelwalk} with finite local tests,
retaining the common device state in the joint score.

\paragraph{Two-step local dilation.}
For a port of dimension $d_i$ write $U=(U_{ab})$ and form the
Krylov space
\begin{equation}\label{eq:krylov}
 K_0=\operatorname{span}\{\Omega,\ U_{ab}\Omega,\
                     U_{cd}^*U_{ab}\Omega : a,b,c,d\in[d_i]\}.
\end{equation}
Its dimension is at most $1+d_i^2+d_i^4$. In the port tensored with
$K_0$ restrict $U$ to the span of all $\ket j\Omega$ and
$U^*(\ket j U_{ab}\Omega)$. The images are respectively
$\sum_l\ket l U_{lj}\Omega$ and $\ket j U_{ab}\Omega$, in the
same finite ambient space. Complete this isometry to a unitary there.
Its adjoint on every $\ket j U_{ab}\Omega$ agrees with the original.
Consequently it reproduces the full column $P_{it}J_\Omega$ even
with arbitrary intervening finite circuits on the port and memory.
This holds simultaneously for all such settings. Take coordinates
with $\Omega$ the first basis vector.

Each continuation uses a new copy of this local environment. Append
it to $V$ in Section~\ref{part:normalization}, and retain its output
along with the index. The Gram operator is $RF'R$ and normalization
implements the compressed $\Phi$. In Lemma~\ref{lem:moment} the
centered variables now come from $T_{it}(I)$, effects of mean
$I/d$ under uniform symbols. Each factor in a word is a contractive
column $P_{it}J_\Omega$ with a fresh retained environment. Unfiltered
prefixes are still contractions conditional on the indices in the
word, and $I-r(F)$ acts as the identity on the retained factors
apart from its action on the finite workspace. Thus the word estimate
holds also on entangled inputs.

Round the finite local extensions as for the central channel, to
accuracy smaller than $\lambda^{-e}$ divided by a polynomial bound
on uses and a constant safety factor. Telescoping circuit norms and
splitting the precision budget with Section~\ref{part:normalization}
gives the required effect accuracy. These descriptions are fixed
before key generation and support all subsequent comparisons. For
each target exponent use correspondingly small endpoint error in the
central simulation. Equation~\eqref{eq:sum} then gives the claimed
bounds. The local extensions need not realize the device jointly.
\end{proof}

\subsection{Dependence on the full secret release}\label{part:release}

The secret key contains many more bits than can be supplied through
the preceding interfaces. Including it as an ordinary question could
require exponentially many settings. Nevertheless the reduction
can accommodate arbitrary dependence on this particular string.

\begin{theorem}[Release-dependent interface]\label{thm:release}
Under nonuniform QPT LWE with polynomial classical advice,
\eqref{eq:games} continues to hold in Theorems~\ref{thm:questions}
and~\ref{thm:ports} if the entire common $\sk$ may also index the
resource, without charge to the question or port budget. For each
fixed release the resource is independent of the other registers.
The dependence on $\sk$ need not be computable. Other data, including
the public key, ciphertexts, local transcripts and private memory,
are available to the local circuits and reach the resource only
through the specified interface.
\end{theorem}

\begin{proof}
Start with mathematical descriptions for every release. Use the
marginal tables of Section~\ref{part:questions}, or the actual channel
and local moment realizations of Section~\ref{part:ports}, separately
for each release. For marginal samplers the same argument can retain
the sampled lists in the records. In the quantum case use the
actual realization for the common release at each panel index in
the cross term and the one-site compressions for the walk. Only
one true joint interaction occurs at any given index. In the
independent-symbol calculation the settings are fixed before
averaging the symbols. The statistical inequalities therefore hold
for these families even though their combined description could
be exponential. Place any varying public data and local programs
on the input of a padded universal circuit. The operator estimates
on that space are then uniform over these inputs.

\paragraph{Where the release enters.}
A top comparison evaluates one joint score with the actual release
specified by selectors and selected private keys. A root test at a
fixed panel uses only one release per $r_t$, with the remaining
selectors fixed. For the independent-input comparison in
\eqref{eq:rootzero} the free matrices may be drawn first since the
score is linear in $F_{i0}$. These lookup keys do not depend on the
symbols supplied by the tree comparison. Polynomially many
release-specific descriptions suffice in these cases once the
independent exterior data have been fixed.

The difficulty occurs at positive depth. The child test applies
nonlinear filters to averages over exponentially many possible
matrices. Sampling one matrix and applying the filter to its
effect need not give the filter of the average. We approximate
these averages in operator norm only inside a computational
comparison. We keep the original averages in the statistical count
and mean inequalities.

\paragraph{Short lists for operator averages.}
For fixed test parameters and label, let $F$ be one of the averages
$F_{ij}$ on at most $w_*$ qubits. The space can have dimension
$2^{w_*}$ with $w_*$ polynomial. Take $H$ independent summands,
with empirical mean $\overline F$. For every positive integer $k$,
\begin{equation}\label{eq:shortlist}
 \E\Tr(\overline F-F)^{2k}
       \le 2^{w_*}(k+1)k^{2k}/H^k .
\end{equation}
Indeed the centered summands are self-adjoint contractions. A word
with a singleton index has zero expectation, and all other words
use at most $k$ indices, as in Lemma~\ref{lem:moment}. Their traces
are bounded in modulus by the dimension. For inverse-polynomial
$\nu>0$ choose $k=w_*+2$ and the next power of two
$H\ge16k^2/\nu^2$. The right side is less than $\nu^{2k}$.
Since the trace of the even power dominates the norm to that
power, some list achieves $\|\overline F-F\|\le\nu$.

Each list stores actual parent labels and maps, fixing the parameters
of each listed invocation. Apply the argument recursively to both
averages in \eqref{eq:increment} at each such invocation. With the
constant depth $D$ of Section~\ref{part:quantifiers} the resulting
tree has polynomially many leaves, hence only polynomially many
release descriptions. A reversible circuit can read these lists
coherently from classical advice.

\paragraph{Noncommutative Chebyshev estimate.}
To bound the precision needed at the leaves, let $f$ be a polynomial
of degree $l$ with $|f|\le1$ on $[0,1]$. For positive contractions
$A,B$ we have
\begin{equation}\label{eq:chebbound}
    \|f(A)-f(B)\|\le4\Big(\sum_{j=1}^l j^2\Big)\|A-B\| .
\end{equation}
Indeed the Chebyshev coefficients of $f((1+t)/2)$ have modulus at
most two by the cosine formula. Write $T_j(\cos t)=\cos jt$ and
$U_j(\cos t)=\sin((j+1)t)/\sin t$, with continuous endpoint values.
The three-term recurrence gives, in the indicated order for
self-adjoint contractions $X,Y$,
\begin{equation}\label{eq:chebdifference}
 \begin{aligned}
 T_j(X)-T_j(Y)
   &= U_{j-1}(X)(X-Y)\\
   &\quad+2\sum_{s=1}^{j-1}U_{j-1-s}(X)(X-Y)T_s(Y).
 \end{aligned}
\end{equation}
For example the recurrence for the difference has inhomogeneous
term $2(X-Y)T_s(Y)$ at step $s+1$ and initial difference $X-Y$.
Since $\|U_j(X)\|\le j+1$, the norm is at most
$j^2\|X-Y\|$. Rescaling $X=2A-I$, $Y=2B-I$ proves
\eqref{eq:chebbound} without any commutation hypothesis.

Thus the binomial filters in the count argument have polynomial
perturbation factors. Products and powers of contractions lose at
most the sum of their factor errors. In particular, if the error
entering one level is $\zeta$, its output error is at most
$P(\lambda)(\zeta+\nu)$ for a fixed polynomial $P$ bounding the
filter and product costs in \eqref{eq:increment}. Iterating over
constant depth permits any desired inverse-polynomial accuracy using
polynomial list lengths and sufficiently accurate circuits at the
leaves. The joint event loses at most the sum of local errors.
Here one can use the exact walk effects in the statistical recursion
and approximate them afresh at each computational comparison,
including \eqref{eq:rootzero}.

\paragraph{Why the advice is independent of the challenge.}
In a bit encryption comparison the supplied public key occupies an
unprocessed unselected position. The selected private keys of that
layer, both branches at completed layers, other selected keys, tag
tapes, panel and needed path and sibling labels can all be sampled
independently of the supplied public key and its challenge. For
stream comparisons the corresponding data are independent of the
supplied stream. In the tree comparison the panel and free selectors
are independent of the supplied expansion. Its symbols may vary.
The direct sampler of Section~\ref{part:direct} uses the original
uniform node label at a layer change. The new preimage is never
an extra test input. At a singleton the test remains unchanged
through all suffix changes. Nonreached positions and rank aborts
give a common output.

There are only polynomially many choices of count, site, target
length and prediction length. Advice can include the lists for
all these choices, with other public data on the inputs. In
particular the chooser's output is not fixed by conditioning on
the unknown public key. The public key contains unselected keys
which are absent from the release. Allowing the device to depend
arbitrarily on that public key would invalidate this fixing argument.

More formally, suppose an inverse-polynomial oriented gap persisted
on an infinite subsequence. Pad and choose the comparison index as in
Section~\ref{part:quantifiers}. Reverse the sign if needed and fix the
independently sampled exterior data for at least the average signed
gap. This fixes no part of the supplied comparison sample. Conditional
on those data the operators to be approximated are independent of
that sample, even though the state on which they act may depend on
it. Include the fixed data, short lists and needed release-specific
descriptions in classical advice. Choose errors smaller than the gap
after accounting for polynomial multiplicities, and take arbitrary
advice elsewhere. The resulting nonuniform comparison contradicts
the stated assumption. Different comparisons may use different lists
because the statistical inequalities were proved for the original
effects throughout.
\end{proof}

This sparsification supplies short descriptions for averages of
locally describable tests. It cannot supply an arbitrary circuit at
a fixed release on polynomially many split qubits. The distinction
between polynomial joint port \emph{dimension} and polynomially many
qubits is therefore essential to the scope of the result.

\section{Rate variants of the simultaneous construction}\label{part:rates}

\subsection{One tail slot for common recovery}

If only common recovery and ordinary IND-CPA are required, fix the
slot bit in \eqref{eq:payloads} to zero and omit the filler. The
length is then $m-\min(m,\lambda)+H(\lambda)$, giving limiting
rate one when $m/H(\lambda)\to\infty$. This statement uses uniform
QPT LWE. The recovery proof in Section~\ref{part:bothroot} never
changes a tail and uses only independence from the prefix.

For ordinary IND-CPA, first consider encryption of the short token
alone. The chosen-pair proof for the top change works for arbitrary
pairs of $t_0$-bit terminal vectors in each row, without any payload
comparison. Copying a classical guess gives pre-release token
indistinguishability. In the one-slot CPA experiment replace the
real encrypted token by a fixed dummy token. The reduction knows
the real seed and can form the corresponding tail. Now the seed
is unused elsewhere, so replace the stream by uniform. The final
law is independent of the column for equal lengths. This argument
has no key release. It does not prove chosen-pair unclonability for
the one-slot version. The rate-one decision theorem in
Section~\ref{part:storage} has different hypotheses.

\subsection{Rescaling above a prescribed length threshold}

Under the nonuniform classical-advice form of \eqref{eq:matrix},
fix $\gamma>0$. Choose a polynomial bound $H(n)\le C n^A$ at
native dimension $n$ and an integer $t>A/\gamma$. Use the entire
two-slot scheme at $n=\ceil{\lambda^{1/t}}$ for every batch and
length at external parameter $\lambda$. In particular the prefix
cutoff becomes $\min(m,n)$. For every $m\ge\lambda^\gamma$,
$H(n)/m=O(\lambda^{A/t-\gamma})=o(1)$, with no dependence on
the batch bound. A gap inverse polynomial in $\lambda$ along an
infinite subsequence gives a gap inverse polynomial in $n$ by
selecting one such $\lambda$ as classical advice for each relevant
$n$. All costs remain polynomial since $\lambda\le n^t$.
This tradeoff changes the native dimension and leaves the cost
formula at that dimension unchanged.

\section{A compact token for one challenge}\label{part:pauli}

We now prove Theorem~\ref{thm:single}, using the stream and
parameters of Section~\ref{part:packpars}. For one challenge we can
remove the tables and the inner-product mask. We need to handle an arbitrary
\emph{pair} of $t$-bit tokens.
Changing one bit at a time would be problematic. For a fixed strategy,
let $a_x$ and $c_x$ denote the probabilities of unanimous answers 0
and 1 on input $x$. The payoff on $(x,y)$ is $(a_x+c_y)/2$.
At an intermediate string $y$ the sum $a_y+c_y$ can be zero because
the receivers disagree. For example, unanimous zero on $x$, disagreement
on $y$, and unanimous one on $z$ give payoff $1/2$ on both adjacent
pairs yet payoff one on $(x,z)$. We will reduce the whole pair to a
single binary game by changing coordinates once.

\subsection{An orthogonal family of observables}

Let $P_i$, $i\in[J]$, be traceless Hermitian unitaries on $\C^D$
with $\Tr(P_i P_j)=D\one_{\{i=j\}}$. For uniform $i$ and a fair bit
$b$, send the density operator
\[
             \rho_{i,b}=D^{-1}(I+(-1)^bP_i).
\]
The splitter acts before $i$ is disclosed, and two separated receivers
then learn $i$ and guess $b$.

\begin{lemma}[Binary game]\label{lem:binary}
Joint success is at most $\tfrac12+\tfrac12\sqrt{D/J}$. The bound
also holds if an independent fair sign multiplies the observable
and this sign is included in the release.
\end{lemma}

\begin{proof}
This is the uniform-key case of \cite[Lemma~11]{bcg} for qubit
spaces. We include the disagreement argument of \cite{ars,rag}
to keep track of the constant and the reference register.
Let $B_i,C_i$ be the receivers' Hermitian contractions, with effects
$(I+(-1)^b B_i)/2$ and $(I+(-1)^b C_i)/2$. All $B_i$ commute with
all $C_j$. Define
\begin{align*}
 S&=\E_i P_i^\T\otimes B_i,& T&=\E_i P_i^\T\otimes C_i,\\
 A&=\E_i I\otimes B_i C_i,& R&=I-A,\qquad
 Y=S+T,\quad Z=S-T .
\end{align*}
For the normalized Choi state $\omega$ of the splitter, expand the
two effects and average over $b$ in \eqref{eq:choi}. The even terms
give $(I+A)/4$ and the surviving correlation terms give $Y/4$.
Consequently
\begin{equation}\label{eq:pay}
 p_{\rm bit}=\tfrac12+\tfrac14\Tr\bigl(\omega(Y-R)\bigr).
\end{equation}

Orthogonality gives the block identities
\[
 \sum_{a,b} S_{ab}^*S_{ab}=\frac{D}{J^2}\sum_i B_i^2,\qquad
 \sum_{a,b} T_{ab}T_{ab}^*=\frac{D}{J^2}\sum_i C_i^2 .
\]
By Proposition~\ref{lem:overlap}, $\norm{ST}\le\beta_0=D/J$. For every
integer $j\ge0$ we also have
\begin{equation}\label{eq:powers}
                         \norm{SA^jT}\le\beta_0 .
\end{equation}
Indeed, in each word in the expansion of $A^j$ move the $C$ factors
to the left past $S$ and the $B$ factors to the right past $T$.
The order within either family stays fixed. The resulting word is
$ST$ multiplied on both sides by contractions.

For $u,v\in[-1,1]$, $(1-uv)^2-(u-v)^2=(1-u^2)(1-v^2)\ge0$.
Applying $1-uv\ge|u-v|$ to the commuting local observables and
using the two signs of $P_i^\T$ yields $R\pm Z\succeq0$.
Equivalently the block matrix with diagonals $R,R$ and off-diagonals
$Z$ is positive. Add $\theta I$, $\theta>0$, to its lower diagonal.
The Schur complement with $H_\theta=(R+\theta I)^{-1}$ gives
$ZH_\theta Z\preceq R$. Expanding the positive operator
$(Y-H_\theta^{-1})H_\theta(Y-H_\theta^{-1})$ now yields
\begin{align*}
 2(Y-R)-\theta I
 &\preceq YH_\theta Y-ZH_\theta Z\\
 &=2(SH_\theta T+TH_\theta S)\preceq(4\beta_0/\theta)I .
\end{align*}
The last inequality follows by expanding
$H_\theta=\sum_{j\ge0}A^j/(1+\theta)^{j+1}$ in norm and using
\eqref{eq:powers}. The coefficients sum to $1/\theta$. Taking
$\theta=2\sqrt{\beta_0}$ in \eqref{eq:pay} proves the claim.
A fixed global sign preserves the hypotheses, so averaging over a
disclosed independent sign also works.
\end{proof}

\subsection{Controlled Pauli encryption of a whole token}

Return to the native dimension $n$ of \secnum{part:lwe}. Set
\begin{equation}\label{eq:compact}
 t=1+\kappa,\qquad s_0=2n+1,\qquad d_0=2^{s_0},\qquad
 h_0=2s_0t+t(t+1)/2 .
\end{equation}
The uniform $h_0$-bit inner key $k$ consists of two independent binary
$s_0\times t$ matrices $A_1,A_2$ and the coefficients of a uniform
zero-constant Boolean polynomial
\[
       f(y)=\sum_j f_j y_j+\sum_{i<j} f_{ij}y_i y_j .
\]
Let $W(v,w')=X(v)Z(w')$ be the real Pauli acting by
$W(v,w')\ket{r}=(-1)^{w'\cdot r}\ket{r+v}$. Its transpose need not
equal itself. For a token $u\in\F^t$ apply the isometry
\begin{equation}\label{eq:isometry}
 V_{k,u}\ket{\psi}
 =2^{-t/2}\sum_{y\in\F^t}(-1)^{f(y)+u\cdot y}
             \ket{y}\,W(A_1 y,A_2 y)\ket{\psi}
\end{equation}
to the maximally mixed state on $s_0$ qubits. This input can be a
uniform computational basis state whose sampling record is discarded.
Send the $t+s_0$ output qubits.

The circuit starts with $H_2^{\otimes t}\ket u$, applies the linear
and quadratic signs, then controlled $Z$ operations followed by
controlled $X$ operations. To decrypt, reverse the controlled operations
and signs and apply Hadamards to read $u$. This is exact and efficient.
Averaging the linear coefficients of $f$ kills every off-diagonal prefix
block. Each diagonal block has a maximally mixed suffix. Thus the
key-averaged density is $I/2^{t+s_0}$ independently of $u$, even for
fixed matrices and quadratic coefficients.

\begin{proposition}[One pair, one binary game]\label{prop:pair}
Fix any two strings $u_0,u_1\in\F^t$. For uniform $k$ released after
the split, the probability both receivers identify the fair choice
of token in \eqref{eq:isometry} is at most $1/2+2^{-n-1}$.
\end{proposition}

\begin{proof}
If the strings coincide the bit is independent of the entire view.
Otherwise take an invertible binary matrix $P_*$ such that
$(u_0+u_1)\cdot P_*(z,j)=j$ for $z\in\F^{t-1}$ and $j\in\F$.
Use a basis of the kernel for the first columns and a vector outside
it for the last. Reindex the sum by $y=P_*(z,j)$ and write
\begin{align*}
 A_1P_*&=[A_0\mid v],\qquad A_2P_*=[B_0'\mid w'],\\
 f(P_*(z,j))+u_0\cdot P_*(z,j)
        &=f_0(z)+j(\tau+\gamma\cdot z).
\end{align*}
Right multiplication acts bijectively on each matrix space.
Invertible linear substitution acts bijectively on the space of
Boolean polynomials of degree at most two with zero constant, reducing
squares to linear terms. Adding a fixed linear polynomial is also
bijective. Hence the entries of these matrices and the coefficients
of $f_0,\tau,\gamma$ are independent fair bits.

The Pauli order contributes one more sign. Commuting $Z(B_0'z)$
past $X(v)$ gives
\[
 W(A_0z+jv,B_0'z+jw')
 =(-1)^{jz\cdot (B_0')^\T v}
      W(A_0z,B_0'z)\, W(v,w')^j .
\]
Make the triangular change $\gamma'=\gamma+(B_0')^\T v$.
Conditional on $(A_0,B_0',f_0,\gamma')$ the remaining $v,w',\tau$
are still independent and uniform. In this conditioning define
\[
 \mathcal J\ket{j,\psi}=
 2^{-(t-1)/2}\sum_z(-1)^{f_0(z)+j\gamma'\cdot z}
         \ket{P_*(z,j)}W(A_0z,B_0'z)\ket{\psi}.
\]
For each $j$ this map preserves inner products, and the two prefix
supports are disjoint. It is an isometry independent of $v,w',\tau$.
The encoding of $u_b$ in \eqref{eq:isometry} equals $\mathcal J$
applied to
\[
 \frac{\ket0\ket\psi+(-1)^{b+\tau}\ket1 W(v,w')\ket\psi}{\sqrt{2}} .
\]
Mixing the suffix gives, before the fixed isometry, the state
\begin{equation}\label{eq:binary}
 \frac{I+(-1)^{b+\tau}P_{v,w'}}{2d_0},\qquad
 P_{v,w'}=\begin{pmatrix}0&W(v,w')^*\\W(v,w')&0\end{pmatrix}.
\end{equation}
In particular, the upper block uses the adjoint even for a
skew-symmetric Pauli. The $d_0^2$ matrices $P_{v,w'}$ are traceless
Hermitian unitaries. Distinct shifts have disjoint support and distinct
characters at the same shift give zero trace product by orthogonality.
The squared Hilbert--Schmidt norm of each matrix is $2d_0$.

Compose the fixed isometry with the splitter. Upon release, the two
receivers can invert every displayed change of variables to reconstruct
the full $k$. Providing the conditioning data in advance can only
increase their options. Lemma~\ref{lem:binary} with $D=2d_0$ and
$J=d_0^2$ gives excess at most $\tfrac12\sqrt{2/d_0}=2^{-n-1}$
in every conditioning, and hence on average.
\end{proof}

\section{A packed receiver non-committing header}\label{part:packed}

The single-challenge header must protect the $h_0$ key bits in
\eqref{eq:compact}. A separate LWE public matrix for every bit would
be expensive. We use one matrix for the entire key and one subset sum
for each group of up to $B_0=an$ bits. This introduces dependencies
between all entries of a group. We prove the required hiding estimate
jointly, keeping the selected entries visible. The receiver
non-committing encryption (RNCE) property we use is the ability to
prepare a header before learning its uniform target and to select
one consistent secret key afterwards.

\subsection{Packing and two-bit rounding}

Partition $[h_0]$ consecutively into $L_0=\ceil{h_0/B_0}$ nonempty
blocks of size at most $B_0$. Define cyclic nearest rounding by
\[
      \rd(x)=\floor{4x/P+1/2}\bmod4\in\Z_4 .
\]
Reconstructing at $(P/4)\rd(x)$ produces cyclic error at most $P/8$.

\paragraph{Keys.}
Sample $A\in\Z_P^{N\times n}$ uniformly. For each $i\in[h_0]$ and
$j\in\{0,1\}$ sample a uniform $v_{ij}\in\Z_P^n$ and independent
$e_{ij}\leftarrow\widehat\chi^{[N]}$. Set $B_{ij}=Av_{ij}+e_{ij}$.
Sample $\sigma\leftarrow U_{h_0}$ independently. The token public
and secret keys are respectively
\[
         p=(A,(B_{ij})_{i,j}),\qquad
         d_{\rm sec}=(\sigma,(v_{i,\sigma_i})_i).
\]
Discard every unused secret column, the errors and the setup tape.
Again append the independent $M$ to both keys in the long scheme.

\paragraph{Token encryption.}
Sample $k\leftarrow U_{h_0}$ and prepare \eqref{eq:isometry} on
the input token $u$. Independently for each block $I$ take
$r_I\leftarrow U_N$. Send the quantum register together with
\begin{equation}\label{eq:packed}
 \begin{aligned}
 U_I&=A^\T r_I\bmod P,\\
 V_{ij}&=\rd\big(B_{ij}^\T r_I+(P/2)k_i\big),
              \qquad i\in I,\quad j=0,1 .
 \end{aligned}
\end{equation}
Each $U_I$ is shared by the whole block. Each $V_{ij}$ takes two bits.

\paragraph{Recovery.}
For $i\in I$, find the nearer of $0,P/2$ to
$(P/4)V_{i,\sigma_i}-v_{i,\sigma_i}^\T U_I$ modulo $P$.
The perturbation before rounding is $e_{i,\sigma_i}^\T r_I$,
of absolute value at most $N n^2<P/8$ by \eqref{eq:noise}.
Rounding adds at most $P/8$, leaving total cyclic error strictly
less than $P/4$. Thus every bit is correct on the full support of
the implemented sampler. Invert \eqref{eq:isometry} with the resulting
$k$, and use the slot and seed as in \eqref{eq:send}.

\subsection{A joint hybrid for all unselected columns}

\begin{lemma}[Complementary branches]\label{lem:packed}
In \eqref{eq:packed} change the bit inside the rounding to
$k_i+\one_{\{j\ne\sigma_i\}}$ in $\F$. Keep the quantum ciphertext
unchanged. For the respective joint winning probabilities
$p_{\rm token}$ and $p_{\rm flip}$,
\begin{equation}\label{eq:flip}
 |p_{\rm token}-p_{\rm flip}|
 \le h_0(\Delta_{\rm real}+\Delta_{\rm flip}+2\delta_N)
                       + L_0\,2^{-n},
\end{equation}
where the two computational gaps are for averaged tests of
\eqref{eq:lwe} with $N$ rows.
\end{lemma}

\begin{proof}
In each experiment separately replace the $h_0$ unselected public
columns by independent uniform columns, one at a time. For each
transition sample $\sigma$ first, use the supplied LWE matrix as
$A$, and place the challenge column in the designated unselected
position. Generate all selected columns with known secrets. Other
unselected columns are generated according to their hybrid positions.
The test can now run everything from public-key delivery to the winning
event. It needs no secret for the supplied column. The real endpoint
of each transition costs at most $\delta_N$ for the error sampler.
This proves the computational part of \eqref{eq:flip} even for a
pair chosen after seeing all the public columns.

It remains to compare two experiments in which all the unselected
columns are uniform. For a block $I$ of size $j$, fix $\sigma,A$
and the selected columns and their secret data. Apply
Proposition~\ref{lem:hash} with
\[
 F(r_I)=\bigl(A^\T r_I,(B_{i,\sigma_i}^\T r_I)_{i\in I}\bigr),
       \qquad D_*=(B_{i,1-\sigma_i})_{i\in I}.
\]
The first output has at most $P^{n+j}$ possible values. Thus the
unselected raw sums can jointly be replaced by independent uniform
values at distance at most
\begin{equation}\label{eq:packedtv}
            \tfrac12\sqrt{P^{n+2j}2^{-N}}\le 2^{-n-1}.
\end{equation}
We have retained even the \emph{unrounded} selected sums. In this
step the public label $D_*$ remains in the distribution being compared.
A pointwise assertion for adversarially fixed unselected columns
would not follow from the collision estimate.

To make the order of operations explicit, sample these raw sums
privately before message choice. The public data can then be given
to the first stage. Its residual state, all other blocks generated
with fresh coins, the quantum ciphertext, the addition of offsets,
rounding and the release are obtained by channels on the joint law.
This proves that \eqref{eq:packedtv} suffices for one block of the
whole experiment. Change all $L_0$ blocks in turn. After these changes
the unselected sums are uniform, and either choice of offsets gives
the same distribution. The two directions together cost $L_0\,2^{-n}$.
Restoring the unselected public columns proves the lemma.
\end{proof}

\subsection{Release and concrete bounds}

\begin{proof}[Proof of the native bounds in Theorem~\ref{thm:single}]

In the flipped game the two plaintexts on row $i$ are
$(a_i^*,1-a_i^*)$ where $a^*=k+\sigma$. Since $(k,\sigma)\mapsto
(k,a^*)$ is bijective, we can generate the public columns, keep the
two private tables for the reduction, and form the complementary
header using a uniform $a^*$ independent of $k$. Given $k$ after
the split, each receiver reconstructs
\[
      \sigma=k+a^*,\qquad
      d_{\rm sec}=(\sigma,(v_{i,\sigma_i})_i).
\]
Both receivers deliver exactly this same release to the original
local algorithms. The auxiliary tables and $a^*$ used in simulating
the release are independent of the challenge bit and inner key.
In this reordered sampling fix the underlying key pairs and public
data, the chosen pair, $a^*$ and the independent header coins.
Leave $\sigma$ unfixed, since fixing it together with $a^*$ would
determine $k$. The retained choice state is part of the splitting
channel. We still average
over the maximally mixed suffix in \eqref{eq:isometry}.
Proposition~\ref{prop:pair} gives $p_{\rm flip}\le1/2+2^{-n-1}$.

Combining Proposition~\ref{lem:slots} and Lemma~\ref{lem:packed} with
\eqref{eq:streamgap}, including the bounded-tape index convention,
proves
\begin{equation}\label{eq:bound1}
\begin{aligned}
 p_{\rm long}-\tfrac12
 &\le 2^{-n-1}+L_0 2^{-n}
   +h_0(\Delta_{\rm real}+\Delta_{\rm flip}+2\delta_N)\\
 &\quad+B(\Delta_{\rm step}+\delta_{p_0})+2(2h_0+B)2^{-2n}.
\end{aligned}
\end{equation}
All coefficients are polynomially bounded in $n$ for any fixed polynomial
length bound. Key generation takes no length bound.
Its exact lengths are
\begin{equation}\label{eq:singlesize}
 \begin{aligned}
 |\pk|&=a\bigl[N(n+2h_0)+p_0 n\bigr],\\
 |\sk|&=h_0(1+na)+a p_0 n,\\
 |\ct|_{\rm classical}&=2m+L_0na+4h_0,\qquad
 |\ct|_{\rm quantum}=t+s_0,\\
 H_1(n)&=L_0na+4h_0+t+s_0\le5h_0+na+t+s_0 .
 \end{aligned}
\end{equation}
Indeed the $2h_0$ rounded entries require $4h_0$ bits, and
$L_0na\le h_0+na$. Since $N=O(n\log^2 n)$,
$t=O(n\log n)$ and $h_0=O(n^2\log^2 n)$, we obtain the native
bounds in Theorem~\ref{thm:single}. For $0<\xi<1/2$ the rate
$m/(2m+H_1(n))$ is at least $1/2-\xi$ precisely when
\[
                    m\ge \frac{(1-2\xi)H_1(n)}{4\xi}.
\]
This gives an explicit distinction between security for short messages
and a high rate for long messages.
\end{proof}

\section{One key distribution across polynomial lengths}\label{part:length}

A fixed relation between the LWE dimension and a minimum message
length is unnecessary. For $\lambda\ge4$ independently generate a native key pair for
every power of two $n$ from 4 through $\lambda$. The public and secret
keys are the respective full lists. Both receivers get the whole
secret list. Geometric summation of \eqref{eq:singlesize} gives
\[
       |\pk|=O(\lambda^3\log^5\lambda),\qquad
       |\sk|=O(\lambda^3\log^3\lambda).
\]
For $m$ bits choose the largest listed $n$ with $n^3\le m$, taking
4 if none qualifies. Use only that entry. The typed slots specify
$m$ and hence the entry to use. Even the total length
$2m+H_1(n(m))$ identifies $m$. On the powers of two all terms of
\eqref{eq:singlesize} are nondecreasing, including $L_0$ because
$h_0/(na)=(t/(na))(2s_0+(t+1)/2)$ increases there.
Indeed $t/a=(20n+(10n+1)/w)/12$ increases on doubling $n$
for $w\ge2$, as does $(2s_0+(t+1)/2)/n$. One can
therefore try each entry and check the selection rule.

For $m\ge64$, $n\le m^{1/3}$, so the length is
$2m+O(m^{2/3}\log^2 m)$, even when the table stops before $m^{1/3}$.
If $m\ge\lambda^\alpha$ for any fixed $\alpha>0$, this gives the stated
rate. We must still justify security when the adversary chooses $m$
after examining \emph{all} public keys.

\begin{proof}[Proof of the length assertion of Theorem~\ref{thm:single}]
At a given listed $n$ embed a native public key in the list and generate
every other key pair locally. Run message choice. If the adversary
chooses this entry, continue the native experiment and supply the
other secret keys locally at release. Otherwise submit a fixed legal
pair and have both receivers answer zero. On this latter branch success
is exactly $1/2$. The resulting native excess is
\[
 \Pr[n\text{ selected and win}]-\tfrac12\Pr[n\text{ selected}].
\]
These signed contributions sum to the original excess. This argument
avoids conditioning the challenge public key on the selection event.

For all sufficiently large $\lambda$, a selectable $n$ satisfies
$2n\ge\min(\lambda,\lambda^{\alpha/3})$. Thus $\lambda\le(2n)^k$
for any fixed integer $k\ge\max(1,3/\alpha)$. Key generation for all
other entries and the entire strategy have polynomial cost in $n$.
A nonnegligible total excess would yield a nonnegligible contribution
at one of the logarithmically many entries along an infinite sequence.
By \eqref{eq:bound1}, one of the three LWE test families would then
have a nonnegligible absolute gap along a subsequence. For nonuniform
circuits the associated $\lambda$ can be included in the advice.

For uniform security we must locate a useful index without knowing
even the sign of its gap. At dimension $n$, draw an index $\lambda$
from $[ (2n)^k ]$, using the bounded-tape convention. Use a constant
test if $\lambda<4$ or $n$ is absent from the list. For each
valid index take the specified binary test with signed LWE gap
$d_\lambda$ (LWE minus uniform). Run independent copies on a locally sampled LWE input
and a uniform input and let $S\in\{-1,0,1\}$ be the difference of
the answers. On the external input return the test answer for $S=1$,
its complement for $S=-1$, and a fresh fair bit for $S=0$. At fixed
index independence gives signed gap
\[
              \E[S\mid\lambda]\,d_\lambda=d_\lambda^2
\]
up to the negligible error in Proposition~\ref{lem:sampling}. Index rounding
adds negligible error. The averaged squared gap is nonnegligible if
any one index has nonnegligible absolute gap infinitely often, since
every relevant index has inverse-polynomial probability. This
contradicts \eqref{eq:lwe}. The exponent $\alpha$ is used only in
bounding the reduction's running time. It is absent from the key
generator and the encryption rule.
\end{proof}

The geometric scheme gives no security claim for subpolynomial lengths
in $\lambda$. A small dimension can be selected
infinitely often, and $\lambda$ need not be polynomial in that dimension. The
native scheme of \secnum{part:packed} remains
available for these lengths at its native overhead.

\section{The capacity of black-box comparison reductions}\label{part:compare}

The two-slot argument pays for both possible messages. Is this
expense forced by the proof method? We examine proofs that use a
strategy as a private computation, communicating only through the
ordinary messages of a one-challenge game. We allow a whole collection
of signed scores and arbitrary reasoning about their simultaneous
smallness. The central step will be to recover two positive ensembles
from these scores, even if the proof never generates either ensemble.

\subsection{The one-challenge specialization}

For this section and the next, $p$ denotes a public key and $k$
denotes a classical release. The letter $h$ measures the logarithm
of the size of the release alphabet, including all auxiliary messages
sent at that time.

Fix a length $m\ge1$. Key generation produces classical keys $(p,k)$.
The sender publicly encrypts an
$m$-bit classical string into a register of dimension at most $D=2^c$, counting
both bits and qubits. The receivers' classical release alphabet has size at most
$K=2^h$. Fixed-size registers can include any necessary length or failure flags.
The decoder, with $p$ implicit, has effects $E_z^{p,k}$ satisfying $\sum_z
E_z^{p,k}\preceq I$ for every release, including malformed ones. It receives no
description of the challenge pair.

The splitter sees $p$, chooses an ordered pair $(x,y)$, and receives an encryption
of $x$ for a fair bit $b=0$ or of $y$ for $b=1$. It splits before release. Bob and
Charlie each receive the same entire $k$ and answer locally without communication.
Write $w(A)$ for the probability that both answer $b$. Security asks for $w(A)\le
1/2+\operatorname{negl}(\lambda)$ for every QPT strategy.

Assume the setup, public encryption and honest decoder are efficient. A universal
guarantee includes the following subclass. After seeing $p$, the strategy draws a
\emph{uniform ordered distinct pair}, reports it, and retains it. Write
\[
 M=2^m,\qquad N=M(M-1).
\]
It suffices that the average honest decryption error for a uniform message is at
most $\eta$. The exact distinct-pair sampler can be used analytically. Polynomially
capped rejection changes the law by at most $2^{-\lambda}$ with $\lambda$ attempts,
since $M\ge2$. We use the ideal law below. Both comparison games and the real game
can absorb this error for polynomially many calls.

\subsection{Access to the strategy and the comparison budget}

A call supplies a public key, gets the pair, supplies the quantum ciphertext, and
obtains two classical answers after supplying classical releases. The splitter and
the two local computations are private to the strategy. There is no access to their
work registers, circuit descriptions, random tapes or inverses. The tester may keep
a quantum reference, use unequal releases, and use arbitrary scores. For each
$p,x,y$ and release pair $k,l$, write $A_{ij}^{p,x,y;k,l}$ for the effect on the
ciphertext for answers $(i,j)$. These are induced by the \emph{same} splitting
channel across all $k,l$ and by separate local measurements. We optimize only over
physical finite-dimensional strategies and, equivalently for continuous linear
objectives, their closure. Shared randomness makes the set convex. Its closure is
compact in the finite-dimensional space of these effect arrays.

An affine score is
\begin{equation}\label{eq:affscore}
 F(A)=a+\sum_{p,x\ne y,k,l,i,j}
   \operatorname{Tr}\big(T_{ij}^{p,x,y;k,l} A_{ij}^{p,x,y;k,l}\big).
\end{equation}
The $T$ are arbitrary Hermitian matrices. Say the score has budget $B$ if some
distribution $\pi$ on public keys satisfies
\begin{equation}\label{eq:budget}
 \sum_{k,l,i,j}\|T_{ij}^{p,x,y;k,l}\|_1
 \le B\,\pi(p)/N\qquad\text{for every }p,x\ne y.
\end{equation}
Here $\|\cdot\|_1$ is the trace norm. All input registers of size $c$ may be
quantum. For a prescribed classical subregister the tester matrices may be dephased
in its given basis, which preserves the scores and cannot increase the budget. The
budget can be added under sums, using the budget-weighted mixture of the public-key
distributions. Multiplication by a scalar costs its absolute value.

\paragraph{Cost of a physical test.}
Every physical one-call acceptance test has budget at most 4. To see this, fix the
returned answers $i,j$ on the tester's side. On that path, resolve the classical
releases and the accept event. Steer the retained reference by the corresponding
positive test effects and trace it out, leaving subnormalized positive matrices on
the ciphertext. Equivalently, with joint input $\omega$ and reference effect $H$,
the contribution is $\operatorname{Tr}_{\rm ref}[(I\otimes\sqrt
H)\omega(I\otimes\sqrt H)]$. Its pairing with $A_{ij}$ gives the required
probability. For fixed answers the sum of the traces over the releases is at most
$\pi(p)/N$, since the tester with those answers forced is a physical experiment.
This also permits a later release to depend on an earlier classical answer. Sum
over the four possible answer pairs. A difference of two tests has budget at most
8. The real score has budget at most 1. These statements require the prescribed
pair to be drawn inside the call after $p$ is supplied.

\subsection{Comparison at constant advantage}

\begin{theorem}[One-call comparison bound]\label{thm:affine}

In the preceding uniform-pair experiment let $g_1,\ldots,g_J$ be affine scores of
budget at most $B_*$ each. They can be signed differences of experiments. Suppose
the following two facts hold at the given parameters.

\begin{enumerate}
\item Whenever a physical strategy satisfies $\max_j|g_j(A)|\le r$, it has $w(A)\le
1/2+1/32$, where $r>0$. This implication is a mathematical reduction guarantee for
arbitrary strategies with this interface.
\item On the five efficient strategies in Section~\ref{part:probes},
$|g_j|\le\delta\le r/4$ for every $j$. Assume $\eta\le1/128$.
\end{enumerate}

Then, with $B=1+B_*/(32(r-\delta))$,
\begin{equation}\label{eq:half}
 D K(K-1)\ \ge\ \frac{M(M-1)}{64B}.
\end{equation}
In particular, for polynomial $B_*$ and inverse-polynomial $r$,
\begin{equation}\label{eq:halfas}
 c+2h\ge 2m+\log_2(1-2^{-m})-O(\log\lambda).
\end{equation}
If $m/(h+\log\lambda)\to\infty$, the limiting upper rate is $1/2$.
\end{theorem}

The number of tests does not enter \eqref{eq:half}. Uniform smallness in condition
2 does matter. For an infinite family with uniform budgets, first mix with $C_{00}$
to extend the implication to the closure, as in Section~\ref{part:signed}. The slack
becomes uniform under mixing, and \eqref{eq:budget} gives a common Lipschitz bound
in the maximum operator norm of the effect differences. On $w\ge1/2+1/32+\xi$ the
open sets $|g_j|>r$ then have a finite subcover. Apply the argument with $1/32+\xi$
in place of $1/32$ and let $\xi$ decrease to zero.

For a reduction to a decisional assumption, condition 1 says that any constant
excess above the indicated threshold would give a detectable comparison gap.
Condition 2 is usually supplied by hardness, since the five strategies are
efficient. For a polynomial list of uniformly indexed tests the needed uniformity
follows by standard estimation on the efficient probes when both sides can be
sampled, or by the corresponding nonuniform hardness assumption.
The bound itself is unconditional. Section~\ref{part:fresh} treats adaptive
calls and shows that the packed construction attains the rate.

\subsection{Five strategies and a common fallback}\label{part:probes}

Write $C_{ij}$ for the constant answers $(i,j)$. Use the following strategies with
the same public-key and pair interface.

\begin{center}
\small
\begin{tabular}{@{}l p{.64\linewidth} r@{}}
\toprule
Strategy & Action after receiving the ciphertext & Real score\\
\midrule
$C_{00}$ & Both answer 0. & $1/2$\\
$C_{11}$ & Both answer 1. & $1/2$\\
$C_{10}$ & Bob answers 1 and Charlie answers 0. & $0$\\
$F_0$ & Bob gets the input and answers 0 exactly when decryption
yields $x$. Charlie answers 0. & $\ge(1-\eta)/2$\\
$F_1$ & Charlie gets the input and answers 1 exactly when decryption
yields $y$. Bob answers 1. & $\ge(1-\eta)/2$\\
\bottomrule
\end{tabular}
\end{center}

Both forwarding strategies return \emph{the same pair $(1,0)$} on a failed check.
This lets us subtract the same quantity from two different optimal scores. For
instance, the part of the score gained by Bob's successful check is measured
relative to $C_{10}$. Even if the original score is signed, the positive part of
that difference will be an ensemble of ciphertexts. A terminal upper bound controls
the negative part.

We first prove a dimension inequality for such ensembles. It also applies directly
to honest ciphertexts.

\subsection{Decoding two subnormalized ensembles}\label{part:ensembles}

Fix $p$ and omit it. For distinct $x,y$ define $t_{xy}\ge0$ by
\begin{equation}\label{eq:pairs}
 t_{xy}^2=\sum_{k\ne l}\operatorname{Tr}(E_x^k E_y^l),
 \qquad \sum_{x\ne y}t_{xy}^2\le DK(K-1).
\end{equation}
The sum bound follows by adding the nonnegative $x=y$ terms and using the two POVM
bounds for each $k\ne l$.

Let $R_k,S_l$ be arbitrary positive matrices with $R=\sum_kR_k$ and $S=\sum_l S_l$.
Neither equality of traces nor closeness of the two marginals is required. Put
\[
 G(R,S)=\frac{\operatorname{Tr}R+\operatorname{Tr}S+\|R-S\|_1}{2}.
\]
This is the best binary decision score before release for these subnormalized
alternatives, by the positive-part variational formula. For a binary effect $P$
the score is $\Tr S+\Tr[P(R-S)]$. Choosing the positive spectral
projection of $R-S$ gives the formula.

\begin{lemma}[Two ensembles]\label{lem:decode} The two decoding scores obey
\begin{equation}\label{eq:decode}
 \sum_k\operatorname{Tr}(E_x^k R_k)+\sum_l\operatorname{Tr}(E_y^l S_l)
 \le (1+t_{xy})G(R,S).
\end{equation}
\end{lemma}
\begin{proof}
Let $\Lambda=S+(R-S)_+$. It dominates both marginals and has trace $G(R,S)$.
Complete each ensemble to $\Lambda$ with a failure label on which the decoder
always fails.

For each $k$ dilate the decoder POVM, including its failure effect, to orthogonal
projections on $\mathcal H\oplus\mathcal H_k$. Here $\mathcal H$ is the original
ciphertext space, and each $\mathcal H_k$ is a separate auxiliary space. One
construction stacks the square roots of the effects as an isometry, extends it to a
unitary, and conjugates the outcome projections. Extend the resulting $P_z^k$ by
zero on all other auxiliary spaces. They compress to $E_z^k$ on $\mathcal H$. For
$k=l$, $P_x^kP_y^k=0$. For $k\ne l$, the two dilation spaces meet only on $\mathcal
H$, so
\begin{equation}\label{eq:dilate}
 \|P_x^k P_y^l\|^2\le\|P_x^kP_y^l\|_{\rm HS}^2
 =\operatorname{Tr}(P_x^kP_y^l)=\operatorname{Tr}(E_x^k E_y^l).
\end{equation}
In particular the dimension in \eqref{eq:pairs} is the original $D$.

Purify $\Lambda$ by its canonical unnormalized vector $v$ on $\mathcal H$ and a
reference, embedding $\mathcal H$ in the enlarged space. The POVM with effects
$(\Lambda^{-1/2} R_k\Lambda^{-1/2})^{\mathsf T}$ on the reference support prepares
the first completed ensemble. Inverses are on the support and transpose is in the
purification basis. Use the square roots of these effects and a label register to
implement an isometry $U$ on the reference. Use $V$ for the second ensemble. Let
$P$ be block diagonal with label blocks $P_x^k$, acting trivially on the remaining
reference, and let $Q$ have blocks $P_y^l$. The completion labels have zero blocks.
The left side of \eqref{eq:decode} is the squared norm of
\[
 L v,\qquad L=\begin{bmatrix}P(I\otimes U)\\ Q(I\otimes V)\end{bmatrix}.
\]
The diagonal blocks of $LL^*$ are contractions. Its off-diagonal block is
$P(I\otimes UV^*)Q$. Each $(k,l)$ block has norm at most $\|P_x^kP_y^l\|$ because
the corresponding reference block is a contraction. The norm of a block operator is
at most the square root of the sum of the squared block norms by row-wise
Cauchy--Schwarz. Equation \eqref{eq:dilate} bounds this by $t_{xy}$. Thus
$\|L\|^2\le1+t_{xy}$ and $\|v\|^2=G(R,S)$, proving \eqref{eq:decode}. The
zero-trace case is immediate.
\end{proof}

For a common normalized marginal, \eqref{eq:decode} says the \emph{sum} of decoding
successes is at most $1+t_{xy}$. This remains useful with constant opening errors.
At perfect correctness each pair must have $t_{xy}\ge1$.
Summation gives the exact count $N\le DK(K-1)$.

For example, when $1\le h\le m$ and $h$ divides $m$, identify the
messages with points in $\mathbb F_{2^h}^{m/h}$. Encode a distinct
pair by its unique affine line. A release indexes one of the $K$
points on this line in a fixed ordering. Each line accounts for
$K(K-1)$ ordered pairs, giving $N/(K(K-1))$ distinct ciphertext
labels before rounding to bits. This representation attains the
dimension count with an encoder that knows both messages.

More generally, let the two ensembles include their branch priors,
so their traces sum to one. Write $g=G(R,S)$ and let $d_{\rm dec}$
denote the left side of \eqref{eq:decode}. Averaging over uniform distinct pairs
and independent public keys, Cauchy--Schwarz and \eqref{eq:pairs} give
\begin{equation}\label{eq:ordinary}
 \E d_{\rm dec}\le\E g+
      \sqrt{\frac{DK(K-1)}{N}\,\E g^2}.
\end{equation}
If a terminal experiment bounds every physical splitter by $1/2+\epsilon$,
the same bound holds for $\E g$, since a classical decision can be
shared. For a correct rate-one computational scheme with $h=o(m)$,
the inequality instead requires $\E g\ge1-\eta-2^{-m/2+o(m)}$.
The optimizing decision need not be efficient.

The key step below is to obtain suitable positive matrices from a general signed comparison.

\subsection{From a signed score to two releases}\label{part:signed}

\begin{lemma}[A common fallback]\label{lem:score} Suppose \eqref{eq:affscore} has
budget $B$ and $F(A)\le U$ for every physical strategy in
Section~\ref{part:compare}. Write
\[
 d_i=U-F(C_{ii}),\qquad f_i=U-F(F_i),\qquad u=U-F(C_{10}).
\]
All are nonnegative. Then
\begin{equation}\label{eq:scoregap}
 [u-d_0-d_1-f_0-f_1]_+^2
       \le 4B u\,\frac{DK(K-1)}{N}.
\end{equation}
\end{lemma}
\begin{proof}
Use $z=(p,x,y)$ for the public transcript. Sum over $z$ only when indicated. Define
\[
 T_{ij}^z=\sum_{k,l}T_{ij}^{z;k,l},\quad
 L_{0,k}^z=\sum_l(T_{00}^{z;k,l}-T_{10}^{z;k,l}),\quad
 L_{1,l}^z=\sum_k(T_{11}^{z;k,l}-T_{10}^{z;k,l}).
\]
In the following trace norms of arrays mean the sum over their classical labels.

First, a pre-release binary measurement can send both parties the same classical
answer. Maximizing this score, by choosing the positive spectral effect separately
at each $z$, gives
\begin{equation}\label{eq:preagree}
 \sum_z\|T_{00}^z-T_{11}^z\|_1\le d_0+d_1.
\end{equation}
Indeed the optimized score is the mean of the two constant scores plus half the
left side. This step uses the mathematical upper bound for unrestricted strategies.
It places no efficiency demand on the spectral effects.

Second, send the entire input to Bob while Charlie answers 0. Bob can choose an
arbitrary binary effect for answer 0 at each $z,k$. His optimized score is
$F(C_{10})+\sum_{z,k}\operatorname{Tr}[(L_{0,k}^z)_+]$. The corresponding choice
for Charlie, with Bob answering 1, gives the expression with $L_1$. Set
\[
 R_k^z=(L_{0,k}^z)_+,\qquad S_l^z=(L_{1,l}^z)_+,\qquad
 n_i=\sum_{z,j}\operatorname{Tr}[(L_{i,j}^z)_-],
\]
where $H=H_+-H_-$ is the Jordan decomposition. Let $w_i$ be the total positive mass
for alternative $i$. Subtracting the fallback score and comparing with the
constants gives
\begin{equation}\label{eq:mass}
 w_i=u-d_i+n_i\le u,\qquad n_i\le d_i.
\end{equation}
The total decoding deficit $e_0=\sum_{z,k}\operatorname{Tr}[(I-E_x^{p,k})R_k^z]$ is
at most $f_0$, since
\[
 f_0=u-w_0+e_0+\sum_{z,k}\operatorname{Tr}[E_x^{p,k}(L_{0,k}^z)_-].
\]
The same identity gives $e_1\le f_1$ for $y$.

The marginals are $R^z=\sum_k R_k^z$ and $S^z=\sum_l S_l^z$.
Put $G_z=G(R^z,S^z)$ and $G_*=\sum_z G_z$. Subtracting the same
fallback $T_{10}^z$ on both sides gives
\[
 R^z-S^z=T_{00}^z-T_{11}^z+
 \sum_k(L_{0,k}^z)_{-} - \sum_l(L_{1,l}^z)_{-} .
\] Thus \eqref{eq:preagree}
gives
\begin{equation}\label{eq:agree}
 \sum_z\|R^z-S^z\|_1\le d_0+d_1+n_0+n_1,
 \qquad w_0+w_1-G_*\ge u-d_0-d_1.
\end{equation}
The second inequality follows by substituting the equality in \eqref{eq:mass}. No
ciphertext distribution was fixed in advance for these two ensembles.

By \eqref{eq:decode} the sum of the two decoding scores is at most $G_*+\sum_z
t_{xy}^{p}G_z$, where $t_{xy}^{p}$ denotes $t_{xy}$ of \eqref{eq:pairs} at public key $p$. It is at least
$w_0+w_1-f_0-f_1$. We have $G_*\le w_0+w_1\le2u$. Also
\[
 G_z\le\operatorname{Tr}(R^z+S^z)\le 2B\pi(p)/N.
\]
Each of the two positive masses is bounded by the sum of the trace norms in
\eqref{eq:budget}. Therefore
\[
 [u-d_0-d_1-f_0-f_1]_+^2
 \le G_*\sum_z (t_{xy}^{p})^2 G_z
 \le 4Bu\, DK(K-1)/N ,
\]
as claimed.
\end{proof}

Only the optimizing choices in \eqref{eq:preagree} and \eqref{eq:mass} require an
unrestricted upper bound. In particular, the lemma already works if the upper bound
is known just for the three families of measurements used there. In the exact case
$d_i=f_i=0$, the two synthesized marginals coincide and both decode perfectly. Then
\eqref{eq:pairs} and \eqref{eq:decode} even give $u\le B DK(K-1)/N$ by counting the
pairs with $t_{xy}^p\ge1$.

\begin{proof}[Proof of Theorem~\ref{thm:affine}]

We include the convex step because condition 1 need not come as a sum of hybrid
gaps. Let $V$ be the maximum of $w$ over the closed strategy set subject to
$|g_j|\le r$ for all $j$. The constant $C_{00}$ satisfies the constraints strictly.
Mixing any feasible limit point with this constant, then approximating by physical
strategies and taking limits, gives $V\le1/2+1/32$.

There are real $a_j$ with
\begin{equation}\label{eq:separation}
 F=w-\sum_j a_jg_j,\qquad U=\sup F=V-r\sum_j|a_j|.
\end{equation}
For completeness, separate the compact convex image $(g(A),w(A))$ from the open
convex region $\|g\|_\infty<r,\ w>V$. The coefficient of $w$ in a separating
functional with the open region above the image must be nonnegative by
unboundedness above, and strictly positive by strict feasibility. Normalize it to
1 and denote the remaining coefficients by $-a_j$. The infimum on
the open side is $V-r\sum_j|a_j|$, approached with $g_j$ tending to
$r\,\operatorname{sgn}(a_j)$. A maximizing
feasible point gives the reverse inequality. This proves \eqref{eq:separation}.

Testing \eqref{eq:separation} on $C_{00}$ gives $(r-\delta)\sum_j|a_j|\le1/32$.
Hence $F$ has budget at most $B$ in \eqref{eq:half}, and differs from $w$ on all
five probes by at most $e=\delta/(32(r-\delta))\le1/96$. In particular
\[
 \tfrac12-2e\le u\le\tfrac12+1/32+e<1,\qquad
 d_i\le1/32+e,\qquad f_i\le1/32+e+\eta/2 .
\]
It follows that $u-d_0-d_1-f_0-f_1\ge1/2-4/32-6e-\eta\ge39/128>1/4$. Substitution in
\eqref{eq:scoregap} proves \eqref{eq:half}.
\end{proof}

\section{Adaptive fresh calls and sharpness}\label{part:fresh}

In this section $q$ counts calls to a one-challenge strategy. The
batch size within each call is one. A tester may adapt across calls
without acquiring access to any private state of a call.

A fresh call uses independent private randomness and work registers, with the
prescribed internal pair sampler. The external tester can keep quantum memory,
entangle inputs, adapt to earlier replies, and schedule calls subject to the
interface. Unused call positions may be filled with dummy calls whose results are
discarded. There is no reset to an internal state of a previous call. Replacing all
but one call by fixed efficient strategies gives a one-call test as in
Section~\ref{part:compare}.

\begin{theorem}[Subquadratic transfer with fresh calls]\label{thm:fresh}
Use the same uniform-pair game and correctness bound as in Theorem~\ref{thm:affine}.
Suppose a family of differences of two such tests $\Delta_j$, each using at most
a common polynomially bounded number $q=q(\lambda)\ge1$ of calls,
satisfies the following quantitative transfer for every physical strategy,
\begin{equation}\label{eq:loss}
 \max_j |\Delta_j(A)|\ \ge \frac{[w(A)-1/2]_+^a}{L}-\rho,\qquad
 1\le a<2,
\end{equation}
where $a$ is fixed, $L\ge1$ is polynomially bounded and $\rho$ is
negligible, all independent of the strategy.
Assume that the absolute differences are negligible uniformly in $j$
when all positions use $C_{00}$, and when a uniformly chosen position
uses any one of the five strategies in Section~\ref{part:probes} while the others
use $C_{00}$. Then \eqref{eq:halfas} holds.
\end{theorem}

For one call, Theorem~\ref{thm:affine} already allows any inverse-polynomial gap
for constant advantage, with no restriction on the exponent.

\begin{proof}
Put $D_0=C_{00}$. Let $H_j(A)$ be the difference of the two tests when one uniform
call position uses $A$ and all others use $D_0$. It is an affine comparison of
budget at most 8. Write $\nu$ for the common negligible bound on the absolute gaps
of the substitutions in the statement.

Use the mixed strategy $A_t$ that independently chooses $A$ with probability $t$ on
each fresh call and $D_0$ otherwise. Its real excess is $t(w(A)-1/2)$. In each
experiment, condition on the subset of positions using $A$. These private choices
can be made at the outset even when the tester is adaptive. The conditional
difference for exactly one such position, averaged over its location, is $H_j(A)$.
Every difference lies in $[-1,1]$. A union bound on pairs of positions gives
\begin{equation}\label{eq:mixture}
 |\Delta_j(A_t)|\le \nu+qt|H_j(A)|+\tbinom{q}{2} t^2.
\end{equation}
There is no independence assumption on the quantum inputs of the tester.

Choose an inverse-polynomial dyadic $t>0$ so small that $q^2t^2/2\le
t^a/(4\cdot32^a L)$. This is possible because $2-a>0$. Eventually $\rho+\nu\le
t^a/(4\cdot32^a L)$. If $w(A)>1/2+1/32$, applying \eqref{eq:loss} to $A_t$ and
using \eqref{eq:mixture} gives
\[
 \max_j|H_j(A)|\ge \frac{t^{a-1}}{2\cdot32^a qL}.
\]
Take $r=t^{a-1}/(4\cdot32^a qL)$, half the displayed bound.
It is inverse-polynomial, so $\delta=\nu\le r/4$ eventually.
Theorem~\ref{thm:affine} applies with $B_*=8$.
\end{proof}

For example, a hybrid proof of $w(A)\le1/2+\rho+L\max_j|\Delta_j(A)|$ has $a=1$.
Its terminal information-theoretic estimate may be an arbitrary operator argument.
No step of the theorem asks for simulated views close to the real views. A
reduction that only asserts \eqref{eq:loss} for efficient $A$ does not supply the
hypotheses. The terminal variational bounds would then require an additional
computational argument.

\paragraph{The quadratic endpoint.}
Two selected positions have probability of order $t^2$ in
\eqref{eq:mixture}. A tester that accepts only if two replies both
have a marked type has probability $t^2$ on a mixture of two deterministic
types. Its one-position contribution is zero. Thus making $t$ small
cannot by itself separate a quadratic signal. This observation
identifies the limit of the argument. It leaves the general quadratic
case open.

Kim, Jeon, Lee and Kim~\cite[Theorem~2, eq.~(7)]{kim} prove a
challenge transfer for coset-state proofs of no intrusion. In their
notation, Corollary~1, eq.~(8), takes $\kappa=4$,
$N=\ceil{4/\epsilon_{\min}}$, $0<\epsilon_{\min}\le\epsilon\le1$
and distinguishing bound $b\le\epsilon/4$. It gives
$\delta\ge\epsilon\epsilon_{\min}/24$, hence
$\delta\ge\epsilon^2/24$ at $\epsilon_{\min}=\epsilon$.
This is the quadratic endpoint. Their Remark~2 explains the use of
the prover circuit's adjoint. Theorem~\ref{thm:fresh} uses $a<2$
and only fresh calls through the classical-answer interface.
Likewise the controlled reflections in \cite[Section~8]{clx} and
Lemma~\ref{lem:mask} go beyond this interface.

\subsection{Attainment with the compact construction}\label{part:match}

Consider the native scheme of Theorem~\ref{thm:single} with a fixed
polynomial message length $m=m(n)$. The derivation of
\eqref{eq:bound1} is a numerical inequality for every physical
strategy. All calculations on the strategy in those comparisons
consist of giving it the public key, receiving the pair, preparing
the ciphertext, releasing the same secret to both receivers and
testing their answers. In particular the passage to token pairs
in \eqref{eq:slots} can be performed by the tester after receiving
the original pair. It does not replace the internal pair sampler
of the tested strategy.

Use the three signed LWE comparisons whose absolute values are
$\Delta_{\rm real},\Delta_{\rm flip},\Delta_{\rm step}$ in
\eqref{eq:bound1}. Each uses one call and has budget at most eight.
If all three have magnitude at most
$r=1/[128(2h_0+B)]$, the excess is at most $1/128$ plus the
negligible statistical terms, hence at most $1/32$ eventually.
Here $B$ counts stream steps as in \eqref{eq:streamgap}.
The five substitutions are efficient, so under \eqref{eq:lwe}
their gaps are negligible. This verifies both hypotheses of
Theorem~\ref{thm:affine}. If a polynomial length is indexed
nonuniformly, take matching nonuniform hardness, or simply use an
efficiently computable length such as $m=n^5$ for attainment.

With $h=|\sk|$ in \eqref{eq:singlesize} the example $m=n^5$
satisfies $m/(h+\log n)\to\infty$ and $|\ct|/m\to2$. Thus the
limiting supremum is exactly $1/2$ under the stated short-release
condition. The same example is a one-call instance of the fresh-call
condition with $a=1$. Any batch guarantee that includes one challenge
inherits the upper bound when its one-challenge proof has this form.
The proofs of Theorems~\ref{thm:joint} and~\ref{thm:multi} use
coherent operations on local circuits, so the comparison theorem
does not classify those proofs.

For comparison, correctness alone implies $D\ge(1-\eta)M$.
At each honest key pair, $\rho_x\preceq I$ for a ciphertext density
matrix, so $\sum_x\Tr(E_x\rho_x)\le D$. Average over setup.
This gives the elementary upper rate one and leaves open the
computational rate for chosen pairs between these two bounds.

\section{What a delayed opening can specify}\label{part:delay}

The comparison bound allows arbitrary ciphertexts and derives
two ensembles from a score. There is a different, elementary limit
when a proposed simulation must open a \emph{fixed} classical
transcript to a target supplied later. It counts releases, regardless
of the computational assumptions used for the headers. Here $K$
again denotes the bit length of an inner key.

\subsection{Exact capacity after fixing the transcript}

Fix a classical transcript $T=t$ before opening. It includes the public key, all
tags, headers and any other fixed information that the header decoders use. Write
$U$ for the desired tuple of inner keys, with conditional law $p_t$. Let $\mathcal
E_t$ be the set of possible released strings given this transcript. For
$e\in\mathcal E_t$ let $D_{t,e}$ be the joint output law of all header decoders. It
may be a subprobability distribution, and arbitrary correlations among the decoder
coins are allowed. Given $t,e$ these decoders have no other input carrying
information about $U$.

\paragraph{Exact optimum.} For fixed decoders the best average success of an
unrestricted simulator that learns $U$ is
\[
       \sum_u p_t(u)\max_{e\in\mathcal E_t} D_{t,e}(u).
\]
For $N=|\mathcal E_t|$, optimizing the decoders too gives exactly
\begin{equation}\label{eq:sorted}
                 \sum_{i=1}^{N}p_t^\downarrow(i),
\end{equation}
where the probabilities are sorted in decreasing order and padded by zeros. Indeed
the simulator can maximize separately at each $u$. The weights $w_u=\max_e
D_{t,e}(u)$ lie in $[0,1]$ and sum to at most $N$. Filling the largest
probabilities first is optimal by transferring weight from a smaller to a larger
one. Mapping distinct releases deterministically to those tuples attains equality.
This is the classical $N$-symbol case of Nayak's whole-string
bound~\cite[Theorem~2.4(2)]{nayak}, applied at each $t$. For $m$
qubits his bound sums the largest $2^m$ masses. The argument above
also proves attainment for every classical alphabet size. It does not assert that the desired
optimal decoder is an efficient cryptosystem.

Let $h$ bound $\log_2|\mathcal E_t|$ for every transcript. A fixed $h$-bit master
secret suffices for this upper bound. For a variable-length encoding one must count
all allowed strings. Consequences follow pointwise, then by averaging over $T$.

\begin{itemize}
\item For $q$ independent uniform $K$-bit keys \emph{conditional on $T$}, and at
most $h$ free bits of release, the optimum is bounded by $\min(1,2^{h-qK})$. The
perfect-opening threshold is $2^{qK}$ available releases, or $h=qK$
when all $h$ bits are free. For error at most
$\epsilon<1$, at least $\lceil(1-\epsilon)2^{qK}\rceil$ possible releases are
needed. A deficiency of even one bit precludes error below $1/2$.
\item More generally, suppose the joint law of $(T,U)$ is within variation $\delta$
of one with conditional point probabilities at most $2^{-\ell}$. Success is at most
$\min(1,2^{h-\ell})+\delta$ by applying the same bounded test to both laws. The
entropy that matters is conditional on what has already been fixed.
\item If each decoder returns a list of at most $s$ candidate \emph{tuples},
replace $N$ in \eqref{eq:sorted} by $sN$. The same proof uses expected list size
and a deterministic partition into lists gives equality when that cardinality is
allowed. For tolerance of $r$ incorrect coordinates over an alphabet of size $2^K$,
a Hamming ball has size $\sum_{j=0}^r\binom{q}{j}(2^K-1)^j$. Multiplying the
uniform bound by this size gives an upper bound, with no assertion that the balls
can tile the space.
\end{itemize}

For a conditionally uniform $qK$-bit target and a fixed affine
decoder $e\mapsto a+De$ over $\F$, the exact reachable fraction is
$|D\mathcal E_t|/2^{qK}$. If $\mathcal E_t=e_0+V$ is affine, this is
$2^{\rank(D|_V)-qK}$. The ambient rank formula
$2^{\rank D-qK}$ holds precisely when the allowed releases cover
the full image of $D$. For instance, $D=I_2$ and
$\mathcal E_t=\{00,11\}$ give two reachable strings out of four.

In the following two examples all selector bits vary freely.
Using the same
$K$ selectors in every header as $U_i=a_i+e$ has rank $K$, and the tuple
differences are fixed. A separate selector row for target $i$ opens $U_i=a_i+e_i$.
Its matrix is $[I_{qK}\ 0]$ for $q\le Q$. At $q=Q$ it meets the perfect-opening
lower bound on independent selector bits. The underlying secret-key storage is
additional.

\subsection{Functional correctness without reading inner keys}

Equality of sampled and decoded keys can be stronger than the intended hybrid.
There is a separate bound for preserving \emph{decryption behavior}. It applies
with quantum inputs and even if the simulator can examine the key tuple before
choosing a release.

Condition on fixed data including the targets of the test. For each tuple $u$ let
the intact quantum input have density $\rho_u$, and write $\bar\rho=\mathbb
E_u\rho_u$. A fixed opening $e$ induces a joint passing effect $0\preceq V_e\preceq
I$ on those inputs. The simulator may depend on $u$ but must leave $\rho_u$ intact
conditional on $u,e$. In particular this covers sampling classical opening coins
after preparing independent blocks. Then
\begin{equation}\label{eq:intact}
 \mathbb E_u\sum_e \Pr[e\mid u]\operatorname{Tr}(V_e\rho_u)
 \ \le\ \min\left(1,\sum_e\operatorname{Tr}(V_e\bar\rho)\right).
\end{equation}
Drop each coefficient using positivity. The same inequality holds for subnormalized
branches $\rho_{u,e}$ summing to $\rho_u$, since $0\preceq\rho_{u,e}\preceq\rho_u$.

For the block of Section~\ref{part:block}, fix the target strings
$z_i$ and take independent uniform $k_i$. The private suffixes
$t_i$ must remain independently sampled and averaged, including
after the exterior conditioning. The conditional average input
of $q$ blocks is then $I/2^{qn}$ by \eqref{eq:cov}. For any candidate block key the
acceptance effect for decoding a specified $L$-bit input is a projection of rank
$2^{n-L}$. Hence the probability of decoding \emph{all the right inputs}, even
allowing different but functionally equivalent keys, is at most
\begin{equation}\label{eq:rankopening}
                              \min(1,2^{h-qL}).
\end{equation}
This uses the specified block decoders and their ranks.
Random header decryption does not enlarge this bound. The test is efficient given
the target labels. The exponent here counts decoded bits. The key description
length $K$ can be much larger.

\paragraph{Ordinary decryption in a direct-label format.}
Consider one table row as in Section~\ref{part:tables}, with $\ell$
ordinary input positions plus its public affine column. Encode the
$\ell$ active $X$ labels directly in a block, before any compression.
The private suffixes are still averaged as above. Suppose the public tables,
payloads, encrypted $Y$ wires and headers are fixed independently of the uniform
inner keys conditional on the intended block inputs. Thus $L=\ell(1+2g)$ and
$\ell\ge1$. Require the parser to reject malformed openings. For a fixed release on
a maximally mixed block the decoded $X$ array is uniform. At every position,
conditional on its index, the selected one of its two $g$-bit pads is uniform and
independent of the fixed table and $Y$ label. Thus the evaluated handle (slot,
seed) is uniform, independently across blocks. This remains true after fixing any
classical decoder coins.

For one-bit messages put $\varepsilon=|\Pr_s[G_1(s)=1]-1/2|$ for a uniform seed.
This is negligible by pad security, since reading that single bit is efficient.
Whatever the two fixed payload bits are, ordinary output decryption on a uniform
handle hits a prescribed bit with probability at most $1/2+\varepsilon$. Equation
\eqref{eq:intact} bounds passing all $q$ \emph{ordinary one-bit decryptions} by
\begin{equation}\label{eq:handle}
                  \min(1,2^h(1/2+\varepsilon)^q).
\end{equation}
A uniformly random compressed $Z$ need not expand into independent
uniform raw $X$ labels. The direct-label premise of \eqref{eq:handle} is essential.
For polynomial $q\ge h+\lambda$ this is at most $2^{-\lambda}(1+o(1))$. The real
experiment passes with probability $1-\operatorname{negl}$ by correctness. In
particular, a proposed equivalence of the joint ciphertext and release
distributions in this format can fail on an efficient correctness test even when
the verifier never sees a single inner key. For example, one can test fixed known
messages, or test that all decryptions agree for the repeated pair $(0,1)$ at an
additional factor of two by the union bound. This is a test of a proposed
simulation. It does not model duplication of a decryption result by separated
receivers.

\subsection{Tags, the master secret and the path argument}

A master secret may derive private keys at arbitrarily many identities. For a fixed
public transcript its entire output still has a description of at most $h=|msk|$
bits plus decoder randomness. Distinct tags, an adaptive choice of which locations
to program, randomized trapdoor delegation, or additional public padding do not
enlarge the bound in \eqref{eq:sorted} if its hypotheses hold. Counting the same
released secret $q+1$ times would be incorrect. If auxiliary opening data must be
sent as well, its free bits have to be counted. Conversely data chosen using the
targets before fixing the transcript can invalidate the conditional-uniformity
premise.

Ordinary identity-based encryption security also does not in itself authorize
changing a plaintext at an identity for which a released master key can derive the
decryption key. For two known distinct candidates, correctness of the derived key
gives a joint-law test with gap at least $1-2\delta$ for decryption error $\delta$.
Puncturing would require a separate argument for the law and functionality of the
actual released object. Even a perfect such argument would still be subject to
\eqref{eq:sorted} for simultaneous independent delayed opening.

For one \emph{independent late bit per tag}, \eqref{eq:sorted} already has
threshold $q=h$ in the unrestricted model. Lowering ciphertext rate while keeping
the same independent targets and fixed release length cannot change that threshold.
A \emph{single repeated decision} itself has only one bit of entropy. It gives no
$q$-bit counting lower bound. In the actual game, $t\le q$ receivers can each
receive a different intact ciphertext and identify the bit for distinct known
message pairs, with probability at least $1-t\delta$. This makes $q+1$ the first
feasible receiver count. Theorem~\ref{thm:multi} covers one-bit messages with fresh
tags. It gives no chosen-tag guarantee.

At an internal node the hidden labels for all ciphertexts in a child refer to one
child string. The reduction bounds a \emph{sum of probabilities} with separately
chosen continuations. It uses one actual matrix per digit in the comparison on the
left of \eqref{eq:count}. On the right it can fix all siblings and recurse on just
one child. A later use of the same digit under another prefix takes place in a
separate experiment. At a singleton only its one header is changed. The other real
headers retain their dependence on their own block keys. Equation~\eqref{eq:sorted} holds for every conditional law. Its
$2^{h-qK}$ specialization and the bounds \eqref{eq:rankopening} and
\eqref{eq:handle} require conditional uniformity across the full batch
that this path argument never assumes. This is why the exact
threshold for delayed independent opening coexists with a fixed-key construction
for every polynomial challenge count.

\subsection{Why a single classical slot needs another argument}

For $Y=x_b+G_m(s)$, openings of a common $Y$ to both $x_0,x_1$
by two seeds require
\[
 x_0+x_1\in\{G_m(s)+G_m(t):s,t\in\bits^\kappa\}.
\]
A uniform nonzero difference lies here with probability at most
$2^\kappa(2^\kappa-1)/(2^m-1)$. This counts possible differences
of a common string. It says nothing about different pre-release strings.

Even with perfect information-theoretic token security there is a
computational issue. At fixed $Y=y$ let $a_s(y)$ and $c_s(y)$ be the
unanimous zero and one probabilities on a token for seed $s$.
A two-receiver token guarantee with excess $\epsilon$ gives
$a_s(y)+c_t(y)\le1+2\epsilon$ for every $s,t$. For equal seeds
the events are disjoint. Hence $f(y)=\max_s a_s(y)$ bounds the zero
event and $1+2\epsilon-f(y)$ bounds the one event. The maximum can
range over exponentially many seeds. Generator security by itself
does not give efficient evaluation of this separating function.
The next construction uses a single marginal for which the quantum
input can be replaced before applying generator security.

\section{Rate one with a quantum storage bound}\label{part:storage}

There is a useful case where the \emph{one-sided} generator argument does work. The
restriction is on the state going into the receivers, before the common classical
secret key is supplied. No receiver has to report whether decryption succeeded.

\begin{theorem}[Bounded quantum storage at one receiver]\label{thm:storage}
Fix an efficiently computable polynomial bound $Q(\lambda)\ge1$ at
setup. Assume \eqref{eq:matrix}. Use the seed length $\kappa$ and the
bit encryption lengths $(p_P,s_P,c_P)=(p_0,s_0,c_0)$ of
Section~\ref{part:basic}. There is a stateless PKE with classical keys
of length $\operatorname{poly}(\lambda,Q)$ and
ciphertext length
\begin{equation}\label{eq:storage}
 m+n+2QHc_P,\qquad n=(Q+1)(\kappa+2\lambda),
\end{equation}
where $H=\poly(n,\lambda)$ is the number of coins used by the
Clifford sampler below. Here $n$ counts qubits. For $1\le q\le Q$ independently
prepared challenges under one public key, let a common fair bit select from $q$
message pairs chosen together after seeing $\pk$, with equal lengths within each
pair. All $q+1$ receivers receive the same secret key. We use the default
uniform QPT model without external advice. In particular, the strategy
has no access to an arbitrary externally supplied quantum advice state.
For every such strategy, joint success is at most
$1/2+\operatorname{negl}(\lambda)$ under the following condition.

\begin{itemize}
\item At the split one receiver can be designated efficiently from a classical flag
or the register lengths. On every branch for every input to the split channel, the
designated receiver has at most $a=n-\kappa-2\lambda$ quantum bits of storage.
Classical records of arbitrary polynomial length are allowed. Other receivers need
no storage bound.
\item The count includes every quantum register the designated receiver
retains at the split, including private memory, auxiliary states and
shares of entanglement prepared within the strategy. Fresh local work space after
release is unrestricted within QPT. The flag can be an existing classical record
made available to the reduction. Measuring a coherent choice of routes to create a
flag is not assumed to preserve the strategy.
\end{itemize}

Honest decryption is exact for all sufficiently large $\lambda$.
The rate tends to one as $m/(n+2QHc_P)\to\infty$.
\end{theorem}

In particular it suffices that total retained quantum storage be at most $(q+1)a$
qubits with observable lengths. This includes $qn$ qubits, since
$n\ge(q+1)(\kappa+2\lambda)$. One can increase $n$ to any larger polynomial, with
the same formula for $a$. For $q=Q=1$, $n=2(\kappa+2\lambda)$ already covers every
split retaining at most the number of qubits supplied, with arbitrary polynomial
classical side information. A more general state condition is given below.

\paragraph{Linear quantum length.} If $\lambda$ denotes the external parameter, the
quantum count can also be made $O(\lambda)$ for fixed $Q$. Use the classical
primitives of Section~\ref{part:basic} at LWE dimension
$\mu=\lceil\lambda^{1/3}\rceil$, while retaining $\lambda$ in the storage slack and
the Clifford sampler. Then $\kappa(\mu)=O(\mu^2\log^2\mu)=o(\lambda)$ in
\eqref{eq:storage}. This is a polynomial reindexing. For uniform security, at
dimension $\mu$ there are at most $3\mu^2$ candidate external parameters. If an
inverse-polynomial gap persisted on a subsequence, both LWE input laws can be
sampled to negligible error to estimate the signed gaps to a smaller
inverse-polynomial tolerance on this list. Select the largest magnitude and orient
its sign before the independent test. Polynomially many samples suffice by the
bounded-variable tail bound and a union bound. This proves preservation of uniform
hardness. No claim of linear length in the native LWE dimension is intended.

\subsection{A short seed in a Clifford encoding}

For a uniform $n$-qubit Clifford $U$ the token for a $\kappa$-bit
seed $s$ is the state of \cite[Definition~11]{bbc},
\[
 \rho_{U,s}=U\bigl(|s\rangle\langle s|\otimes I/2^{n-\kappa}\bigr)U^* .
\]
Invert $U$ and measure the prefix for exact decryption.
We need a fixed-length coin string for this sampler. Label the
phase-free Pauli operators by $\mathbb F_2^{2n}$, with symplectic
pairing $[(x,z),(x',z')]=x\cdot z'+x'\cdot z$. Choose a nonzero
vector uniformly, then a uniform partner with pairing one. Recurse
in the orthogonal complement of their span. The number of completions
is the same for all pairs by a symplectic change of basis. In dimension
$2r$ there are $(2^{2r}-1)2^{2r-1}$ ordered choices for the pair. Independent
signs for the $2n$ basis images specify a uniform Clifford modulo
global phase. Such an action can be synthesized by symplectic
elimination \cite{ks}. In particular, single-site Clifford operations
convert any nonidentity Pauli to a product of $Z$'s, and controlled
NOTs and swaps reduce it to $Z_1$. The anticommuting partner then
has an $X$ or $Y$ on the first site. A phase gate and controlled
Paulis from that site remove its $Z_1$ component and the factors on
the other sites while fixing $Z_1$. Local signs can be corrected by
Paulis. The remaining basis vectors act only on the other sites, so
induction gives the required circuit.

With $r$ qubits remaining, reserve $\lambda$ trials of $2r$ fair bits
for the nonzero vector and $2r-1$ bits for its partner, using a fixed
basis for the remaining space. Choose the first nonzero sample, with
a fixed valid fallback. The statistical error is at most
$n4^{-\lambda}$ by a union bound and
\[
 H=2n+\sum_{r=1}^n(2r\lambda+2r-1).
\]
The key $k$ is the entire $H$-bit tape. Write $\rho_{k,s}$ for the
resulting token. Its maximally mixed suffix is generated privately
and remains averaged in all the estimates.

\subsection{Construction and header comparison}

Sample a fresh uniform $\kappa$-bit seed $s$, send the single classical string
$Y=x+G_m(s)$, and encrypt $s$ in $\rho_{k,s}$ with an independent uniform $H$-bit
tape $k$. There are $Q$ rows, each with two PKE keys per bit position. The secret
key holds the independent selector rows $e_j$ and the selected PKE secrets. Each
encryption XOR-shares $k$ into $Q$ uniform rows subject to their sum and encrypts
each share bit under both of its keys. Thus decryption recovers $k$, then $s$, then
$x$. Key lengths are $2QHp_P$ and $QH(1+s_P)$ for bit public and secret lengths
$p_P,s_P$. Encryption uses no index.

For challenge $i$ complement just the unselected plaintexts in row $i$ by bit
IND-CPA hybrids. In each comparison embed the supplied public key opposite the
selected column before the pair choices. The other ciphertexts at
that column can be generated publicly and the reduction can release
every selected secret. The padded signed averaging argument of
Section~\ref{part:quantifiers} covers the case where $q$ depends on
the public key. An equivalent sampling order now uses independent uniform arrays
$r_{ij}$ and encrypts in column $d$ the row
\[
 r_{ij}+\mathbf{1}_{i=j}d\,\mathbf{1}_H,
\]
where $\mathbf{1}_H$ is the all-ones string. For independent uniform $k_i$, set
$e_i=k_i+\sum_j r_{ij}$ and choose unused selectors independently. To check the
law, sample the selectors first. The selected rows are independent uniform, and
their XORs are exactly the $k_i$. For fixed $r$ the change between the used
selectors and the keys is bijective. The simulated header data are therefore
independent of the token keys before release. The reduction can compute the
\emph{whole} released key from the fixed private columns, rows, unused selectors
and $k_1,\ldots,k_q$. There is no additional disclosure in the real scheme.

\subsection{A marginal estimate for small quantum registers}

For the ideal calculation $k$ denotes a uniform projective Clifford,
independently for each token. We restore the tape law below.
Put $d=2^n$, let $\rho_{k,s}$ be the token, and define $J_{k,s}=d\rho_{k,s}^{\mathsf T}=I+F_{k,s}$. For each fixed
seed,
\begin{equation}\label{eq:cliffchoi}
 \mathbb E F=0,\qquad
 \mathbb E|\operatorname{Tr}(Z^* F)|^2
 \le \beta\operatorname{Tr}(Z^*Z),\qquad
 \beta=\frac{d(2^\kappa-1)}{d^2-1}\le 2^{\kappa-n}.
\end{equation}
Indeed before Clifford conjugation the centered operator has squared
Hilbert--Schmidt norm $d(2^\kappa-1)$, because the uncentered token is a normalized
rank-$(d/2^\kappa)$ projection. In the orthonormal Pauli basis the identity
coefficient is zero. Uniform Pauli conjugations give distinct sign characters to
distinct labels, so cross moments vanish and all means vanish. The symplectic
action is transitive on nonidentity labels, giving equal diagonal moments.
Transposition only changes fixed signs.

Fix the public transcript, the alternatives, the bit, the seeds, the classical
encrypted payloads, and all header simulation data independent of the token keys.
Retained side information can be built into the split channel. Apply this channel
to halves of $q$ normalized maximally entangled states. Resolve the classical flag
and the designated party's classical record into branches $z$. Trace out everyone
except that party and the references. Write $\tau_z$ for the subnormalized
resulting Choi states, so $\sum_z\operatorname{Tr}\tau_z=1$. The selected receiver
may vary with $z$. Let $B_{k,z}$ be its effect for the correct bit given the full
release, with $k$ now denoting the tuple of token keys. This effect may use the
entire classical record and all the data fixed above.

Let $p_{\rm tok}^{\rm sel}$ and $p_{\rm mix}^{\rm sel}$ denote the
designated receiver's marginal success probabilities on the tokens and
on independent maximally mixed inputs, with the \emph{same release rule}.
Their signed difference is
\begin{equation}\label{eq:marginal}
 p_{\rm tok}^{\rm sel}-p_{\rm mix}^{\rm sel}
 =\sum_z\operatorname{Tr}\left[\tau_z\,\mathbb E_k\left[
    \left(\bigotimes_{i=1}^q J_{k_i,s_i}-I\right)\otimes B_{k,z}\right]\right].
\end{equation}
This is the normalized Choi identity \eqref{eq:choi}. In particular the branch
weights in \eqref{eq:marginal} come from the maximally mixed experiment. There is
no conditioning of a uniform token key on a branch of a real split.

Expand in nonempty subsets $S$ of the $F$ factors. On the active references and the
selected party write
\[
 H_{S,z}=\mathbb E_k\left[\left(\bigotimes_{i\in S}F_{k_i,s_i}\right)\otimes B_{k,z}\right].
\]
The covariance bound tensorizes by independence, with constant $\beta^{|S|}$. The
adjoint of the scalar coefficient map from \eqref{eq:cliffchoi}, applied to the
vector-valued function $k\mapsto B_{k,z}\xi$, gives
\begin{equation}\label{eq:gram}
 \sum_{u,v}\|(H_{S,z})_{uv}\xi\|^2
 \le\beta^{|S|}\mathbb E_k\|B_{k,z}\xi\|^2\le\beta^{|S|}\|\xi\|^2.
\end{equation}
Here $u,v$ index just the active references. One may first average the other keys
and use Jensen. Equivalently apply \eqref{eq:dual} to the tensor product
of the active coefficient maps, using fresh independent keys.

Consequently $\operatorname{Tr}_{S} H_{S,z}^*H_{S,z}\preceq\beta^{|S|}I$. Taking
the ordinary trace gives $\|H_{S,z}\|\le2^{a/2}\beta^{|S|/2}$. The idle references
contribute identities and no dimension factor. The absolute value of
\eqref{eq:marginal} is at most
\begin{equation}\label{eq:storagebound}
 2^{a/2}\big((1+\sqrt\beta)^q-1\big)
 \le q2^{-\lambda}\exp(q\sqrt\beta).
\end{equation}
The use of fixed-length coins changes the estimate by a negligible amount. Couple
each sampled Clifford to a uniform one, then conditionally sample its coins, using
an arbitrary string on any missing fiber in the ideal law. This costs at most
$qn4^{-\lambda}$ in each experiment and hence at most
$2qn4^{-\lambda}$ in the difference. Conditional coin randomness can be averaged
into the effect in \eqref{eq:gram}.

\paragraph{State version.} For each fixed conditioning above and each nonzero
branch normalized to trace one, let $\omega_{S,z}$ be the reduced state on the
active references and the designated party. It suffices that $\omega_{S,z}\preceq
I_S\otimes\sigma_{S,z}$ with $\operatorname{Tr}\sigma_{S,z}\le2^a$ for every
nonempty $S$. Indeed state Cauchy--Schwarz and \eqref{eq:gram} give
\[
 |\operatorname{Tr}(\omega_{S,z} H_{S,z})|^2
 \le\operatorname{Tr}(\omega_{S,z}H_{S,z}^*H_{S,z})
 \le\beta^{|S|}\operatorname{Tr}\sigma_{S,z}.
\]
The dimension condition implies this conditional min-entropy bound. For a pure
state of Schmidt rank $r$ across the references and the chosen party,
Cauchy--Schwarz on the Schmidt sum gives $\omega\preceq r I_S\otimes\omega_{\rm
party}$. Extend by convexity using $r\le 2^a$. Tensoring a witness with an
independent density matrix leaves its trace unchanged, so independent padding need
not be charged in this version. The witnesses $\sigma_{S,z}$ are used only in
analysis. The choice of the designated receiver must still be efficient.

\subsection{The one-sided comparison}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:storage}]

Joint success is bounded by the probability that the designated receiver is
correct. Use \eqref{eq:storagebound} \emph{only on this marginal}. In its maximally
mixed experiment, each seed now appears solely in its own $Y_i$. Replace these
strings one at a time by independent uniforms by generator security. The test can
sample the token keys itself, prepare maximally mixed inputs, run the split, use
the flag, compute the entire common secret key and score the designated receiver.
It needs no challenged seed. After replacement the bit is independent of everything
available to this test except the scoring rule, giving success $1/2$. Adding
\eqref{eq:storagebound}, the sampling costs and the polynomial hybrid losses proves
Theorem~\ref{thm:storage}.
\end{proof}

A variable designation supplies the test with more information than
the two answers in Theorem~\ref{thm:affine}. With a fixed designation the restricted
class excludes forwarding the intact token to that party. In either
case the comparison hypotheses used for the upper rate $1/2$ are
absent. An unrestricted splitter may add quantum ancillas, and a
coherent route choice need not survive measurement. No general
efficient designation for that game follows from the storage estimate.

\section{Scope of the finite checks}\label{part:checks}

The companion program uses integer and rational arithmetic, including
pairs of integers for complex amplitudes. One separate trigonometric
consistency check uses floating point. The following examples describe
the scope of the four suites.

\paragraph{Fresh batches.}
The program enumerates Hankel images through six bits and checks the
ordered covariance for $(n,L)=(2,1),(3,1),(3,2)$. It evaluates
a three-receiver harmonic decomposition and a separate two-receiver
example of noncommuting full and truncated walks. It checks alternating
measurement histories, the affine averaging laws, the exclusive
increment inequalities, pivotal substitutions with a common draw,
two levels of tag paths, compressed tables and singleton header laws.
The spectral example uses a rank-one low subspace. The proof for
general subspaces uses the column norm estimate in
Section~\ref{part:count}. The test of \eqref{eq:handle} uses direct labels.
Through $\lambda=512$ the program compares layer sums with closed
counts by field type. These are arithmetic checks of
\eqref{eq:layout}. They do not serialize ciphertexts.

\paragraph{Common recovery and interfaces.}
The program tests the alternating filter, the amplification angle,
a rational dilation and the exact fixed point of a small normalized
walk. It bounds the score $49/100$ in this example by summing
one-site diagonal bounds and weighted cross-term costs.
It checks conditioned panel words,
the offset and slot distributions, gate tables with repeated ports,
and a nonzero initial count event. For all 400 ordered batches of
one to three distinct three-bit tags, each row must end at its
shortest nonempty distinguishing prefix. The checks reject both a
singleton stop at the root and a stop with two rows at one terminal.
The program enumerates a complex block family and tests a shared-reference
product estimate. For \eqref{eq:jointlayout} it counts fields on a
toy circuit with one AND and one XOR per top output in place of the
tree computation. The count includes the prefix field, both tail
slots and all four cells even at a terminal with repeated ports.
The program also checks error exponents.
For the interfaces it checks the common-threshold
minimum in \eqref{eq:threshold}. A controlled cyclic shift checks
the two-step dilation of \eqref{eq:krylov} on all matrix units of
a port and a memory qubit. A fourth trace moment is compared with
the surviving words in \eqref{eq:shortlist}, and the ordered
recurrence \eqref{eq:chebdifference} is checked on noncommuting
matrices. The finite
examples do not certify an arbitrary device, the existence of the
advice lists or the asymptotic error estimates.

\paragraph{One challenge.}
The toy sampler assigns 1,024 grid points to 27 intervals and checks
all 27 counts. The packed tests include rational Gaussian weights
and a stream prefix at $n=4$, rounded subset sums, two finite extraction distributions, slot
permutations, header openings and the full change of basis on four
small pairs of dimensions. A combined example uses a small packed
header and a two-bit token. The checks of the orthogonal-observable
argument use one pair of receiver families. Further calculations
test key selection by length, the sign-weighting identity, affine
lines and a fidelity estimate for qubit mixtures.

\paragraph{Comparisons and storage.}
The program tests the two-ensemble bound on 288 unequal-ensemble
examples, the dilation identities, signed scores with unequal
releases, and separation on a finite polygon. It computes adaptive
mixtures through eight calls, one-bit header laws through $Q=3$,
and signed Pauli frame statistics through three qubits. A complex
Choi example and one- and two-block Gram calculations test the
marginal argument. A separate two-dimensional example requires
the overlap term in \eqref{eq:decode}. The 35 signed examples test
the intermediate mass and deficit relations and compute the overlap
of the positive marginals directly. For these examples the program
checks the left side of \eqref{eq:scoregap} against the tighter bound $Bu$.
It does not establish the dimension dependence. The last
group checks parameter arithmetic, storage bounds and seed differences.
The basic Gaussian sampler and full Clifford sampling and coupling
are outside the program's scope.

The proofs of the operator inequalities in arbitrary dimension, the
reductions, the quantifiers over strategies and the asymptotic bounds
are analytic. The computational guarantees assume decisional LWE.

\begin{samepage}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{samepage}

\end{document}